\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{esint}
\usepackage{booktabs,tabularx,array,enumitem}
\usepackage{xcolor,needspace,caption,placeins,etoolbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\definecolor{linkblue}{rgb}{0.08,0.18,0.48}
\definecolor{softgray}{gray}{0.945}
\definecolor{midgray}{gray}{0.62}
\definecolor{rulegray}{gray}{0.35}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Sharp Resolvent Tests and Critical Scattering for Schroedinger and Wave Equations},pdfauthor={Veli Shakhmurov and Rishad Shahmurov},pdfsubject={Sharp linear estimates and scattering for critical systems}}
\usepackage{fancyhdr}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{examplex}[theorem]{Example}
\newenvironment{example}{\pushQED{\qed}\examplex}{\popQED\endexamplex}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist{topsep=4pt,itemsep=2pt,leftmargin=*}

\newcommand{\HH}{\mathcal H}
\newcommand{\p}{\partial}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\dx}{\,dx}
\newcommand{\dt}{\,dt}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}

\newcommand{\Sch}{\mathcal S}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\one}{\mathbf 1}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\pstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\inwords}{\par\smallskip\noindent}

\newcommand{\keepstatement}{\needspace{4\baselineskip}\interlinepenalty=1000 }
\AtBeginEnvironment{theorem}{\keepstatement}\AtBeginEnvironment{lemma}{\keepstatement}
\AtBeginEnvironment{proposition}{\keepstatement}\AtBeginEnvironment{corollary}{\keepstatement}
\AtBeginEnvironment{maintheorem}{\keepstatement}\AtBeginEnvironment{definition}{\keepstatement}
\AtBeginEnvironment{problem}{\keepstatement}

\allowdisplaybreaks[1]
\hypersetup{bookmarksopen=true,bookmarksopenlevel=0,bookmarksdepth=2,pdfdisplaydoctitle=true}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
  {\LARGE\bfseries\parbox{.88\linewidth}{\centering\@title}\par}
  \vspace{10pt}
  {\large\def\and{\enspace and\enspace}\@author\par}
  \vspace{4pt}
  {\small\@date\par}
  \end{center}}
\makeatother
\title{Sharp Resolvent Tests and Critical Scattering\\for Schr\"odinger and Wave Equations}
\author{Veli Shakhmurov \and Rishad Shahmurov}
\date{21 December 2026}
\begin{document}
\maketitle
{\let\thefootnote\relax\footnotetext{Corresponding author: Rishad Shahmurov. Authors' addresses are at the end of the paper.}}
\begin{abstract}
How much of a dispersive evolution can one recover from its resolvent? For Schr\"odinger groups and wave propagators we recover optimal $L^p$ to $L^{p'}$ decay constants from any unbounded sequence of admissible resolvent derivative orders. Once the group is known to be isometric, one time direction suffices for decay. On nonatomic spaces conservation and $L^1$ to $L^\infty$ decay force the given coefficient norm to be Hilbertian. For a source acting over time, triangular matrices of resolvent samples recover the exact norm of the retarded integral.
\par For critical powers a free spacetime bound characterizes a uniform small-data estimate. The optimal nonlinear spacetime constant tends to the linear one at zero. A finite-rank perturbation of the Laplacian, as small as desired in operator norm, can preserve the linear bounds and produce nonlinear standing waves. For the Laplacian itself we prove a sign criterion for all-data scattering in two Hilbert-valued systems, the planar cubic Schr\"odinger equation with a Hamiltonian quartic and the three-dimensional quintic wave equation with a sextic potential. Nonnegativity suffices even when the potential vanishes in some directions. For interactions defined by a graph the criterion reduces to an explicit threshold in its clique number.
\end{abstract}

\medskip
\noindent{\small\textbf{Keywords.} Schr\"odinger groups, cosine families, resolvents, dispersion, Strichartz estimates, critical scattering, nonlinear Schr\"odinger systems.\par}
\noindent{\small\textbf{2020 Mathematics Subject Classification.} Primary 47D06, 47D09. Secondary 35L71, 35P25, 35Q55, 42B20, 46E40.\par}

\medskip
\pdfbookmark[1]{Contents}{contents}
\begingroup\small\setlength{\parskip}{0pt}\renewcommand{\baselinestretch}{1.0}\selectfont
\renewcommand{\contentsname}{\normalsize Contents}
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}
A short pulse measures the size of one propagator. A source acting over an interval tests how contributions at different times combine. For either experiment, can one recover the best constant from the spatial operator alone? And how far do these linear measurements determine nonlinear scattering?

We consider the Cauchy problems
\begin{align}
 iu'(t)+Au(t)&=f(t), &u(0)&=\alpha,\label{eq:schr}\\
 w''(t)+Aw(t)&=f(t), &w(0)&=\alpha,\quad w'(0)=\beta.\label{eq:wave}
\end{align}
Here $A$ is closed and densely defined on a complex Banach space $E$. The assumptions on $A$ depend on the equation. We ask first about a prescribed source and later about $f=F(u)$ or $F(w)$. When discussing only the wave equation we also write $u$ for $w$.

The operator $A$ need not be differential. For instance, on $L^2(\R^d;H)$ we can add an arbitrary self-adjoint operator on the Hilbert space $H$ to a spatial Laplacian. The internal motion can be fast and can mix all components. It has no effect on the sharp spatial Schr\"odinger estimate. For the wave equation even the two data for the same $A$ can behave differently, as on page~\pageref{opening}. Section~\ref{sec:models} works out both examples.

\subsection{One operator and three estimates}\label{opening}
Take $A=-\partial_x^2$ on $L^2(\R)$. The same operator gives the Schr\"odinger group $U(t)$ and the two wave operators $C(t)$ and $S(t)$. Their exact norms for $t>0$ are as follows.
\begin{center}\small
\renewcommand{\arraystretch}{1.32}
\begin{tabularx}{\linewidth}{@{}Ycc@{}}
\toprule
Solution operator & $L^2\to L^2$ & $L^1\to L^\infty$\\\midrule
$U(t)=e^{itA}$ & $1$ & $(4\pi t)^{-1/2}$\\
$C(t)=\cos(t\sqrt A)$ & $1$ & $\infty$\\
$S(t)=\sin(t\sqrt A)/\sqrt A$ & $t$ & $1/2$\\
\bottomrule
\end{tabularx}
\end{center}
The wave with displacement $f$ and velocity $g$ is
\[
 C(t)f(x)+S(t)g(x)=
 \frac{f(x+t)+f(x-t)}2+\frac12\int_{x-t}^{x+t}g(y)\dd y.
\]
A translated spike can be arbitrarily high at fixed $L^1$ norm, while the integral of the spike is bounded by its mass. This explains the last two entries of the right column. The first comes from the absolute value of the Schr\"odinger kernel. So one operator produces three different answers, and the two data of the same wave behave differently.

Even when no kernel formula is available, resolvent powers recover these constants. The time order of the source enters through a triangular matrix. The resulting estimates settle the critical small-data question under the assumptions of Theorem~\ref{thm:critical}. A change of operator shows exactly where one needs additional information.

\subsection{What the resolvent decides}
\noindent\textbf{Linear estimates.}
Theorems~\ref{thm:H} and~\ref{thm:data} recover the optimal decay constants for data and for source pulses. Two first-order tests establish conservation. A single sign and arbitrarily sparse orders then suffice for dispersion. No fixed finite list works, even on the circle (Example~\ref{ex:fewpowers}). On nonatomic spaces the endpoint gain forces an isometric Hilbert norm on the coefficients. Section~\ref{sec:mixed} shows what changes when the order of integration is reversed.

\smallskip\noindent\textbf{Forcing and small data.}
Theorem~\ref{thm:response} recovers the norm of the full retarded integral, including cancellations between different times. Each mesh certifies a lower bound for the continuous norm, and those bounds converge to the correct value. In Theorem~\ref{thm:critical}, linearization at zero recovers the free spacetime constant from a nonlinear estimate. Theorems~\ref{thm:G} and~\ref{thm:F} treat smoothed evolution and the obstruction to same-space maximal regularity.

\smallskip\noindent\textbf{Arbitrary data.}
Theorems~\ref{nls} and~\ref{nlw} give necessary and sufficient sign conditions for two critical systems with the Euclidean Laplacian. Even an operator unitarily equivalent to that Laplacian can have nonlinear standing waves under the same positive radial force (Theorem~\ref{counter}). The example preserves the linear estimates up to constants. It does not assert equality of their optimal constants.

\subsection{Critical systems and their scalar special cases}\label{sec:classics}
Use $\Delta=\sum_j\partial_j^2$. Take $A=\Delta$ in \eqref{eq:schr} and $A=-\Delta$ in \eqref{eq:wave}. Two choices of the source give
\begin{align}
 i u_t+\Delta u&=|u|^2u &&\text{on }\R^{1+2},\tag{S}\label{modelS}\\
 w_{tt}-\Delta w&=-|w|^4w &&\text{on }\R^{1+3}.\tag{W}\label{modelW}
\end{align}
Here $|\,\cdot\,|$ is the Hilbert norm. In two components \eqref{modelS} has the common density $|u_1|^2+|u_2|^2$. More generally, consider the single family
\begin{equation}\label{eq:classicalmatrix}
 i\partial_t u_j+\Delta u_j=\left(\sum_k a_{jk}|u_k|^2\right)u_j .
\end{equation}
For a finite or countable set of indices and a uniformly bounded real symmetric array, the exact test for all-data scattering in $L^2_x(\ell^2)$ in this model is copositivity,
\[
 \sum_{j,k}a_{jk}r_jr_k\ge0\quad\text{for every finitely supported }r\ge0 .
\]
For instance, let the coefficients be $1-\tau$ along the edges of a simple graph and $1$ elsewhere, including the diagonal. If the largest clique has $m\ge2$ vertices, the sharp range for $\tau\ge0$ is
\[
                     0\le\tau\le \frac{m}{m-1}.
\]
The same threshold holds for a quintic wave system. For a triangle-free graph with at least one edge it is $2$, even for infinitely many vertices. Corollary~\ref{cor:graph} treats the endpoints and unbounded clique numbers.

Theorem~\ref{nls}, Corollary~\ref{cor:persistence} and Section~\ref{applications} give the conclusions in Table~\ref{tab:classics} on $\R^2$. The first four rows concern the scalar equation, that is, $a_{11}=1$ with just one component.

\begin{table}[!htb]\centering\small
\caption{Earlier results for the planar cubic equation. The right column specifies which conclusions follow here. The I-team consists of Colliander, Keel, Staffilani, Takaoka and Tao.}\label{tab:classics}
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}l l Y@{}}
\toprule
Earlier work & Data & Consequence of the sign criterion\\\midrule
Bourgain \cite{Bourgain} & $H^s,\ s>3/5$ & Global well-posedness\\
I-team \cite{CKSTT1} & $H^s,\ s>4/7$ & Global well-posedness\\
I-team \cite{CKSTT2} & $H^s,\ s>1/2$ & Global well-posedness\\
Dodson \cite{Dodson} & $L^2$ & Global existence and scattering\\
\midrule
Ma, Song and Zhao \cite{MSZ} & $(H^s)^2,\ s>4/7$ & Global well-posedness\\
Yang and Zhao \cite{YZ} & $L^2_x(h^1)$ & Global existence and scattering\\
\bottomrule
\end{tabularx}
\end{table}

In the fifth row $a_{11},a_{22}>0$ and $a_{12}=a_{21}>-\sqrt{a_{11}a_{22}}$. In the last row $a_{jk}=2-\delta_{jk}$ for $j,k\in\mathbb Z$, with weight $(1+j^2)^{1/2}$ on the data. A finite $L^4_{t,x}$ norm lets us propagate the extra regularity in each case. The table concerns the listed conclusions. The refined Strichartz estimates and the almost conservation laws in the original works are separate results. Wang \cite{Wang} treats finite-dimensional Hamiltonian systems. In Section~\ref{nlsstart} we keep the estimates uniform under orthogonal projection of the coefficients. The constants can depend on the multilinear bound and the frequency tail of the individual datum. In particular, we do not deduce a bound on the spacetime norm in terms of mass alone.

\topic{Changing the operator}
For \eqref{modelS} the same scattering conclusion holds with $A=\Delta+B$ for every self-adjoint internal operator $B$. For \eqref{modelW} one real component gives the classical energy-critical wave equation \cite{BS,Tao}. With $A=-\Delta_g$ on a closed manifold, Theorem~\ref{thm:cluster} reformulates Sogge's spectral cluster bound \cite{Sogge} in terms of the wave resolvent. We use his bound to obtain a local critical wave estimate in dimension three. A constant eigenfunction rules out the corresponding global estimate.

\subsection{Which operator acts on each datum?}
Write $L^p(X)=L^p(\Omega;X)$, $1/p+1/p'=1$, with $1'=\infty$. The state space $E=L^2(\Omega;X)$ measures a whole function. The coefficient space $X$ describes its value at one point. For an abstract state estimate we need only $E$. To speak of an $L^1$ to $L^\infty$ estimate we must also specify the underlying measure and the input and output norms.

When the corresponding group or cosine exists, the mild solutions are
\begin{align}
 u(t)&=U_+(t)\alpha-i\int_0^t U_+(t-s)f(s)\dd s,\label{eq:forcedU}\\
 w(t)&=C(t)\alpha+S(t)\beta+\int_0^t S(t-s)f(s)\dd s.\label{eq:forcedW}
\end{align}
In particular it is the velocity operator that propagates a wave source. The Laplace transforms below show which resolvents to test.

\begin{center}\small
\renewcommand{\arraystretch}{1.35}
\begin{tabularx}{\linewidth}{@{}lYY@{}}\toprule
Data & Operator at time $t$ & Laplace transform at $\lambda$\\\midrule
Schr\"odinger state & $U_\pm(t)=e^{\pm itA}$ & $(\lambda I\mp iA)^{-1}$\\
Wave displacement & $C(t)$ & $\lambda(\lambda^2 I+A)^{-1}$\\
Wave velocity or source & $S(t)=\int_0^t C(r)\dd r$ & $(\lambda^2 I+A)^{-1}$\\\bottomrule
\end{tabularx}
\end{center}

For $A\ge0$ self-adjoint, the spectral theorem gives $C(t)=\cos(t\sqrt A)$ and $S(t)=\sin(t\sqrt A)/\sqrt A$, where the quotient is $t$ at spectral value zero. For a general cosine generator we define $S(t)$ by the integral in the table. This avoids a square-root assumption. Section~\ref{sec:bare} treats the unsmoothed sine separately.

\subsection{Conservation and dispersion}
Conservation means that the $L^2(X)$ norm stays fixed. Dispersion measures how fast the peak size of a solution decreases for data of prescribed $L^1(X)$ norm. We first test both on the same resolvent. The notation $\|B\|_{p\to q}$ means the least $D$ such that $\|Bf\|_{L^q(X)}\le D\|f\|_{L^p(X)}$ for $f\in E\cap L^p(X)$.

\Needspace{18\baselineskip}
\begin{maintheorem}\label{thm:H}
Let $\Omega$ be a nontrivial $\sigma$-finite measure space, $X$ a nonzero complex Banach space, $E=L^2(\Omega;X)$ and $\sigma>0$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $iA$ generates an isometric $C_0$-group $U$ on $E$ with $\|U(t)\|_{1\to\infty}\le D|t|^{-\sigma}$ for $t\ne0$.
\item For every $\lambda>0$ both resolvents exist and satisfy
\begin{align*}
 \lambda\|(\lambda I\pm iA)^{-1}\|_{2\to2}&\le1,\\
 \|(\lambda I-iA)^{-m}\|_{1\to\infty}
 &\le D\,\frac{\Gamma(m-\sigma)}{\Gamma(m)}\lambda^{\sigma-m}
 \qquad (m\in\N,\ m>\sigma).
\end{align*}
In the second line any unbounded set of the indicated integers suffices.
\end{enumerate}
The least $D$ is the same in both conditions. On a nonatomic space, finiteness forces the norm of $X$ to come from an inner product.
\end{maintheorem}
\inwords For instance, after testing conservation we can keep only orders $m=2^j>\sigma$ and still recover the best decay constant. Replacing the unbounded set by any finite subset can give a false positive (Example~\ref{ex:fewpowers}).

The first line uses both signs and only the first power. It gives an isometric group by Proposition~\ref{prop:groupenergy}. Once we know that the group is isometric, the two time directions have equal dispersive norms. This is why the second line uses just one sign. Theorems~\ref{thm:powerexact} and~\ref{rigid} complete the proof.

\subsection{Sharp estimates for the two Cauchy problems}\label{sec:forced}
Fix $E=L^2(\Omega;X)$ as in Theorem~\ref{thm:H}. Assume, separately, that $iA$ generates a bounded group or that $-A$ generates a bounded cosine. Proposition~\ref{prop:unweighted} gives the precise generation tests. No unitarity is required. For a Laplace transform $H$ from the table put
\begin{equation}\label{eq:introm}
 P_m(H,\lambda)=\frac{(-1)^{m-1}}{(m-1)!}H^{(m-1)}(\lambda),\qquad
 V_m(H,\lambda)=\lambda^mP_m(H,\lambda).
\end{equation}
For a group, $P_m$ is the $m$th resolvent power. For a wave use the recurrence \eqref{eq:wavegrid}. For $T=U_+,C,S$ with transform $H_T$, write
\begin{equation}\label{eq:Dt}
 D_p(T,\theta)=\sup_{\lambda>0,\ m\in\mathcal M}
   \frac{\Gamma(m)\lambda^{m-\theta}}{\Gamma(m-\theta)}
                 \|P_m(H_T,\lambda)\|_{p\to p'}.
\end{equation}
Here $\theta$ is real and $\mathcal M$ is any unbounded set of positive integers $m>\theta$.

\begin{maintheorem}\label{thm:data}
Let $1\le p\le2$. In each inequality below the least $D$ valid for all $t>0$ is $D_p(T,\theta)$.
\begin{align}
 \|T(t)\alpha\|_{p'} &\le D\,t^{-\theta}\|\alpha\|_p, \label{eq:datum}\\
 \left\|\int_0^t T(t-s)f(s)\dd s\right\|_{p'}
 &\le D\int_0^t(t-s)^{-\theta}\|f(s)\|_p\dd s. \label{eq:impulse}
\end{align}
This includes infinite constants. The second estimate alone, tested only on short rectangular pulses, implies the first with the same constant.
\end{maintheorem}
\inwords The best constant in each decay estimate, for data or for sources, is a supremum over normalized resolvent derivatives. Short pulses of source already determine the constant for the data.

In these estimates the data belong to $E\cap L^p(X)$ and $f\in L^1_{\rm loc}([0,\infty);E)$ has finite displayed weighted integral at the time considered. All integrals are initially in $E$. The estimates extend in the indicated data norms at each fixed time.
\begin{proof}
Theorem~\ref{thm:weight} with $\rho=0$ gives \eqref{eq:datum} with its least constant. Test the state integral against simple $X^*$-valued functions of $L^p$ norm at most one. Apply \eqref{eq:datum} inside the integral and take the supremum as in Section~\ref{sec:sharp}. This proves \eqref{eq:impulse}, also for $p=1$. Conversely take $f(s)=h^{-1}\one_{(0,h)}(s)\alpha$ with $0<h<t$. As $h\downarrow0$ the state integral converges in $E$ to $T(t)\alpha$. Each scalar test passes to the limit and the right side tends to $Dt^{-\theta}\|\alpha\|_p$.
\end{proof}

\begin{corollary}[Schr\"odinger equation]\label{cor:forcedS}
For $iu'+Au=f$, $u(0)=\alpha$, and $D_U=D_p(U_+,\delta)<\infty$,
\begin{equation}\label{eq:forceSchr}
 \boxed{\displaystyle
 \|u(t)\|_{p'}\le D_U\left[t^{-\delta}\|\alpha\|_p+
            \int_0^t(t-s)^{-\delta}\|f(s)\|_p\dd s\right].}
\end{equation}
Under Theorem~\ref{thm:H}, with $\delta=\sigma(2/p-1)$, one has $D_U\le D^{2/p-1}$. At $p=2$ and $\delta=0$ the optimal coefficient for an isometric group is one.
\end{corollary}

\begin{corollary}[Wave equation]\label{cor:forcedW}
For $w''+Aw=f$, $w(0)=\alpha$, $w'(0)=\beta$, put $D_C=D_p(C,\delta)$ and $D_S=D_p(S,\eta)$. The weights are independent. For finite coefficients,
\begin{equation}\label{eq:forceWave}
 \boxed{\displaystyle
 \|w(t)\|_{p'}\le D_Ct^{-\delta}\|\alpha\|_p+
 D_S\left[t^{-\eta}\|\beta\|_p+
           \int_0^t(t-s)^{-\eta}\|f(s)\|_p\dd s\right].}
\end{equation}
Each term can be used separately. In particular the velocity and source estimates may hold even if no estimate of this kind holds for the displacement.
\end{corollary}

\begin{proof}[Proof of both corollaries]
Apply Theorem~\ref{thm:data} to \eqref{eq:forcedU} and \eqref{eq:forcedW}. Taking one input at a time proves necessity and optimality for each coefficient. The interpolated bound follows from Section~\ref{sec:dispersion}. The optimal coefficients in general come from \eqref{eq:Dt}.
\end{proof}

\topic{The two endpoints written out}
For $p=1$ and the wave scaling $\eta=\delta-1$, the bounds read
\begin{align*}
 \|u(t)\|_\infty&\le D_U\left[t^{-\delta}\|\alpha\|_1+
            \int_0^t(t-s)^{-\delta}\|f(s)\|_1\dd s\right],\\
 \|w(t)\|_\infty&\le D_Ct^{-\delta}\|\alpha\|_1+
 D_S\left[t^{1-\delta}\|\beta\|_1+
          \int_0^t(t-s)^{1-\delta}\|f(s)\|_1\dd s\right].
\end{align*}
All constants in these two lines use $p=1$. The Schr\"odinger and wave exponents $\delta$ may differ. If the group is isometric and the cosine contractive, the corresponding state estimates are
\[
 \|u(t)\|_2\le\|\alpha\|_2+\int_0^t\|f(s)\|_2\dd s,\qquad
 \|w(t)\|_2\le\|\alpha\|_2+t\|\beta\|_2+\int_0^t(t-s)\|f(s)\|_2\dd s .
\]
The numerical coefficients are sharp by strong continuity at zero, including $S(t)x/t\to x$. Section~\ref{sec:sharp} gives the energy estimate for the pair of wave data. If the $L^1$ bounds above hold, interpolation with the state estimates multiplies $\delta$ by $2/p-1$ in both formulas and replaces each $D$ by its power $2/p-1$. A direct test at $p$ can be sharper.

\subsection{The source as a whole}
When $\delta\ge1$, even a source of constant size near $t$ gives an infinite integral in \eqref{eq:forceSchr}. Cancellation can still give a finite spacetime estimate. We therefore keep the source inside the time integral. Set
\[
 \mathcal V_Tf(t)=\int_0^t T(t-s)f(s)\dd s,\qquad T=U_+\ \text{or}\ S .
\]
Let $\mathfrak R_{a,b}(T)$ denote its norm from $L^a_tL^p(X)$ to $L^b_tL^{p'}(X)$ on the positive half-line, initially for compact interval step inputs in $E\cap L^p(X)$. For endpoint outputs we integrate the scalar observation norm. To state one version of the test, use $N^2$ intervals of length $1/N$ and repeat each value $N$ times. Form
\[
 B_N(f,g)=N^{-4}\!\sum_{0\le i\le j<N^3}
 \left\langle V_{j-i+1}(H_T,N^2) f_{\lfloor i/N\rfloor},
                                  g_{\lfloor j/N\rfloor}\right\rangle .
\]
The brackets denote spatial duality. Let $d_N$ be the norm of this form for sequence norms $\ell^a(L^p(X))$ and $\ell^{b'}(L^p(X^*))$ with mass $1/N$ per original interval. Use simple spatial tests with finite measure support.

\begin{maintheorem}\label{thm:response}
For $1\le a,b\le\infty$ and $1\le p\le2$ under the generation hypotheses of Theorem~\ref{thm:data},
\[
 \boxed{\quad\mathfrak R_{a,b}(T)=\lim_{N\to\infty}d_N
 =\sup_{N\ge1}\frac{N}{N+1}\,d_N.\quad}
\]
Thus the optimal spacetime constant for either zero-data equation is determined by triangular matrices at a single spectral parameter per scale.
\end{maintheorem}
\inwords An estimate with proposed constant $C$ fails if and only if some finite time grid gives $d_N>(1+1/N)C$. The entries can still act on infinite-dimensional spatial spaces. This distinguishes the test from a computation with scalar matrices.

Take $R=N$ and $\rho=0$ in Theorem~\ref{thm:causal}. It gives $d_N\le(1+1/N)\mathfrak R_{a,b}(T)$ and the limit. The scaled norms are therefore bounded by the continuous norm and converge to it, which proves the supremum formula even when the norm is infinite. The condition $i\le j$ retains the order of forcing and observation, including contributions within one interval.

\subsection{A critical nonlinear test}
Can the free estimates decide a nonlinear question? Take $E=L^2(\Omega;H)$ with $H$ Hilbert. Section~\ref{sec:critical} treats both equations for powers $b>1$. The following are the two principal examples. Use the positive half-line and write $z$ for the data.
\begin{center}\small
\renewcommand{\arraystretch}{1.35}
\begin{tabularx}{\linewidth}{@{}Yll@{}}\toprule
Equation & Data norm $e(z)$ & Solution norm $\mathcal Z$\\\midrule
$iu'+Au=F_3(u)$ & $\|\alpha\|_2$ & $L^4_tL^4(H)$\\
$w''+Aw=F_5(w)$ & $(\|A^{1/2}\alpha\|_2^2+\|\beta\|_2^2)^{1/2}$ & $L^5_tL^{10}(H)$\\
\bottomrule\end{tabularx}
\end{center}
For instance $F_b(v)=\pm\|v\|_H^{b-1}v$ couples all coordinates. Denote the free solution by $\mathcal L z$ and the nonlinear one by $v_z$.

\Needspace{17\baselineskip}
\begin{maintheorem}\label{thm:critical}
In the first row let $A$ be self-adjoint with $D(A)\cap L^4(H)$ a graph core. In the second let $A$ be nonnegative self-adjoint and injective, with $\alpha\in D(A^{1/2})$. For either row and any fixed nonlinearity satisfying \eqref{eq:powerLip}, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K=\sup_{e(z)\le1}\|\mathcal L z\|_{\mathcal Z}<\infty$.
\item For every sufficiently small datum there exists a global forward solution in the sense of Section~\ref{sec:critical}, with
\[
 \|v_z\|_{\mathcal Z}+\sup_{t\ge0}e(z(t))\le C e(z).
\]
Here $z(t)=u(t)$ or $(w(t),w'(t))$, respectively.
\end{enumerate}
When these hold, the small-data mild solutions scatter, are unique in the finite spacetime norm class of mild solutions, and satisfy
\[
 \lim_{\varepsilon\downarrow0}
  \sup_{0<e(z)\le\varepsilon}\frac{\|v_z\|_{\mathcal Z}}{e(z)}=K .
\]
The number $K$ is the resolvent limit \eqref{eq:criticalgrid}.
\end{maintheorem}
\inwords The uniform estimate in (ii) recovers the linear bound. Equality of optimal spacetime constants is a limiting statement as the radius of the data ball tends to zero.

The forward implication uses the free spacetime bound. For the converse, divide a solution of size $\varepsilon$ by $\varepsilon$ and pass to the limit. The nonlinear source then has size $O(\varepsilon^{b-1})$. The two rows are mass-critical in dimension two and energy-critical in dimension three for the respective Euclidean Laplacians. On an arbitrary measure space no dilation law is presumed.

Section~\ref{sec:curvature} shows how curvature verifies the first row and frequency-localized wave estimates verify the second. Section~\ref{sec:potential} allows critical potentials and perturbations of large scattering solutions. Section~\ref{sec:applications} treats arbitrary data for independent coordinates.

\subsection{Which couplings allow arbitrary data?}
For the Laplacian we can go further. The two tests below concern the sign of the potential on the coefficient space. They allow it to vanish in some directions. We ask for a finite spacetime norm for each datum. We make no assertion about a uniform bound over a whole ball of data.

Let $\HH$ be a complex Hilbert space. We use the inner product linear in the first variable. Spatial norms use the pointwise Hilbert norm. We realize $\dot H^1$ in three dimensions by its $L^6$ representative. Time and space carry Lebesgue measure. Scattering means convergence in the data norm to a free solution as $t\to+\infty$ and to a possibly different free solution as $t\to-\infty$.

\Needspace{21\baselineskip}
\topic{Schr\"odinger potentials}
Let $W(z)$ be the diagonal value of a bounded form linear in two slots and conjugate linear in the other two, and assume $W$ is real. Define $F$ by
\[
 DW(z)h=2\re\ip{h}{F(z)}.
\]
Then $F$ is a bounded cubic polynomial in the sense that it has a representation $F(z)=T(z,\bar z,z)$ with $|T(a,\bar b,c)|\le C|a||b||c|$. The two linear slots can be symmetrized. Homogeneity and invariance under scalar phase imply $\ip{F(z)}{z}=2W(z)$.

\begin{maintheorem}\label{nls}
For
\[
             i u_t+\Delta u=F(u),\qquad u(0)=f\in L^2(\R^2;\HH),
\]
the following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $W(z)\ge0$ for all $z$.
\item Every datum has a unique global mild solution in $C_tL^2_x\cap L^4_{t,x}$, and the solution scatters.
\end{enumerate}
In particular $W(z)=|z|^4/2$ gives \eqref{modelS}.
\end{maintheorem}
\inwords For example, a bounded real symmetric interaction array in \eqref{eq:classicalmatrix} may have negative entries. What matters is the sign of its quadratic form on nonnegative sequences.

\Needspace{18\baselineskip}
\topic{Wave potentials}
Use now a real Hilbert space, allowing the underlying real space of a complex one. Let $V$ be the diagonal of a bounded symmetric real six-linear form. Write $G=\nabla V$ for its real gradient.

\begin{maintheorem}\label{nlw}
For
\[
 w_{tt}-\Delta w=-G(w),\qquad (w,w_t)|_{t=0}\in
 \dot H^1(\R^3;\HH)\times L^2(\R^3;\HH),
\]
the following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $V(z)\ge0$ for all $z$.
\item Every datum has a unique global energy-class mild solution with $w\in L^5_tL^{10}_x$, and the solution scatters.
\end{enumerate}
In particular $V(z)=|z|^6/6$ gives \eqref{modelW}. A positive lower bound for $V$ on the unit sphere is unnecessary.
\end{maintheorem}
\inwords At the threshold in Corollary~\ref{cor:graph}, a largest clique of size $2\le m<\infty$ gives a line of coefficients on which the equation is free. All data still scatter.

\Needspace{20\baselineskip}
\subsection{Why the spatial operator matters}
Can linear estimates alone transfer the last two theorems to a general $A$? Even unitary equivalence to the Laplacian can leave a nonlinear standing wave.

\begin{maintheorem}\label{counter}
For each $d\in\{2,3\}$ there is a real orthogonal operator $J$ on $L^2(\R^d)$, unitary after complexification, such that
\[
 D=J(-\Delta)J^*\ge0,\qquad D=-\Delta+\text{a bounded finite-rank smoothing operator}.
\]
Both $J$ and $J^*$ act boundedly on every $L^p$, $1\le p\le\infty$, and on $\dot H^1(\R^3)$ in dimension three. The linear evolutions have the free critical spacetime estimates. In dimension two the group also satisfies $\|e^{-itD}\|_{1\to\infty}\lesssim |t|^{-1}$. Nevertheless
\[
 iu_t-Du=|u|^2u \quad(d=2),\qquad
 w_{tt}+Dw=-|w|^4 w \quad(d=3)
\]
have smooth finite-energy, non-scattering solutions with overlapping components and nonconstant coefficient direction.
\end{maintheorem}
\inwords The perturbation can have arbitrarily small $L^2$ operator norm. Its kernel is nonlocal. The example concerns the persistence of the linear bounds and makes no assertion about perturbations by a local potential.

Section~\ref{statements} proves necessity in the sign tests and constructs the operator $D$. Sections~\ref{nlsstart} and \ref{wave} prove sufficiency. The argument uses local mass and momentum identities for the cubic equation and energy flux for the wave equation. These identities depend on the spatial operator.

\subsection{Background}
The generation tests are the Hille--Yosida theorem \cite{EngelNagel} and the cosine generation theorem of Sova and Da Prato--Giusti \cite{Sova,DPGi,ArendtLaplace}. For the full sequence of derivatives the positive-time formula follows by scalar testing from the weighted Widder--Arendt theorem of Chojnacki \cite[Theorem~1.2]{Chojnacki}, building on \cite{WidderBook,Arendt87}. We give the reduction and an independent proof for sparse powers. The inverse isometry and the change of mixed norm require separate arguments. For scalar unitary groups the endpoint estimate is precisely the untruncated decay hypothesis of Keel and Tao \cite{KeelTao}.

Poisson sampling of continuous evolutions and discrete maximal regularity have been studied in \cite{Lizama,LizamaMA}. Our calculation uses two times of the same Poisson process to retain the order of a source and an observation. Section~\ref{sec:causal} gives the exact matrix, the comparison at each mesh and the limit. Classical semilinear cosine theory is treated in \cite{TravisWebb}. We make the regularity of the displacement and the velocity explicit. 

\topic{Related problems}
The companion paper \cite{PComp} determines the coefficient ranges and smoothing orders for explicit oscillatory propagators. Here we study the recovery of sharp constants for an abstract evolution. The Laplacian in Section~\ref{sec:mixed} illustrates the effect of changing the order of integration. The boundary resolvent in \cite{IComp} concerns the Helmholtz equation near a fixed spectral energy. Here the Laplace parameter is real and positive, and the order of the power grows.

Our spectral cluster application starts from the scalar bound of Sogge \cite{Sogge}. In Section~\ref{sec:critical} we use the classical $TT^*$ argument, Christ--Kiselev truncation \cite{CK} and Stein's oscillatory integral estimate \cite{SteinOsc}. The additional question is whether a uniform nonlinear estimate also recovers the linear resolvent test. We prove the converse by linearization at zero.

Dodson \cite{Dodson} proved the scalar mass-critical theorem. Wang \cite{Wang} treats nonnegative Hamiltonian quartics with finitely many components. We follow Wang's modified-energy method, mass and momentum identities and frequency decomposition. The point that needs proof here is a bound independent of the number of components. We keep the whole tensor in the virial identity and estimate the differences of rank-one products in trace norm. This avoids summing the coefficients of a polynomial. The wave proof adapts the classical cone argument \cite{BS,Tao}. Our contribution is the passage to infinitely many components, with estimates independent of their number.

\subsection{How to read the paper}
Figure~\ref{fig:rcroute} shows two routes through the paper. Readers interested in conservation and dispersion can follow the upper row. For equations with a source, start with the three Laplace transforms in Section~\ref{sec:intro} and follow the lower diagram to the critical systems.

\begin{center}
\begin{tikzpicture}[
  sec/.style={draw=black!70,rounded corners=2pt,fill=softgray,align=center,inner sep=4pt,font=\footnotesize,text width=34mm,minimum height=10mm},
  >=Stealth]
 \node[font=\footnotesize\itshape,anchor=west] at (-1.85,2.25) {State bounds and dispersion};
 \node[sec] (a) at (0,1.2) {\S\ref{sec:sharp}\ \ Laplace\\ transforms};
 \node[sec] (b) at (4.6,1.2) {\S\ref{sec:dispersion}\ \ Isometries and\\ time reversal};
 \node[sec] (c) at (9.2,1.2) {\S\ref{sec:mixed}\ \ Mixed norms\\ and the Laplacian};
 \node[font=\footnotesize\itshape,anchor=west] at (-1.85,0.05) {Forcing and nonlinear equations};
 \node[sec] (d) at (0,-1.05) {\S\ref{sec:causal}\ \ Retarded\\ integral};
 \node[sec] (e) at (0,-2.65) {\S\ref{sec:sectorial}\ \ Regularized\\ evolution};
 \node[sec] (f) at (4.6,-1.05) {\S\ref{sec:nl}\ \ Semilinear\\ solutions};
 \node[sec] (g) at (9.2,-1.05) {\S\S\ref{sec:critical}--\ref{sec:applications}\ \ Critical\\ systems};
 \draw[->] (a)--(b); \draw[->] (b)--(c);
 \draw[->] (d)--(f); \draw[->] (f)--(g);
 \draw[->] (e.east)-|(f.south);
\end{tikzpicture}
\captionsetup{hypcap=false}\captionof{figure}{Two ways to read the paper. For the equations with a source, start with the three transforms in Section~\ref{sec:intro} and then follow the lower diagram.}\label{fig:rcroute}
\end{center}

\section{Optimal constants from Laplace transforms}\label{sec:sharp}

\subsection{State tests on an arbitrary Banach space}
The proof rests on one fact about the Laplace transform. Its derivatives average a solution over time. By choosing the derivative order and the transform parameter together, we can concentrate the average near any prescribed time.

Let $A$ be closed and densely defined on $E$. We write $U_\epsilon(t)=U(\epsilon t)$, $\epsilon\in\{-1,1\}$. For the wave, $-A$ generates $C$ and $S(t)=\int_0^t C(s)\dd s$. The three transforms in Section~\ref{sec:intro} are
\begin{equation}\label{eq:transforms}
 H_\epsilon(\lambda)=(\lambda I-\epsilon iA)^{-1},\quad
 H_C(\lambda)=\lambda(\lambda^2 I+A)^{-1},\quad
 H_S(\lambda)=(\lambda^2 I+A)^{-1}.
\end{equation}
For any of these functions use the normalized derivatives $P_m,V_m$ in \eqref{eq:introm}.
We often suppress $H$ and $\lambda$ in the notation. For the group, differentiation gives $P_m=H_\epsilon(\lambda)^m$. For the wave we can avoid differentiation by using \eqref{eq:wavegrid}.

\begin{proposition}\label{prop:unweighted}
Fix $\omega\ge0$ and $M\ge1$. Each of the following is an equivalence. On the resolvent side, all indicated inverses must exist for real $\lambda>\omega$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $iA$ generates a group with $\|U(t)\|\le M e^{\omega|t|}$ if and only if
\[
 \sup_{\epsilon=\pm1,\ \lambda>\omega,\ m\ge1}
 (\lambda-\omega)^m\|P_m(H_\epsilon,\lambda)\|\le M.
\]
\item $-A$ generates a cosine family with $\|C(t)\|\le M e^{\omega|t|}$ if and only if
\[
 \sup_{\lambda>\omega,\ m\ge1}(\lambda-\omega)^m\|P_m(H_C,\lambda)\|\le M.
\]
\end{enumerate}
The same bounds hold at the optimal $M$. For $\omega=0$, $M=1$ in (i) is equivalent to isometry. In (ii) it asserts contractivity of $C(t)$.
\end{proposition}
\begin{proof}
Part (i) is Hille--Yosida applied to the two signs. The semigroups are inverses by differentiating their product on $D(A)$. Part (ii) is the cosine generation theorem \cite{Sova,DPGi,ArendtLaplace}. The constant in each necessity statement follows by differentiation of the Laplace transform. Conversely the cited generation theorems preserve $M$. The cosine transform follows from the zero initial derivative and the initial value $I$. Integrating once in time divides its transform by $\lambda$.
\end{proof}

\topic{Computing the wave tests}
Put $R=(I+\lambda^{-2}A)^{-1}$ and denote $V_m(H_C,\lambda)$ and $V_m(H_S,\lambda)$ by $C_m$ and $S_m$. Then
\begin{equation}\label{eq:wavegrid}
 C_0=I,\quad C_1=R,\quad C_{m+1}=R(2C_m-C_{m-1}),\qquad
 S_0=0,\quad S_m=\lambda^{-1}\sum_{j=1}^m C_j .
\end{equation}
Indeed $\sum_{m\ge1} C_m z^{m-1}=\lambda H_C(\lambda(1-z))$ for $z$ near zero. Multiplying by $(1-z)^2 I+\lambda^{-2}A$ gives $(1-z)I$. The identity can be expanded on $D(A)$, or after multiplication by $R$ entirely in bounded operators. The sine series differs by the factor $1/(\lambda(1-z))$. For example $C_2=2R^2-R$. Replacing the cosine sequence by powers of $R$ would lose the cancellation between successive steps.

\subsection{The observation norm}
A state bound and a dispersive bound can be read from the same operator $B:E\to E$. For the first we measure both input and output in $E$. For the second we measure the input in $Y$ and test the output against linear functionals. The following notation covers both cases.

Let $\mathcal D\subset E$ and $\mathcal G\subset E^*$ be linear spaces with norms $\|\cdot\|_Y$ and $\|\cdot\|_G$. We impose no continuity assumption on these inclusions. Define
\[
 \|B\|_{Y\to Z}=\sup_{\|f\|_Y,\|g\|_G\le1}
            |g(Bf)|,\qquad
 \|x\|_Z=\sup_{\|g\|_G\le1}|g(x)|.
\]
Here $f\in\mathcal D$ and $g\in\mathcal G$. The observation seminorm $\|\cdot\|_Z$ may be infinite on some states. The choices used most often are
\begin{center}\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}lYYY@{}}\toprule
Estimate & Input norm $Y$ & Test norm $G$ & Output norm $Z$\\\midrule
State & $E$ & $E^*$ & $E$\\
Dispersion & $L^p(X)$ & $L^p(X^*)$ & $L^{p'}(X)$\\
Endpoint & $L^1(X)$ & $L^1(X^*)$ & $L^\infty(X)$\\
\bottomrule
\end{tabularx}
\end{center}
For the last two rows take $E=L^2(\Omega;X)$ on a $\sigma$-finite space and $1\le p\le2$. Use simple tests supported on sets of finite measure. Such inputs approximate any $f\in E\cap L^p(X)$ in both norms. For a fixed output, its values outside a null set lie in a separable subspace of $X$. Choose a countable norming family there and extend the functionals to $X$. Take finite maxima, truncate to sets of finite measure and apply scalar duality. This recovers the full $L^{p'}(X)$ norm even if it is infinite.

\subsection{The optimal time-weighted bound}
For a polynomially bounded family take $\rho=0$. The choice $\theta=0$ measures uniform boundedness, $\theta>0$ measures decay, and $\theta=-1$ divides the norm by $t$. The last choice occurs for the wave velocity term.

\begin{theorem}\label{thm:weight}
Let $T$ be one of $U_\epsilon,C,S$, or a strongly continuous semigroup. Fix $\rho\ge0$ so that $e^{-\rho t}T(t)$ is polynomially bounded on $[0,\infty)$. Let $H$ be the Laplace transform of $T$ on $\lambda>\rho$. For every $\theta\in\R$ and every unbounded set $\mathcal M$ of positive integers $m>\theta$,
\begin{equation}\label{eq:weighted}
 \boxed{\displaystyle
 \sup_{t>0}e^{-\rho t}t^\theta\|T(t)\|_{Y\to Z}
 =\sup_{\lambda>\rho,\ m\in\mathcal M}
       \frac{\Gamma(m)}{\Gamma(m-\theta)}
       (\lambda-\rho)^{m-\theta}\|P_m(H,\lambda)\|_{Y\to Z}.}
\end{equation}
Both sides may be infinite. For $S$ the cosine growth exponent is always an admissible choice of $\rho$.
\end{theorem}

\begin{proof}
\pstep{Step 1. An average cannot increase the bound}
Fix unit tests $f,g$ and put $h(t)=t^\theta e^{-\rho t}g(T(t)f)$. Differentiating the Laplace transform under the integral gives
\[
 \frac{\Gamma(m)(\lambda-\rho)^{m-\theta}}{\Gamma(m-\theta)}
 g(P_m(H,\lambda)f)
 =\int_0^\infty h(r)\,
 \frac{(\lambda-\rho)^{m-\theta}r^{m-\theta-1}e^{-(\lambda-\rho)r}}{\Gamma(m-\theta)}
 \dd r .
\]
The factor following $h(r)$ is a probability density. Its integral is one precisely because we used the gamma factor in \eqref{eq:weighted}. Taking absolute values proves one inequality.

\pstep{Step 2. Recovering a prescribed time}
Fix $t>0$ and take $\lambda=\rho+(m-\theta)/t$. A random time with the displayed density has mean $t$ and variance $t^2/(m-\theta)$. Thus the average concentrates near $t$ as $m$ tends to infinity through $\mathcal M$. To control the tails, observe that every fixed integer moment of order $j$, positive or negative, exists for all sufficiently large $m$ and equals
\[
 t^j\,\frac{\Gamma(m-\theta+j)}{\Gamma(m-\theta)(m-\theta)^j}.
\]
These moments are bounded as $m\to\infty$. Since $h$ grows at most as a power at either end of $(0,\infty)$, higher positive and negative moments control the tails uniformly. On a compact interval around $t$ use continuity of $h$. The averages therefore tend to $h(t)$. Take absolute values and then the supremum over $f,g,t$ to obtain the other inequality.

\end{proof}

\topic{Relation to the weighted Widder--Arendt theorem}
For comparison with \cite[Theorem~1.2]{Chojnacki}, take the least positive integer $k>\theta$ and $d\nu(t)=t^{k-1-\theta}\dd t$. The scalar transform
$(-1)^{k-1}g(H^{(k-1)}(\rho+\lambda)f)$ has density $h$ relative to $\nu$. Its normalized derivative of order $n$ gives precisely the term $m=k+n$ of \eqref{eq:weighted} at $\rho+\lambda$. The weighted representation theorem gives the same constant for all powers. Gamma concentration proves the sparse version directly.

\begin{example}\label{ex:sharpaverage}
Take $T(t)=e^{-bt}$ on $\C$ with $b>0$. For the weight $\theta=1$ the maximum of $te^{-bt}$ occurs at $t=1/b$ and equals $1/(eb)$. What do the resolvent tests give? Here $H(\lambda)=(\lambda+b)^{-1}$. For $m\ge2$ the test in \eqref{eq:weighted} with $\rho=0$ is
\[
 \frac{(m-1)\lambda^{m-1}}{(\lambda+b)^m}.
\]
Its maximum occurs at $\lambda=(m-1)b$ and equals $b^{-1}(1-1/m)^m$. No finite order attains the sharp value. Any sequence $m\to\infty$ recovers it.
\end{example}

\begin{corollary}\label{cor:window}
Under the hypotheses of Theorem~\ref{thm:weight}, let $s_j$ be any positive real sequence tending to infinity. For every real $\theta$ the common constant in \eqref{eq:weighted} is also
\[
 \lim_{j\to\infty}
 \max_{\substack{\sqrt{s_j}\le m\le s_j^2\\m\in\N}}
 (m/s_j)^\theta\|s_j^m P_m(H,s_j+\rho)\|_{Y\to Z}.
\]
Thus one spectral parameter and finitely many orders at each scale suffice.
\end{corollary}
\begin{proof}
The ratio $m^\theta\Gamma(m-\theta)/\Gamma(m)$ tends to one, uniformly over the displayed range, by Stirling's formula. This and \eqref{eq:weighted} give the upper limit whenever the constant is finite. Fix $t>0$ and choose $m=\lceil s_j t\rceil$. For large $j$ it is in the range. The corresponding average of $e^{-\rho r}T(r)$ has mean time $m/s_j\to t$ and variance $m/s_j^2\to0$, with bounded moments of each fixed positive order. It converges strongly on each vector to $e^{-\rho t}T(t)$. Test before taking the supremum to get the lower limit, also for infinite constants.
\end{proof}

\begin{corollary}\label{cor:jointgroup}
Let $E=L^2(\Omega;X)$, $1\le p\le2$, $\delta\ge0$. The existence of a group generated by $iA$ satisfying
\[
 \sup_{t\in\R}\|U(t)\|_{2\to2}\le M,\qquad
 \sup_{t\ne0}|t|^\delta\|U(t)\|_{p\to p'}\le D
\]
is equivalent to existence of $R_\pm(\lambda)=(\lambda I\mp iA)^{-1}$ for every $\lambda>0$ and the two tests
\begin{align*}
 \lambda^m\|R_\pm(\lambda)^m\|_{2\to2}&\le M &&(m\ge1),\\
 \lambda^{m-\delta}\|R_\pm(\lambda)^m\|_{p\to p'}
 &\le D\,\frac{\Gamma(m-\delta)}{\Gamma(m)} &&(m>\delta).
\end{align*}
The tests preserve the two least constants separately. The second line may be restricted to any unbounded set of allowed positive integers. At $M=1$ one may additionally restrict the first line to $m=1$ and the second line to either one of the signs.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:unweighted} for the state, then \eqref{eq:weighted} to the two signs. When $M=1$ use Proposition~\ref{prop:groupenergy} and Theorem~\ref{thm:powerexact}. The last two results are proved in Section~\ref{sec:dispersion}.
\end{proof}

\begin{corollary}\label{cor:joint}
Let $E=L^2(\Omega;X)$, $1\le p\le2$ and $\delta\in\R$. The simultaneous estimates for the cosine generated by $-A$ and its time integral
\[
 \|C(t)\|_{2\to2}\le M,\quad
 \|C(t)\|_{p\to p'}\le D_0|t|^{-\delta},\quad
 \|S(t)\|_{p\to p'}\le D_1|t|^{1-\delta}
\]
for $t\ne0$, including existence of the family, hold if and only if $(\lambda^2 I+A)^{-1}$ exists for every $\lambda>0$ and
\begin{align*}
 \|C_m\|_{2\to2}&\le M && (m\ge1),\\
 \|C_m\|_{p\to p'}&\le D_0\lambda^\delta
           \frac{\Gamma(m-\delta)}{\Gamma(m)} &&(m>\delta),\\
 \|S_m\|_{p\to p'}&\le D_1\lambda^{\delta-1}
           \frac{\Gamma(m+1-\delta)}{\Gamma(m)} &&(m>\delta-1).
\end{align*}
All $m$ are positive integers. Each of the last two estimates can be used independently, with any unbounded set of admissible indices. All three best constants agree separately with their tests. For an independent sine weight $|t|^{-\eta}$ replace $\delta-1$ by $\eta$ throughout the sine test.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:unweighted} to $C$ and then Theorem~\ref{thm:weight} with $\theta=\delta$ and $\theta=\delta-1$, respectively. The extension to negative times uses evenness of $C$ and oddness of $S$.
\end{proof}

\par\medskip\noindent\textbf{Which $L^2$ bound is sharp?}\enspace
For a nonzero state space and a contractive cosine, $\sup_t\|C(t)\|=1$ and $\sup_{t>0}\|S(t)\|/t=1$ by strong continuity at zero. For $A\ge0$ self-adjoint, the spectral theorem gives more. On the phase variables $(A^{1/2}u,u')$ the homogeneous wave acts by a rotation with commuting entries $\cos(t\sqrt A)$ and $\sin(t\sqrt A)$. The sum $\|A^{1/2}u(t)\|^2+\|u'(t)\|^2$ is conserved. If a kernel is present this quantity is a seminorm on the initial pair. Energy conservation of a wave concerns the pair, and even for $A=I$ the displacement cosine vanishes at some times.

\topic{The line revisited}
For $A=-\partial_x^2$ the resolvent $H_S$ has kernel $e^{-\lambda|x|}/(2\lambda)$. At $\theta=0$ the $m=1$ term of \eqref{eq:weighted} already gives the lower bound $1/2$. The formula on page~\pageref{opening} gives the matching upper bound. Shrinking intervals of unit mass show that the cosine has infinite $L^1$ to $L^\infty$ norm. Both conclusions hold for every nonzero Banach coefficient space. The scalar $L^2$ column follows from Plancherel and the limiting values of the multipliers at frequency zero.

\subsection{Cosine and unsmoothed sine of a group generator}\label{sec:bare}
When $iB$ generates a group, put
\[
 C^B(t)=\tfrac12(e^{itB}+e^{-itB}),\qquad
 D^B(t)=\tfrac1{2i}(e^{itB}-e^{-itB}).
\]
These are the bounded meanings of $\cos(tB)$ and $\sin(tB)$. They cover $B=A$ for the group equation and $B=\sqrt A$ when that operator generates the requisite group for the wave. Write $R_\pm=(\lambda I\mp iB)^{-1}$. Their Laplace transforms are $\lambda(\lambda^2 I+B^2)^{-1}$ and $B(\lambda^2 I+B^2)^{-1}$ by the resolvent identity. For each $m$ the operators $P_m$ are
\[
 P_m^c=\tfrac12(R_+^m+R_-^m),\qquad
 P_m^s=\tfrac1{2i}(R_+^m-R_-^m).
\]
For either choice $J=C^B,D^B$ with corresponding $P_m^j$, the exact test is
\[
 \sup_{t\ne0} e^{-\rho |t|}|t|^\theta\|J(t)\|_{Y\to Z}
 =\sup_{\lambda>\rho,\ m\in\mathcal M}
 \frac{\Gamma(m)(\lambda-\rho)^{m-\theta}}{\Gamma(m-\theta)}
 \|P_m^j\|_{Y\to Z},
\]
under the polynomial bound on the damped group in Theorem~\ref{thm:weight}. Its proof only uses the Laplace representation and applies verbatim to both combinations. For the wave with $A=B^2$, the integrated cosine $S$ satisfies $BS(t)=D^B(t)$ by integration of the group on the generator domain and closedness. This gives an independent test of the unsmoothed sine. For $B=0$ we have $D^B(t)=0$ but $S(t)=tI$.

\subsection{Homogeneous spacetime constants}
For a pointwise bound we may choose a different input at each time. In a spacetime estimate one input must serve for the entire orbit. The order of the sum and the supremum in the next formula expresses this restriction.

Let $\Phi$ be a lower semicontinuous extended seminorm on $E$. For example, take $\Phi(x)=\|x\|_Z$. With $\mathcal D,Y$ as above, $1\le q<\infty$ and the assumptions of Theorem~\ref{thm:weight},
\begin{equation}\label{eq:timeavg}
\begin{aligned}
 &\sup_{\|f\|_Y\le1}\|\Phi(e^{-\rho t}T(t)f)\|_{L^q(0,\infty)}\\
 &\qquad=\lim_{N\to\infty}\sup_{\|f\|_Y\le1}
 \left(\frac1N\sum_{m=1}^{N^2}
  \Phi\big(N^mP_m(H,N+\rho)f\big)^q\right)^{1/q}.
\end{aligned}
\end{equation}
Indeed each sample averages the damped family at a gamma time of shape $m$ and rate $N$. Their densities divided by $N$ sum to one when summed over all $m\ge1$. Jensen's inequality proves the upper bound.

For the reverse bound, fix $t>0$ and choose $m=\lceil Nt\rceil$. Strong convergence of the averages on each vector follows from the same concentration argument as before. Apply Fatou to the step functions on $[0,N]$, extended by zero, before taking the supremum. This order of operations does not require norm continuity of the family. For the essential supremum use \eqref{eq:weighted} at $\theta=0$ for observations given by tests.

\topic{A free spacetime test without a bounded state group}
The proof of \eqref{eq:timeavg} works on each finite tensor even when the group has no bounded extension on the whole Bochner space. Let $X$ be any complex Banach space, $2\le Q,R<\infty$, and use finite Schwartz tensors $f$ on $\R^d$ with $\|f\|_{L^2_x(X)}\le1$ in both suprema. Then
\begin{equation}\label{resST}
 \sup_f\|e^{it\Delta}f\|_{L^Q(\R;L^R_x(X))}
 =
 \lim_{N\to\infty}\sup_f
 \left(\frac1N\sum_{\pm}\sum_{k=1}^{N^2}
       \|(I\mp i\Delta/N)^{-k}f\|_{L^R_x(X)}^Q\right)^{1/Q}.
\end{equation}
Indeed, on the finite-dimensional span of the coefficients, the free group is bounded on the state space by scalar unitarity and equivalence of norms. The bound may depend on that span. The gamma averages on each half-line give the upper bound for the sum for every $f,N$ by Jensen's inequality, with no such dependence. For the reverse inequality fix $f$, use strong convergence in the finite-dimensional coefficient space with spatial $L^2$ norm, and apply lower semicontinuity and Fatou on both half-lines before taking the supremum. No interchange of a limit with the supremum is needed.

For example, in two spatial dimensions $Q=R=4$ and $X=\ell^{8/5}$ give a finite expression in \eqref{resST} even though each nonzero-time state map is unbounded on $L^2_x(X)$ \cite{PComp}. The coefficient classification from that paper is used only to illustrate the distinction.

\section{Conservation and dispersion from resolvent powers}\label{sec:dispersion}
The formula of Section~\ref{sec:sharp} applies to each time direction separately. We now ask when one direction determines the other. On a Hilbert space the adjoint gives the answer for a unitary group. For Banach-valued functions we use the squared norm under the spatial integral.

Let $E=L^2(\Omega;X)$ with $\Omega$ nontrivial and $\sigma$-finite. We keep the norm convention of Section~\ref{sec:intro}.

\begin{proposition}\label{prop:groupenergy}
The operator $iA$ generates a group of isometries if and only if, for every $\lambda>0$, both inverses exist and
$\lambda\|(\lambda I\pm iA)^{-1}\|_{2\to2}\le1$.
In this case every positive power of either normalized resolvent is contractive and the supremum of its norm over $\lambda$ is one.
\end{proposition}
\begin{proof}
Take powers of the given inequalities and apply Proposition~\ref{prop:unweighted}. Each group operator and its inverse are contractions. Conversely, average the isometries against $\lambda e^{-\lambda t}$. For a fixed power the normalized averages converge strongly to $I$ as $\lambda\to\infty$.
\end{proof}

\par\medskip\noindent\textbf{How much state information suffices?}\enspace
Proposition~\ref{prop:groupenergy} is unchanged if one requires only the existence of both resolvents at points $s_j\to\infty$ and
\[
 s_j\|(s_jI\pm iA)^{-1}\|\le 1+o(1/s_j).
\]
Indeed, writing $R(s)$ for either resolvent, we have $\|R(s_j)\|^{-1}\ge s_j-o(1)$. For fixed $\lambda>0$ the Neumann series at $s_j$ thus gives existence for all sufficiently large $j$ and
$\|R(\lambda)\|\le (\|R(s_j)\|^{-1}-(s_j-\lambda))^{-1}\le(\lambda-o(1))^{-1}$.
Pass to the limit. The converse is immediate.

Replacing the error by $O(1/s_j)$ permits unbounded growth. On the Euclidean plane over $\C$ set $iA=iI+\eta N$ with $Ne_2=e_1$, $Ne_1=0$, $\eta>0$. For both signs
\[
 \lambda\|R(\lambda)\|
 \le\frac{\lambda}{\sqrt{1+\lambda^2}}+\frac{\eta\lambda}{1+\lambda^2},
 \qquad U(t)=e^{it}(I+\eta t N).
\]
Even the powers of $R(1)$ converge to zero in norm, since the spectral radius is $2^{-1/2}$. The state bound on a single resolvent sequence at a fixed parameter is therefore insufficient for general generators.

\begin{lemma}\label{lem:reverse}
If $T$ is a surjective linear isometry of $E$ and $1\le p,r\le2$, then
\[
 \|T^{-1}\|_{r\to p'}=\|T\|_{p\to r'} .
\]
\end{lemma}
\begin{proof}
Suppose the right side is $D<\infty$. Let $b\in E\cap L^r$ and put $v=T^{-1}b$. For any nonnegative bounded scalar $a$ supported on a set of finite measure take $w=a v/\|v\|_X$ where $v\ne0$, zero elsewhere. For $h>0$, isometry and the pointwise triangle inequality give
\[
 2h\int a\|v\|_X+\|hw\|_E^2
 =\|b+hTw\|_E^2-\|b\|_E^2
 \le 2h\int \|b\|_X\|Tw\|_X+\|hTw\|_E^2.
\]
The two quadratic terms cancel. H\"older bounds the first integral on the right by $D\|b\|_r\|a\|_p$. Scalar duality gives $\|v\|_{p'}\le D\|b\|_r$, including $p=1$. Interchange $T$ and $T^{-1}$ and the two exponents. This also settles infinite constants.
\end{proof}

\begin{theorem}\label{thm:powerexact}
Suppose $iA$ generates a group of isometries. Fix $1\le p\le2$, $\delta\in\R$ and an unbounded set $\mathcal M$ of positive integers exceeding $\delta$. Then
\begin{align*}
 \sup_{t\ne0}|t|^\delta\|U(t)\|_{p\to p'}
 &=\sup_{t>0}t^\delta\|U(t)\|_{p\to p'}\\
 &=\sup_{\lambda>0,\ m\in\mathcal M}
  \frac{\Gamma(m)\lambda^{m-\delta}}{\Gamma(m-\delta)}
           \|(\lambda I-iA)^{-m}\|_{p\to p'}.
\end{align*}
Either sign in the resolvent gives the same answer. In particular the endpoint with $\delta=\sigma$ and the energy condition of Proposition~\ref{prop:groupenergy} give the equivalence in Theorem~\ref{thm:H}.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:reverse} with $p=r$ to $U(t)$, then Theorem~\ref{thm:weight} with $\rho=0$. For a general uniformly bounded group one obtains the two-sided constant by taking the larger of the two resolvent tests.
\end{proof}

\topic{A bound on a finite time interval}
For $0<a<b<\infty$ and fixed $f,g$ of unit test norm, take the normalized scalar pairings in Theorem~\ref{thm:powerexact} at $\lambda=(m-\delta)/t$, $a\le t\le b$. The supremum of their moduli over this interval converges to $\sup_{[a,b]}t^\delta|g(U(t)f)|$. Indeed the gamma variable is $t$ times a variable independent of $t$ converging to one in probability. The moments in Theorem~\ref{thm:weight} and uniform continuity on $[a/2,2b]$ give uniform convergence. Taking the supremum over the tests \emph{after} the limit gives the exact local constant, with no estimate at other times.

\topic{Interpolation}
If the endpoint bound is $D|t|^{-\sigma}$ and the state bound is $M$, complex interpolation yields
\[
 \|U(t)\|_{p\to p'}\le M^{2-2/p}D^{2/p-1}|t|^{-\sigma(2/p-1)},\qquad 1<p<2.
\]
One can interpolate the scalar pairing on finite simple tensors by raising their pointwise norms to complex powers and keeping the unit vectors fixed. The exact intermediate constant is given by its own power test. The free example below gives a strict improvement over interpolation.

\subsection{Why the hypotheses are needed}
The next three examples separate the roles of the signs, the number of powers and the state estimate.

\begin{example}\label{ex:twosigns}
The two time directions can give different constants even for a group similar to a unitary group. On $L^2(\R^d;\ell^1_2)$ put $W(t)=e^{it\Delta}$, $\sigma=d/2$, $c=(1-2^{-\sigma})/(1+2^{-\sigma})$ and
\[
 B=\begin{pmatrix}I&cW(1)\\0&I\end{pmatrix},\qquad
 U(t)=B\operatorname{diag}(W(t),W(2t))B^{-1},\quad c\ne0 .
\]
The group is uniformly bounded. Its upper right entry is $c(W(1+2t)-W(1+t))$. For $t>0$ the first column has endpoint norm $(4\pi t)^{-\sigma}$. By the free kernel the sum of the two entry norms in the second column is at most $(4\pi t)^{-\sigma}(2^{-\sigma}+c(1+2^{-\sigma}))=(4\pi t)^{-\sigma}$. The input $L^1(\ell_2^1)$ norm adds the two component norms. Thus the forward bound is exactly the free one. At $t=-1/2$ the upper right entry contains $cI$ plus a bounded dispersive term. The reverse-time endpoint constant is infinite.
\end{example}

\begin{example}\label{ex:fewpowers}
A finite list of powers can miss failure of dispersion. On the circle with normalized measure let $A=I-\Delta$. For each integer $m\ge1$,
\[
 \|(\lambda I\mp i A)^{-m}\|_{1\to\infty}
 \le\sum_{n\in\Z}(\lambda^2+(1+n^2)^2)^{-m/2}
 \lesssim_m\lambda^{1/2-m}.
\]
For $\lambda\ge1$ split at $|n|=\sqrt\lambda$, and for smaller $\lambda$ use summability of $(1+n^2)^{-m}$. Any finite list therefore passes the test with a common constant depending on the list. Yet $U(2\pi)=I$ has infinite endpoint norm.
\end{example}

\begin{example}\label{ex:energygrowth}
Sharp decay for both signs allows state growth. On the disjoint union of two Euclidean planes let $W(s)=e^{is\Delta}$ on each plane and $D(t)f(x)=e^tf(e^tx)$. Define
\[
 V(t)=W((1-e^{-2t})/2)D(t),\qquad
 U(t)=\begin{pmatrix}V(t)&(t/2)V(t)\\0&V(t)\end{pmatrix}.
\]
The identity $D(t)W(s)D(-t)=W(e^{-2t}s)$ gives a unitary group $V$ and a polynomially bounded group $U$. Change variables in the free kernel. Since the $L^1$ to $L^\infty$ norm on the disjoint union is the largest of the four block norms, we obtain
\[
 \|U(t)\|_{1\to\infty}=\frac{\max(1,|t|/2)}{4\pi|\sinh t|}
 \le\frac1{4\pi |t|}.
\]
Indeed $\sinh r/r\ge 1+r^2/6\ge r/2$ for $r>0$. The constant is attained in the limit at zero. Both dispersion tests have sharp constant $1/(4\pi)$, while a datum in the second component gives $\|U(t)\|_{2\to2}\ge\sqrt{1+t^2/4}$.
\end{example}

\subsection{When an isometry forces a Hilbert norm}
We include an argument with projections, related to the orthogonal summand method of \cite[\S4]{Dong}. A single invertible isometry with a local gain suffices.

\begin{theorem}\label{rigid}
Suppose $\Omega$ is nonatomic. Let $T$ be a surjective isometry of $E$. Suppose there is a set $B$ of positive finite measure and a constant $b>0$ such that
\[
 0\ne x\in E,\quad x=\one_B x
 \quad\Longrightarrow\quad \mu(\supp Tx)\ge b ,
\]
where support means the measurable nonzero set modulo null sets. Then $X$ is a Hilbert space in its given norm. In particular this holds if for some $q>2$ one has $\|Tx\|_q\le K\|x\|_2$ on this subspace.
\end{theorem}
\begin{proof}
The last implication follows from H\"older and isometry. Write $P=\one_B$, $Y=PE$ and $Z=(I-P)E$, so $E=Y\oplus_2 Z$. For any measurable $F$ let $Q=T^{-1}\one_F T$, $B_F=PQ|_Z$ and $D_F=(I-P)Q|_Y$. The family $e^{isQ}$ consists of isometries for real $s$.

Choose complex linear norming functionals $j_x$ and $k_y$ for $x\in Y$ and $y\in Z$, normalized by $j_x(x)=\|x\|^2=\|j_x\|^2$ and similarly for $y$. For $|\zeta|=1$, $(j_x,\bar\zeta k_y)$ norms $(x,\zeta y)$ with the same normalization. Applying this functional to $e^{isQ}(x,\zeta y)$, the real part is maximal at zero. Differentiation shows that its value on $Q(x,\zeta y)$ is real. Comparing the coefficients of $\zeta$ and $\bar\zeta$ gives
\begin{equation}\label{eq:orthblocks}
 j_x(B_F y)=\overline{k_y(D_F x)} .
\end{equation}
Let $W$ be the closed span in $Y$ of all $B_F y$. On $W$ the value $j_x(w)$ is independent of the choice of $j_x$ and conjugate linear in $x$ by \eqref{eq:orthblocks} and continuity. Hence $(w,x)\mapsto j_x(w)$ on $W\times W$ is an inner product by polarization, with the original norm.

If $u\in Y\setminus W$, Riesz representation gives $v\in W$ with $j_u|_W=j_v|_W$. Then $x=u-v\ne0$ satisfies $j_x|_W=0$. By \eqref{eq:orthblocks}, taking $y=D_F x$, we have $D_F x=0$ for every $F$. Thus $Qx\in Y$ for every $F$. Choose $F$ inside the nonzero set of $Tx$ with $0<\mu(F)<b$. Then $Qx\ne0$ and $TQx=\one_FTx$ contradicts the support hypothesis. Consequently $Y=W$, and $v\mapsto \mu(B)^{-1/2}\one_B v$ embeds $X$ isometrically in this Hilbert space.
\end{proof}

If $\|T\|_{p\to p'}<\infty$ for $1\le p<2$, H\"older on $B$ gives the required gain with $q=p'$. Applying this to one nonzero time completes Theorem~\ref{thm:H}. In the Hilbert case a self-adjoint $A$ supplies the energy condition by the spectral theorem. The dispersive estimate requires a separate test. For example, a nonzero eigenvector belonging to $E\cap L^p$ rules out any global decay of positive order in $L^{p'}$ on that datum.

\begin{corollary}\label{cor:Hilbert}
On $\R^d$ the following are equivalent for a nonzero coefficient space $X$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The norm of $X$ is induced by an inner product.
\item Some surjective isometry of $L^2(\R^d;X)$ maps $L^1$ boundedly to $L^\infty$.
\item Some isometric group satisfies the dispersive resolvent test of Theorem~\ref{thm:H} with $\sigma=d/2$.
\end{enumerate}
\end{corollary}
\begin{proof}
For (i) use scalar Plancherel on orthogonal coefficient coordinates and the free Schr\"odinger kernel of constant modulus $(4\pi|t|)^{-d/2}$. This gives (iii) by Theorem~\ref{thm:H}, which also implies (ii). A ball of finite measure and Theorem~\ref{rigid} prove (i) from (ii).
\end{proof}

\begin{example}\label{ex:atomic}
The nonatomic hypothesis matters. Fix $\sigma>0$, choose any nonzero Banach space $Y$, put $X=L^2([0,1);Y)$ and give $n\in\Z$ mass $w_n=(1+|n|)^{2\sigma}$. The map
\[
 J:L^2(\Z,w;X)\longrightarrow L^2(\R;Y),\qquad
 (Jf)(n+s)=w_n^{1/2} f_n(s),\quad 0\le s<1
\]
is a surjective isometry. Conjugating translations $\tau_tg(r)=g(r-t)$ by $J$ gives an isometric group $U(t)=J^{-1}\tau_t J$. Each pair of intervals with positive overlap gives a translated restriction of norm one before weighting. A single such input realizes the block norm, whence
\[
 \|U(t)\|_{1\to\infty}
 =\sup_{|n-m-t|<1}(w_n w_m)^{-1/2}
 =(1+\lfloor|t|\rfloor)^{-\sigma}.
\]
Use $(1+|n|)(1+|m|)\ge1+|n-m|$ and take $m=0$, $n=\operatorname{sgn}(t)\lfloor |t|\rfloor$. The best weighted constant is one by $t\uparrow1$. Taking $Y=\ell^1$ even gives nonreflexive coefficients.
\end{example}

\begin{example}\label{ex:potential}
Even a smooth bounded real potential can prevent the free endpoint estimate. On the line let
\[
 A=-\partial_x^2+1-2\operatorname{sech}^2 x,\qquad D(A)=H^2(\R).
\]
This is a bounded self-adjoint perturbation of the free Laplacian and is nonnegative since its quadratic form is $\|(\partial_x+\tanh x)f\|_2^2$. The function $\phi(x)=\operatorname{sech} x$ satisfies $A\phi=0$ and belongs to every $L^p$, $1\le p\le\infty$. Thus $U(t)\phi=C(t)\phi=\phi$ and $S(t)\phi=t\phi$. The state estimates hold with constant one. In the resolvent test,
\[
 \|(\lambda I-iA)^{-m}\|_{1\to\infty}
 \ge \lambda^{-m}\|\phi\|_\infty/\|\phi\|_1 .
\]
For each fixed $m>\sigma>0$ this violates the required power as $\lambda\downarrow0$. The corresponding wave samples send $\phi$ to $\phi$ and $(m/\lambda)\phi$, respectively. Any gain of a positive power relative to the state weights is impossible on the full space.
\end{example}

\section{Changing the order of integration}\label{sec:mixed}
At first sight Theorem~\ref{rigid} seems to rule out non-Hilbert coefficient spaces in any theory combining dispersion and conservation. The order of integration in its hypothesis is essential. To see this, take a function $f(x,y)$ and distinguish the spatial variable $x$ from the coefficient variable $y$.
Let $(\Sigma,\nu)$ be a nontrivial $\sigma$-finite measure space, $1\le a<\infty$, and write
\[
 E_a=L^a(\Sigma;L^2(\R^d)),\qquad Z_r=L^r(\R^d;L^a(\Sigma)).
\]
For a scalar unitary group acting in $x$, the number $\|U(t)f(\cdot,y)\|_{L^2_x}$ is constant for each $y$. Taking its $L^a_y$ norm gives conservation on $E_a$. In the spaces $Z_r$ the order is reversed. Dispersion is measured from $Z_p$ to $Z_{p'}$. At $a=2$ we have $E_2=Z_2$ by Fubini.

\topic{Example}
For counting measure, take $f_j$ with disjoint supports and $\|f_j\|_2=1$, $1\le j\le n$. Then $\|f\|_{E_a}=n^{1/a}$ and $\|f\|_{Z_2}=n^{1/2}$. These sizes can differ by an arbitrarily large factor.

\topic{How to test the mixed norm}
In Section~\ref{sec:sharp} take finite sums of indicators of rectangles with sides of finite measure. Measure inputs in $Z_p$ and output tests in $L^p_xL^{a'}_y$. Each test defines a functional on $E_a$ by integration. We justify that these tests recover the full output norm, including the cases $p=1$ and $a=1$.

First restrict to a finite rectangle and truncate the modulus of the output. Iterated scalar duality recovers its mixed norm from bounded simple tests. Multiply each test by the cancelling phase of the output and restrict to the truncation set. Approximate the resulting function by conditional averages over finite rectangular partitions. Density of the algebra of rectangles in measure gives a sequence converging almost everywhere after passage to a subsequence.

These averages are contractions in both mixed norms by Jensen's inequality in each variable. The original output is integrable on the rectangle by H\"older, and the tests are bounded there. Dominated convergence passes the pairings to the limit. Exhaustion and removal of the truncation give the assertion. The same partitions give simultaneous input density in $E_a\cap Z_p$ for finite $p,a$.

\begin{theorem}\label{thm:mixed}
Suppose $1\le p\le2$ and $p\le a\le p'$. Every surjective linear isometry $T$ of $E_a$ satisfies
\[
      \|T^{-1}\|_{Z_p\to Z_{p'}}=\|T\|_{Z_p\to Z_{p'}}.
\]
Consequently for an isometric group on $E_a$ the formula of Theorem~\ref{thm:powerexact} holds with $Z_p,Z_{p'}$ in the two observation norms. In the state test of Proposition~\ref{prop:groupenergy} use $E_a$.
\end{theorem}
\begin{proof}
When $a=2$ use Lemma~\ref{lem:reverse}. Suppose $a\ne2$. We need only the disjointness property underlying the description of Bochner isometries in \cite{Sourour} and give the argument.

\pstep{Localization in the coefficient variable}
Write $H=L^2_x$. Two elements $w_1,w_2$ of $E_a$ have disjoint $y$ supports precisely when
\[
 \|w_1+w_2\|_{E_a}^a+\|w_1-w_2\|_{E_a}^a
       =2(\|w_1\|_{E_a}^a+\|w_2\|_{E_a}^a).
\]
In each fibre the parallelogram identity and convexity for $a>2$ bound the sum on the left below by $2(\|w_1(y)\|_H^2+\|w_2(y)\|_H^2)^{a/2}$. This strictly exceeds the corresponding sum on the right where both are nonzero. Both inequalities reverse for $a<2$. Thus $T$ and $T^{-1}$ preserve disjointness. If $w_1,w_2$ have equal fibre norms almost everywhere, so do $Tw_1,Tw_2$. Indeed, for any output set $F$, the two vectors $T^{-1}\one_F Tw_j$ have supports disjoint from both $T^{-1}\one_{F^c}Tw_k$. Taking $B$ to be the union of the former supports gives $T^{-1}\one_FTw_j=\one_B w_j$ for both $j$. The two localized norms agree for every $F$.

\pstep{One tensor}
Assume $D=\|T\|_{Z_p\to Z_{p'}}<\infty$. For scalar nonzero simple $f,g\in L^p_x\cap H$ and $v\in L^a_y$ put
\[
 P_f z(y)=\int_{\R^d}\overline{f(x)}z(x,y)\dd x,\qquad
 b=gv,\qquad z=T^{-1}b,\qquad w=fP_fz/\|f\|_2^2.
\]
Reflection across the orthogonal complement of $f$ gives equal fibre norms for $z-2w$ and $z$. Hence $b-2Tw$ and $b$ have equal fibre norms. Expanding the squares yields $\|Tw(y)\|_H^2\le |v(y)|\,|P_gTw(y)|$. Integration of the power $a/2$ and Cauchy--Schwarz give
\[
 \frac{\|P_f z\|_a^2}{\|f\|_2^2}
 =\|w\|_{E_a}^2
 \le \|v\|_a\|P_gTw\|_a
 \le D\|v\|_a\|g\|_p\|f\|_p\frac{\|P_f z\|_a}{\|f\|_2^2}.
\]
Here Minkowski bounds $P_g$ from $Z_{p'}$ into $L^a$. Apply the resulting estimate to $\one_F z$ for any $F$. Its image is $\one_B b$ for some $B$ by disjointness, and $\|\one_Bv\|_a=\|\one_F z\|_{E_a}/\|g\|_2$. Since $F$ was arbitrary,
\[
 |P_f z(y)|\le D\|f\|_p\|g\|_p\,\|z(y)\|_H/\|g\|_2
 \quad\text{almost everywhere}.
\]
A countable collection of rational step functions dense in $L^p_x\cap H$ for the sum norm allows a common null set. Taking the supremum over normalized $f$ and integrating yields
$\|T^{-1}(gv)\|_{L^a_y L^{p'}_x}\le D\|g\|_p\|v\|_a$.

\pstep{Passage to sums}
Write a rectangular simple input as $\sum_j g_j(x)\one_{B_j}(y)$ with disjoint $B_j$. The inverse images are disjoint in $y$, so the last estimate sums in the $a$th power. Minkowski gives
\[
 \|T^{-1}b\|_{Z_{p'}}\le\|T^{-1}b\|_{L^a_y L^{p'}_x}
 \le D\|b\|_{L^a_y L^p_x}\le D\|b\|_{Z_p}.
\]
Use simultaneous density and lower semicontinuity, then apply the same argument to $T^{-1}$. The group assertion follows from Theorem~\ref{thm:weight}.
\end{proof}

\subsection{The Laplacian as a test of the mixed norms}
The fixed-time Fourier-type criterion in \cite{PComp} concerns the spatial mapping alone. We record the free norm here to compare the two state spaces and to determine the exact response to a prescribed source size.
\begin{corollary}\label{cor:laplace}
Take $A=-\Delta_x$ on $E_a$ with domain $L^a(\Sigma;H^2(\R^d))$. Then $U(t)=e^{itA}$ is an isometric group. For $t\ne0$ and $p\le a\le p'$, $1\le p\le2$,
\begin{equation}\label{eq:freeconstant}
 \|U(t)\|_{Z_p\to Z_{p'}}=
 (4\pi |t|)^{-d(1/p-1/2)}
 \left(\frac{p^{1/p}}{(p')^{1/p'}}\right)^{d/2}
\end{equation}
with the limiting convention at $p=1$. If $\Sigma$ admits arbitrarily many disjoint sets of positive finite measure, the norm is infinite outside this interval.
\end{corollary}
\begin{proof}
Plancherel and dominated convergence give strong continuity and isometry. The resolvent acts fibrewise, with scalar range $H^2$ and equivalent graph norm, giving the stated domain. The scalar kernel is
$(-4\pi it)^{-d/2}\exp(-i|x-z|^2/(4t))$.
Removing the two phases of modulus one reduces the norm to a rescaled Fourier transform. With phase $e^{-2\pi i x\cdot\xi}$ the sharp scalar Hausdorff--Young factor is the parenthesis in \eqref{eq:freeconstant} raised to $d/2$, by \cite{Beckner}. The dilation supplies the remaining factor. Apply Minkowski in the two directions used above and test a single tensor to obtain equality.

For necessity use normalized disjoint $y$ coordinates. Translates of a fixed compactly supported function with disjoint supports have identical Fourier moduli. The quotient of the two norms grows as $n^{1/a-1/p}$ if $a<p$. Modulate a function with compactly supported Fourier transform so that the frequency supports are disjoint. The quotient now grows as $n^{1/p'-1/a}$ if $a>p'$. The phase factors and dilation preserve these conclusions.
\end{proof}

\topic{Two uses of the exponent $a$}
For $X=L^a(\Sigma)$ the variable $y$ records the coefficients. In this case
\[
 \|U(t)\|_{L^1_x(X)\to L^\infty_x(X)}=(4\pi|t|)^{-d/2}
 \quad\text{and}\quad
 \|U(t)f\|_{L^a_y(L^2_x)}=\|f\|_{L^a_y(L^2_x)}
\]
for every $1\le a<\infty$. With the opposite order $L^2_x(L^a_y)$, Corollary~\ref{cor:laplace} at $p=2$ requires $a=2$ if $\Sigma$ has arbitrarily many disjoint sets of positive finite measure.

For the scalar Laplacian on $L^a(\R^d)$, $a$ is the spatial exponent. Removing the two phases as in the proof reduces boundedness at a fixed nonzero time to an $L^a$ bound for the Fourier transform. The dilation $f(x)\mapsto f(rx)$ scales the input by $r^{-d/a}$ and its transform by $r^{-d/a'}$. A uniform inequality for all $r>0$ forces $a=2$.

\topic{A sharp forced estimate at a fixed time}
For $iu'+Au=f$ and $u(0)=\alpha$ take $\alpha\in E_a\cap Z_1$, $f\in L^1(0,t;E_a)$ with measurable $Z_1$ norm. At time $t>0$ the mild solution satisfies
\begin{equation}\label{eq:freeforce}
 \|u(t)\|_{Z_\infty}
 \le (4\pi)^{-d/2}
 \left(t^{-d/2}\|\alpha\|_{Z_1}
 +\int_0^t(t-s)^{-d/2}\|f(s)\|_{Z_1}\dd s\right).
\end{equation}
Test the state integral by the observation functionals and apply \eqref{eq:freeconstant} with $p=1$. This proves the inequality. There is also an exact assertion for a prescribed size of the data.

\pstep{Sharpness}
Fix $B\ge0$ and a measurable function $b\ge0$. Among $\|\alpha\|_{Z_1}\le B$ and $\|f(s)\|_{Z_1}\le b(s)$, the supremum of the left side is the right side with $B,b$ inserted. To prove this, let $\phi$ be a nonnegative smooth bump of integral one and let $v$ be a unit vector in $L^a(\Sigma)$. For $r>0$ set
\[
 \phi_r(z)=e^{i|z|^2/(4r)}\phi(z)v,\qquad
 \alpha=B\phi_t,\qquad
 f_n(s)=i\min\{b(s),n\}\one_{\{0<s<t-1/n\}}\phi_{t-s}.
\]
At $x=0$ the spatial phases cancel. The factor $i$ cancels $-i$ in the source integral. Each truncated solution is continuous in $x$ and attains the corresponding upper bound at zero. Monotone convergence proves the assertion.

\pstep{Why the time integral matters}
If $d\ge2$ and $b(s)=1$ near $t$, this supremum is infinite. For a particular source the oscillations may still cancel. Section~\ref{sec:causal} retains that cancellation by estimating the full time integral.

\subsection{Which operators satisfy the tests?}\label{sec:models}
The resolvent conditions make sense for every closed densely defined $A$. Finiteness is a property to be proved. On a nonatomic space, for example, $A=0$ gives $U(t)=C(t)=I$ and $S(t)=tI$, so none maps $L^1$ to $L^\infty$ at positive times. The next examples show how to verify the tests without differentiating a resolvent.

\topic{Anisotropy and an arbitrary internal operator}
Let $Q$ be a real invertible symmetric $d$ by $d$ matrix and let $B$ be any self-adjoint operator on a nonzero Hilbert space $H$. On $L^2(\R^d;H)$ define $A$ by the joint spectral calculus,
\[
 \widehat{Au}(\xi)=(\xi^{\mathsf T}Q\xi+B)\widehat u(\xi).
\]
Use the maximal spectral domain of the sum. The matrix can have both signs. The operator $B$ can have continuous spectrum, or it can be a Laplacian on a separate domain with self-adjoint boundary conditions. Put $\gamma_p=d(1/p-1/2)$ and
\[
 c_p(Q)=(4\pi)^{-\gamma_p}|\det Q|^{-(1/p-1/2)}
      \left(\frac{p^{1/p}}{(p')^{1/p'}}\right)^{d/2},
\]
with the limiting value of the parenthesis at $p=1$. Then
\begin{equation}\label{eq:anisotropic}
 D_p(U_+,\gamma_p)=c_p(Q),\qquad
 \|e^{itA}\|_{p\to p'}=c_p(Q)|t|^{-\gamma_p}.
\end{equation}
In particular \eqref{eq:forceSchr} has coefficient $(4\pi)^{-d/2}|\det Q|^{-1/2}$ at $p=1$. Setting $Q=I$ and $B=0$ gives $A=-\Delta$. The other Schr\"odinger sign has the same norms.

\begin{proof}
The internal factor $e^{itB}$ is unitary pointwise. Diagonalize $Q$ orthogonally and dilate each coordinate by the square root of the absolute eigenvalue. The input and output Jacobians give the determinant factor. With signs $\pm1$ on the diagonal, the product of free kernels reduces, after multiplication by phases and a reflection, to a scaled Fourier transform. Beckner's sharp scalar inequality \cite{Beckner} gives the displayed factor, as in Corollary~\ref{cor:laplace}. In orthonormal coordinates, Minkowski moves $\ell^2$ outside $L^{p'}$ and back inside $L^p$. This proves the same bound for $H$. A single unit vector times a scalar extremizing sequence proves equality.
\end{proof}

\topic{A variable coefficient example}
Let $M$ be multiplication by a strongly measurable unitary field on a separable $H$. The operator $M^{-1}AM$ with domain $M^{-1}D(A)$ has exactly the same three propagator norms whenever the families exist, since $M$ is an isometry on every $L^p(H)$. In the scalar case $M=e^{i\chi(x)}$ with smooth real $\chi$, conjugation of $-\Delta$ gives the magnetic operator $\sum_j(-i\partial_j+\partial_j\chi)^2$. This is the pure gauge case. General magnetic fields or potentials need their own tests.

\topic{A wave with a bounded source operator but unbounded displacement}
For $A=-\partial_x^2$ the formula on page~\pageref{opening} and Corollary~\ref{cor:forcedW} give, when $\alpha=0$,
\[
 \|w(t)\|_\infty\le\tfrac12\|\beta\|_1+
                         \tfrac12\int_0^t\|f(s)\|_1\dd s.
\]
Both halves are sharp. A translated spike excludes any displacement term with an $L^1$ input. More generally for $p<2$ the same spike excludes $C(t):L^p\to L^{p'}$, whereas convolution with $\one_{[-t,t]}/2$ gives $\|S(t)\|_{p\to p'}\le (2t)^{2/p'}/2$ by Young's inequality. Dilation gives the exact power $2/p'$ of $t$.

\topic{A wave with both endpoint estimates}
Consider the beam equation $w''+\partial_x^4 w=f$ on the line. Now $\sqrt A=-\partial_x^2$ and $C(t)$ is the average of two free Schr\"odinger groups. Its kernel is
\[
 k_t(x)=(4\pi t)^{-1/2}\cos\big(x^2/(4t)-\pi/4\big),\qquad t>0.
\]
Testing by an approximate identity gives $\|C(t)\|_{1\to\infty}=(4\pi t)^{-1/2}$. The kernel of $S(t)$ is $\int_0^t k_r(x)\dd r$. Dilation and the same test give
\[
 \|S(t)\|_{1\to\infty}=c_*t^{1/2},\qquad
 c_*=\sup_{y\in\R}\left|\int_0^1 k_r(y)\dd r\right|,\qquad
 (2\pi)^{-1/2}\le c_*\le\pi^{-1/2}.
\]
The lower bound uses $y=0$ and the upper bound integrates the modulus estimate. In \eqref{eq:forceWave} take $\delta=1/2$, $\eta=-1/2$. The state norms are $1$ and $t$ by the spectral theorem. Interpolation gives the full conjugate range, and dilation of each kernel fixes its time exponent. Here the displacement term decays and the velocity term grows.

\section{The exact norm of the retarded integral}\label{sec:causal}
For two consecutive source intervals, the observation on the first interval only sees the first input. The observation on the second can see both. A discretization of this relation gives a triangular matrix. The point is to recover the best continuous bound from its norm while keeping the time order exactly.

\subsection{Continuous and discrete norms}
Keep the observation spaces $\mathcal D,\mathcal G,Y,G,Z$ of Section~\ref{sec:sharp}. Put $K(t)=e^{-\rho t}T(t)$ where $T$ is any of the three evolutions in \eqref{eq:transforms} and assume $\|K(t)\|\le M(1+t)^\nu$ on $E$ for $\nu\ge0$. Write
\[
 \mathcal V_K f(t)=\int_0^t K(t-s)f(s)\dd s,\qquad
 \mathcal B(f,g)=\int_0^\infty g(t)\big(\mathcal V_K f(t)\big)\dd t .
\]
For $1\le u,v\le\infty$ let $\mathfrak R_{u,v}(K)$ be the least constant in
\begin{equation}\label{eq:Bbound}
 |\mathcal B(f,g)|\le \mathfrak R_{u,v}(K)
 \|f\|_{L^u_t Y}\|g\|_{L^{v'}_t G}
\end{equation}
for compactly supported interval step functions with values in the respective test spaces. The least bound may be infinite.

\topic{What the tested constant measures}
Fix a test source $f$. The output is continuous in $E$. Its $L^v_t Z$ norm equals the supremum of the pairings in \eqref{eq:Bbound} over unit tests $g$. To see this, first work on a compact time interval. At each rational level the set where the observation norm exceeds that level is a union of open sets, one per functional. A countable subcover suffices. Thus we may take a countable supremum of continuous scalar moduli.

Take finite maxima and select a maximizing functional with the appropriate scalar phase on each measurable piece. Scalar duality now gives the asserted norm. Conditional averages of the selected tests on interval partitions preserve the norm bound and approximate the pairings. Exhausting the half-line proves the claim.

When $u<\infty$ and the outputs belong to a Banach function space $L^v_t Z$ with this norm, the constant is therefore the operator norm on completing the inputs. At $u=\infty$ we keep the indicated test class.

\subsection{The triangular matrix}
Take $J=N^2$ consecutive intervals of length $h=1/N$. Subdivide each interval into $R$ pieces, so the fine mesh is $1/\lambda$ with $\lambda=RN$. The data are constant on each of the $J$ original intervals. For a sequence $f=(f_k)_{0\le k<J}$ use the norm
\[
 \|f\|_{\ell_h^uY}=\left(h\sum_{k=0}^{J-1}\|f_k\|_Y^u\right)^{1/u}
\]
with maximum for $u=\infty$. Define
\[
 W_m=\lambda^m P_m(H,\lambda+\rho),\qquad
 \mathcal B_{N,R}(f,g)=
 \lambda^{-2}\!\!\sum_{0\le i\le j<RJ}
 g_{\lfloor j/R\rfloor}\big(W_{j-i+1}f_{\lfloor i/R\rfloor}\big).
\]
Let $D_{N,R}$ be the least bound of this form for $\ell_h^u Y$ and $\ell_h^{v'}G$. Only one value of the resolvent parameter occurs in the matrix. In the undamped case its entries are powers for the group and the recurrence \eqref{eq:wavegrid} for the wave.

For instance, at $R=1$ the first three rows of operators, before multiplication by $\lambda^{-2}$ and pairing with the tests, are
\[
 \begin{pmatrix}W_1&0&0\\ W_2&W_1&0\\ W_3&W_2&W_1\end{pmatrix}
 \begin{pmatrix}f_0\\f_1\\f_2\end{pmatrix}.
\]
The diagonal term $W_1$ accounts for source and observation in the same interval. For $R>1$ we repeat the data on the fine mesh. In the proof this reduces the relative variance of the lengths of the random intervals.

\begin{theorem}\label{thm:causal}
For all the indicated exponents and each $N,R$,
\[
 D_{N,R}\le(1+1/R)\mathfrak R_{u,v}(K),\qquad
 \boxed{\ \mathfrak R_{u,v}(K)=\lim_{N\to\infty}D_{N,R_N}\ }
\]
for every sequence of positive integers $R_N\to\infty$. If $u\ge2$ and $v'\ge2$, the factor $1+1/R$ can be replaced by one and the limit holds also for $R_N=1$. The formulas allow infinite norms.
\end{theorem}

\begin{proof}
\pstep{Sampling the source and observation at the same random times}
Let $P(t)$ be a Poisson process of rate $\lambda$, $P(0)=0$. Extend the sequences by zero beyond their last block and put
\[
 \widetilde f(t)=f_{\lfloor P(t)/R\rfloor},\qquad
 \widetilde g(t)=g_{\lfloor P(t)/R\rfloor}.
\]
These are compactly supported step functions almost surely. For $0<s<t$ the joint probability of $P(s)=i$ and $P(t)=j$ is
\[
 e^{-\lambda s}\frac{(\lambda s)^i}{i!}
 e^{-\lambda(t-s)}\frac{(\lambda(t-s))^{j-i}}{(j-i)!},\qquad j\ge i.
\]
Integrate in $s$ and $r=t-s$ separately. The first factor integrates to $1/\lambda$. The integral of the second factor against $K(r)$ is $W_{j-i+1}/\lambda$ by the Laplace formula. Therefore
\begin{equation}\label{eq:Poisson}
             \mathcal B_{N,R}(f,g)=\E\,\mathcal B(\widetilde f,\widetilde g).
\end{equation}
There are finitely many pairs, and the exponential weights dominate the polynomial growth of the state kernel for each pair. This justifies the integrations without assuming any integrability in the observation norm.

\pstep{Random interval lengths}
Each block length $L_k$ is the sum of $R$ exponential waiting times. Its mean is $h$ and $\E(L_k/h)^2=1+1/R$. For finite $u$ and a nonzero sequence the squared ratio of the random norm to the discrete norm equals
\[
 \left(\sum_k a_k L_k/h\right)^{2/u},\qquad
 a_k=\frac{\|f_k\|_Y^u}{\sum_l\|f_l\|_Y^u}.
\]
The average in parentheses has mean one and second moment at most $1+1/R$ by convexity. For $u\ge2$ Jensen gives expected squared ratio at most one. For $1\le u<2$ the bound is $(1+1/R)^{1/u}$ by the second moment. For $u=\infty$ the maximum is unchanged. Apply the same argument to $g$, then Cauchy--Schwarz in \eqref{eq:Poisson}. This proves the finite comparison.

\pstep{Deterministic limit}
Given fixed compactly supported step functions, choose right-continuous representatives and sample them at $kh$. Their discrete norms converge to the two continuous norms, also for the maximum. On the active indices $j-i\le C\lambda$, with $C$ independent of $N,R$. The operator $W_{j-i+1}$ averages $K$ at a gamma time of mean $(j-i+1)/\lambda$ and variance $(j-i+1)/\lambda^2$. For the finite list of inputs this gives
\[
 \max_{0\le l\le C\lambda}
 \|W_{l+1}x-K(l/\lambda)x\|_E\longrightarrow0.
\]
Indeed use uniform continuity on $[0,C+2]$, Chebyshev's inequality and uniform moments of order greater than $2\nu+2$ for the tails. The total weight $\lambda^{-2}$ times the number of active pairs is bounded. After this replacement the form is a triangular Riemann sum of mesh $1/\lambda$, with the two tests evaluated at left block endpoints within $h$ of the fine nodes. The diagonal and the strips meeting the finitely many discontinuities have area tending to zero. The sums thus converge to $\mathcal B(f,g)$. Take the supremum over these fixed tests after passing to the lower limit. This proves $\mathfrak R_{u,v}(K)\le\liminf D_{N,R_N}$ for any $R_N\ge1$, including the infinite case. Combine with the upper estimate.
\end{proof}

\topic{The diagonal at the endpoint}
For $K(t)=1$ on the scalar field the continuous $L^1$ to $L^\infty$ norm is one. Taking both sequences supported on the same single block gives the quotient $R(R+1)/(2R^2)$. On two strictly ordered blocks it is one. More generally the diagonal entries in the displayed matrix come from two ordered observations within one holding interval. Omitting them changes the expectation identity.

\topic{A kernel with decay}
If $K(t)=e^{-t}I$ on a nonzero Banach state space, then $W_m=(\lambda/(\lambda+1))^m I$. The continuous $L^2$ to $L^2$ norm is one by Young's inequality and testing a unit vector on $[0,L]$ as $L\to\infty$. For a direct check take $R=1$ and constant unit vectors and norming functionals on all $J$ cells. The quotient is
\[
 \frac1N\sum_{m=1}^J\left(1-\frac{m-1}J\right)
 \left(\frac N{N+1}\right)^m \longrightarrow1
\]
by the geometric series and its first moment. This also checks the index $j-i+1$ and the normalization.

\topic{Restrictions and wave forcing}
Extension of the source and the tests by zero bounds every restriction to $[0,L]$ by the full half-line norm. In the other direction the supremum of all finite-interval constants is the half-line norm, since every test pair has compact support. For \eqref{eq:schr} the unimodular factor $-i$ has no effect on this norm. For \eqref{eq:wave} it is the sine sequence $S_m$ that must be used for the forcing.

\section{Sectorial operators and regularized evolution}\label{sec:sectorial}\label{euler}
So far we have assumed that the group or cosine family exists on $E$. Suppose instead that only smoother data should be propagated. For $s\ge0$ we start the evolution at $(I+A)^{-s}x$ and ask for the least $M$ in a bound $M(1+t)^\nu\|x\|$. Theorem~\ref{thm:G} answers this question by a maximum over discrete times. A sum over those times gives the optimal spacetime constant.

We first explain why the distinction is necessary. For background on functional calculus, cosine families and groups see \cite{ArendtLaplace,CioranescuKeyantuo,HaaseCos,RozendaalGroup}.
\subsection{Why a bounded holomorphic calculus does not suffice}

For $0<\theta<\pi$, write $\Sigma_\theta=\{z\ne0:|\arg z|<\theta\}$. A densely defined closed operator $A$ is sectorial of angle $\omega$ if its spectrum lies in $\overline{\Sigma_\omega}$ (with the positive half-axis used at angle zero), and for each $\theta>\omega$,
\[
 \sup_{z\notin\overline{\Sigma_\theta},\ z\ne0}\norm{z(z-A)^{-1}}<\infty.
\]
Sectoriality of angle less than $\pi/2$ gives an analytic heat semigroup $e^{-tA}$ under the standard dense-domain assumptions. Bounded $H^\infty$ calculus, bounded imaginary powers, Schr\"odinger group generation, and wave cosine generation are different properties. In particular, $A^{it}=e^{it\log A}$ for a suitable invertible sectorial operator does not mean $e^{itA}$.

A $C_0$-group is a strongly continuous representation $U(t)$ of $(\R,+)$ by bounded invertible operators. Its norm is bounded on compact time intervals by the uniform boundedness principle. A cosine family $C(t)$ is strongly continuous, $C(0)=I$, and satisfies $C(t+s)+C(t-s)=2C(t)C(s)$. If $iB$ generates a $C_0$-group and $A=B^2$, then $C(t)=(e^{itB}+e^{-itB})/2$ has generator $-A$. The converse is not automatic. By Haase \cite{HaaseCos}, if $-A$ generates a bounded cosine family on a UMD space, then $iA^{1/2}$ generates a bounded $C_0$-group.

\subsection{Generation and regularization}
The abstract Cauchy problems \eqref{eq:schr} and \eqref{eq:wave} have a long history. Lions introduced distribution semigroups in 1960. Da Prato studied regularizable semigroups in 1966. Sova \cite{Sova} in 1966 and Da Prato and Giusti \cite{DPGi} in 1967 gave the cosine generation criterion independently. Fattorini's 1969 work on the square-root reduction for $L^p$ used the Hilbert transform \cite{FattII}. See the historical notes in \cite[pp.~231--232 and 238]{ArendtLaplace}, Fattorini's monographs \cite{Fatt} and the treatment of regularized partial differential equations in \cite{HHN}.

The distinction between two regularizations matters here. Time integration changes the order of the integrated family. Spatial smoothing acts on the data by $(I+A)^{-s}$. For the scalar Schr\"odinger obstruction, the cosine resolvent criterion, the square-root reduction and scalar integrated orders, see \cite[Theorems 3.9.4, 3.15.3, 3.16.7, 8.3.9 and 8.3.12]{ArendtLaplace}. The type and cotype calculus in \cite{RozendaalGroup} starts with a group. The remainder of this section tests existence and optimal bounds after spatial smoothing.

For comparison, the operator sum theorems of Da Prato and Grisvard \cite{DPG} and Dore and Venni \cite{DV}, and the multiplier criterion of Weis \cite{Weis}, give routes to time regularity under their respective hypotheses. In the undamped equations a forcing can follow a homogeneous orbit exactly. This yields a direct obstruction to the corresponding same-space estimates.

The next example separates the bounded holomorphic calculus from oscillatory generation even in a Hilbert space.

\begin{proposition}\label{prop:jordan}
There exists a densely defined invertible operator $A$ on a Hilbert space with positive real spectrum, sectorial angle zero, and bounded $H^\infty(\Sigma_\theta)$ calculus for every $\theta>0$, for which the formal spectral-block operators $e^{itA}$ and $e^{itA^{1/2}}$ are unbounded for every $t\ne0$. Moreover, the formal cosine $\cos(tA^{1/2})$ is unbounded at some nonzero times.
\end{proposition}
\begin{proof}
\pstep{Step 1. The operator and its resolvent} Take $E=\ell^2(\N;\C^2)$ with the standard Hilbert norm and let
\[
 J=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad A_n=n^2(I+J),\qquad
 A=\bigoplus_{n\ge1}A_n,
\]
on the domain $D(A)=\{x:\sum_n n^4\norm{x_n}_{\C^2}^2<\infty\}$. Because $I+J$ and its inverse $I-J$ are bounded, this is the natural maximal domain, and $A$ is closed and densely defined. For $z\ne n^2$,
\[
 (z-A_n)^{-1}=(z-n^2)^{-1}I+n^2(z-n^2)^{-2}J.
\]
For each fixed $z\notin\{n^2:n\ge1\}$, the block resolvents are uniformly bounded, and $\sup_n n^2\norm{(z-A_n)^{-1}}<\infty$, so they assemble to the resolvent on $E$. Thus the spectrum is exactly the positive eigenvalue set. If $z\notin\overline{\Sigma_\theta}$, elementary planar geometry gives $|z-n^2|\ge c_\theta(|z|+n^2)$. Hence $|z|\norm{(z-A_n)^{-1}}$ is bounded uniformly in $n$ and $z$. This proves sectoriality of angle zero.

\pstep{Step 2. The bounded holomorphic calculus} For a bounded holomorphic function $h$ on $\Sigma_\theta$, the finite-dimensional holomorphic functional calculus gives
\[
 h(A_n)=h(n^2)I+n^2h'(n^2)J,
\]
because $J^2=0$. The disk centered at $n^2$ with radius $c_\theta n^2$ lies in the sector, so the Cauchy derivative estimate bounds $n^2|h'(n^2)|$ by $C_\theta\norm h_\infty$. The block action therefore defines a bounded operator $h(A)$, with norm $\le C_\theta\norm h_\infty$. It agrees on finite-coordinate vectors with the sectorial holomorphic calculus (apply the defining contour integral first to decaying holomorphic functions). The bounded extension is the $H^\infty$ calculus, as is also seen by regularizing a bounded $h$ and using the uniform block bound. The square root, by the same Jordan-block computation, is $A_n^{1/2}=n(I+J/2)$.

\pstep{Step 3. The oscillatory functions} On a single block the exponential is explicit.
\begin{align*}
 e^{itA_n}&=e^{itn^2}(I+itn^2J),\\
 e^{itA_n^{1/2}}&=e^{itn}(I+itnJ/2),\\
 \cos(tA_n^{1/2})&=\cos(nt)I-\tfrac12nt\sin(nt)J.
\end{align*}
Test the first two formulas on $(0,1)$ and let $n\to\infty$. Their norms diverge for every nonzero $t$. At $t=\pi/2$ use odd $n$ in the cosine formula. No bounded group or cosine family with these block actions can exist. In particular a hypothetical group generated by $iA$ would restrict on each finite coordinate block to its finite-dimensional exponential, by uniqueness of classical solutions there. The same applies to the square root and to the wave equation. This proves the assertion without using an unbounded functional calculus for the oscillatory functions.
\end{proof}
The distinction between the sectorial holomorphic calculus and oscillatory generation is foundational. Compare \cite{HaaseCos,ArendtLaplace,RozendaalGroup}. Proposition~\ref{prop:jordan} is an explicit example that keeps positive real spectrum, sectorial angle zero and a bounded holomorphic calculus while losing both oscillatory exponentials. The Jordan-block mechanism itself is not new.

Conversely, an oscillatory group can act isometrically on a space that is not Hilbertian.

\begin{example}\label{ex:diag}
Let $1<a<\infty$, let $\lambda_j\ge1$ be real, and define $A(x_j)=(\lambda_jx_j)$ on $E=\ell^a$, with domain $\{x:(\lambda_jx_j)\in\ell^a\}$. The operator is sectorial of angle zero and has a contractive bounded holomorphic calculus for bounded functions on a sector containing the positive axis. Indeed the resolvent bound follows coordinatewise from the distance estimate used above, and $h(A)$ is the diagonal multiplier $h(\lambda_j)$. Its group is
\[
 e^{itA}x=(e^{it\lambda_j}x_j)_j,
\]
which is isometric for every $t$. Strong continuity follows from dominated convergence in the summable $a$-th powers. The cosine and half-wave with $\sqrt{\lambda_j}$ are also contractive and isometric, respectively. This standard diagonal example (compare \cite{ArendtLaplace}) is non-Hilbert for $a\ne2$, and demonstrates that abstract oscillatory generation does not characterize Hilbert spaces. The diagonal model has no spatial integrability gain of the kind used in Theorem~\ref{rigid}.
\end{example}

\subsection{How much smoothing suffices?}
Let $A$ be densely defined and sectorial of angle $<\pi$ on a complex Banach space $E$. Fix $s,\nu\ge0$ and write $C_s=(I+A)^{-s}$. For $t\ge0$ let $U(t)x$ denote the homogeneous solution with initial value $C_s x$ and, for the wave, zero initial velocity. The choice $s=0$ leaves the data unchanged.

For $N=2^j$ and $0\le k\le N^2$ set
\[
 V_{N,k}=
 \begin{cases}
 (I-iA/N)^{-k}C_s &\text{for \eqref{eq:schr}},\\[3pt]
 \tfrac12\big[(I-i\sqrt A/N)^{-k}+(I+i\sqrt A/N)^{-k}\big]C_s
       &\text{for \eqref{eq:wave}} .
 \end{cases}
\]
Write $M_{s,\nu}$ for the least $M$ such that a strongly continuous regularized solution family in the sense of Section~\ref{sec:steps} satisfies $\|U(t)\|\le M(1+t)^\nu$. Set $M_{s,\nu}=\infty$ if no such family exists with a finite bound. A missing resolvent gives an infinite test value at that scale.

\begin{maintheorem}\label{thm:G}
For either equation,
\[
  M_{s,\nu}=\lim_{j\to\infty}\max_{0\le k\le N^2}
                    \frac{\|V_{N,k}\|}{(1+k/N)^\nu}.
\]
If $M_{s,\nu}<\infty$, then for every lower semicontinuous extended seminorm $\Phi$ on $E$ and every $1\le Q<\infty$,
\[
 \sup_{\|x\|_E\le1}\left(\int_0^\infty\Phi(U(t)x)^Q\dd t\right)^{1/Q}
   =\lim_{j\to\infty}\sup_{\|x\|_E\le1}
       \left(\frac1N\sum_{k=1}^{N^2}\Phi(V_{N,k}x)^Q\right)^{1/Q}.
\]
Both identities allow the value infinity.
\end{maintheorem}
\inwords A maximum over steps controls growth. To recover a spacetime constant, one must follow the same datum through the sum.

The maximum tests existence with the stated growth bound. The sum measures a whole orbit, with the same initial vector at every step. For the wave, we average the two signs before taking either norm. Taking $\Phi(v)=\|v\|_{L^R_x(X)}$ gives a spacetime estimate. Theorems~\ref{EulerT} and~\ref{observe} prove the two identities, also for the individual half-waves and the opposite Schr\"odinger sign.

\subsection{One resolvent per sign and scale}\label{sec:steps}
Let $A$ be densely defined sectorial of angle $<\pi$ on a complex Banach space $E$, in the positive-sector convention. In this section we abbreviate the smoothing operator $C_s=(I+A)^{-s}$ by $C$. The evolution itself is denoted by $U(t)$, also in the cosine case. For the first-order equation take $B=\pm iA$ or $\pm iA^{1/2}$. The sign is tested separately. For the cosine take $B=iA^{1/2}$, so $B^2=-A$. Write $R(z,B)=(z-B)^{-1}$. For each dyadic integer $N=2^j$ define
\[
 Q_\pm=(I\mp B/N)^{-1},\qquad
 V_{N,k}=
 \begin{cases}
 Q_+^k C &\text{for first order},\\[2pt]
 (Q_+^k+Q_-^k)C/2 &\text{for the cosine},
 \end{cases}
 \qquad 0\le k\le N^2 .
\]
For each $N$ only the indicated resolvents are required. A missing pole makes the corresponding test infinite. For the cosine all the entries can instead be generated by
\[
 V_0=C,\quad V_1=(I+A/N^2)^{-1}C,\quad
 V_{k+1}=(I+A/N^2)^{-1}(2V_k-V_{k-1})\quad(k\ge1).
\]
Thus this test needs only a resolvent of $A$ on the negative real axis.

A regularized evolution means a strongly continuous $U(t)$, $t\ge0$, with $U(0)=C$ and, respectively,
\[
 U'(t)x=U(t)Bx\quad(x\in D(B)),\qquad
 U''(t)x=-U(t)Ax,\quad U'(0)x=0\quad(x\in D(A)).
\]
The family constructed below commutes with the resolvents of $A$, so these are also the usual evolution equations on the indicated cores. Denote the least bound in $\|U(t)\|\le M(1+t)^\nu$ by $M_{s,\nu}$, with value infinity if there is no such family.

\begin{theorem}\label{EulerT}
For each of the above evolutions,
\[
 \boxed{\displaystyle
 M_{s,\nu}=\lim_{j\to\infty}\ \max_{0\le k\le N^2}
              \frac{\|V_{N,k}\|}{(1+k/N)^\nu},\qquad N=2^j .}
\]
In particular a bounded subsequence suffices. No unregularized group on $E$ is assumed.
\end{theorem}
\begin{proof}
\pstep{Necessity and the constant}
For first order the Laplace transform $F(z)$ satisfies $F(z)(z-B)x=Cx$. For $B=\pm iA^{1/2}$ all positive poles are available by sectoriality. For $B=\pm iA$ we explain why a missing positive pole is impossible even with regularization.

Initially, near any available pole in $\Re z>0$, $F(z)=CR(z,B)$. Such poles exist by sectoriality, by choosing $z$ close in argument to the imaginary ray corresponding to the negative real axis for $A$. Thus $F$ commutes with a fixed resolvent and $(z-B)F(z)=C$ on the entire right half-plane by analytic continuation, first on $D(B)$ and then by closedness.

Multiply by $(1+A)^{-(m-s)}$ for an integer $m>s$ to replace $C$ by $D=(1+A)^{-m}$. For real $z>0$, write $B=cA$, $c=\pm i$. The rational identity
\[
 D=(1+z/c)^{-m}I+(z-B)K
\]
has $K$ a rational function of $A$ mapping into $D(A)$, since division of the difference by $z-c\,\cdot$ removes the apparent pole and gives decay of order one. Subtracting $K$ from the modified transform and dividing by the scalar coefficient gives a two-sided inverse of $z-B$. This also proves uniqueness by Laplace transformation. For the cosine, directly $F(z)=z(z^2+A)^{-1}C$ on $z>0$, the half-sum of the two regularized resolvents.

Differentiating these transforms $k-1$ times at $N$ gives for $k\ge1$
\[
 V_{N,k}=\int_0^\infty U(t)\frac{N^k t^{k-1}e^{-Nt}}{(k-1)!}\dd t .
\]
The density is that of a gamma variable $Y$ of mean $k/N$ and variance $k/N^2$. The ratio $Z=(1+Y)/(1+k/N)$ satisfies $\E(Z-1)^2\le1/(4N)$ and has uniformly bounded moments of every fixed integer order by the gamma moment formula. Hence $\E Z^\nu\to1$ uniformly in $k$ by truncation. As $V_{N,0}=C$, the limit superior of the maxima is at most $M_{s,\nu}$.

\pstep{Sufficiency without a compactness assumption}
Take a subsequence with bounded maxima approaching their lower limit. Join the values $V_{N,k}$ linearly at $t=k/N$ to form $V_N$ on $[0,N]$. These maps are uniformly bounded on every compact time interval. All entries commute. With $h=1/N$, on $((k-1)h,kh)$ the first-order derivative is $V_{N,k}B$ on $D(B)$. Hence on $D(B^2)$
\[
 \|V_N'(t)x-V_N(t)Bx\|\le C_T h\|B^2x\|,\qquad 0<t<T .
\]
For the cosine the recurrence gives, on $D(A)$,
\[
 V'_N(t)x=-h\sum_{j=1}^k V_{N,j}Ax,\qquad
 \left\|V'_N(t)x+\int_0^t V_N(u)Ax\dd u\right\|
                      \le 2 C_T h\|Ax\|.
\]
Indeed the integral to $kh$ is the trapezoidal sum, whose difference from the right-endpoint sum telescopes. The last partial interval costs at most $C_T h\|Ax\|$. The derivative inequalities hold away from the nodes.

\pstep{Comparing two meshes} Compare the meshes $N,L$ by integrating the derivative of $V_N(t-u)V_L(u)x$ for $0\le u\le t$. In the first-order case the terms with $B$ cancel. In the cosine case the two leading integrals agree by associativity of convolution,
$(\one*V_N)*V_L=V_N*(\one*V_L)$ with $\one(t)=1$ on the half-line. Commutation with the generators on their domains justifies moving $B$ or $A$ to $x$. Consequently
\[
 \sup_{0\le t\le T}\|(V_N(t)-V_L(t))Cx\|
 \lesssim_T (N^{-1}+L^{-1})
 \begin{cases}\|B^2x\| &\text{for first order},\\
               \|Ax\| &\text{for the cosine}.
 \end{cases}
\]
The test domains are dense by the resolvent identity and dense definition, and $C$ has dense range. Uniform boundedness on compact intervals extends strong convergence from this dense set to $E$. The limit $U$ is strongly continuous. Integrating the defect identities proves the equations, using graph density of $D(B^2)$ in $D(B)$ for first order. The resolvent commutation passes to the limit. At every fixed time, the two adjacent weights converge to $(1+t)^\nu$, giving the lower-limit constant as a bound. Together with necessity this proves the formula, including the case of infinity.
\end{proof}

\subsection{Spacetime observations}
Suppose $M_{s,\nu}<\infty$ for some $\nu$. Let $\Phi:E\to[0,\infty]$ be a lower semicontinuous extended seminorm. A typical choice on $E=L^2(\R^m;X)$ is $\Phi(g)=\|g\|_{L^R(\R^m;X)}$, with value infinity outside $L^R$, by subsequence convergence and Fatou. For $1\le Q<\infty$ write
\[
 \mathcal C_Q=\sup_{\|x\|_E\le1}
          \left(\int_0^\infty \Phi(U(t)x)^Q\dd t\right)^{1/Q}.
\]

To recover $\mathcal C_Q$, we sum the $Q$th powers of the observations along each discrete orbit before taking the supremum over the initial data.
\begin{theorem}\label{observe}
With the entries of Theorem~\ref{EulerT},
\[
 \boxed{\displaystyle
 \mathcal C_Q=\lim_{j\to\infty}\ \sup_{\|x\|_E\le1}
       \left(\frac1N\sum_{k=1}^{N^2}\Phi(V_{N,k}x)^Q\right)^{1/Q},
                         \qquad N=2^j .}
\]
Every finite expression is bounded above by the continuous constant. The assertion includes infinity.
\end{theorem}
\begin{proof}
The densities in the proof of Theorem~\ref{EulerT} form a partition of unity after division by $N$,
\[
      \frac1N\sum_{k=1}^{\infty}
             \frac{N^k t^{k-1}e^{-Nt}}{(k-1)!}=1 .
\]
Jensen's inequality for the lower semicontinuous convex function $\Phi^Q$ proves the upper bound. For fixed $x$ and $t>0$ use $k=\lceil Nt\rceil$. The gamma averages converge strongly to $U(t)x$ by continuity, concentration at $t$ and the polynomial bound with the gamma moment formula. Set the step function equal to zero beyond time $N$. Lower semicontinuity and Fatou give the reverse inequality for each $x$ before taking the supremum. This order of the two operations requires no uniform convergence on the unit ball.
\end{proof}

\pstep{What the criterion gives for a forced equation}
In the first-order case a regularized datum $Cx$ and source $Cf(t)$ yield the mild solution
\[
 u(t)=U(t)x+\int_0^t U(t-r) f(r)\dd r
 \quad\text{of}\quad u'=Bu+Cf .
\]
For the cosine put $S(t)=\int_0^t U(r)\dd r$. The displacement for $u''+Au=Cf$ with data $Cx,Cy$ is $U(t)x+S(t)y+\int_0^t S(t-r)f(r)\dd r$. Differentiation on the respective domains and approximation prove the formulas. They control the state through the regularized inputs. Spacetime control needs a separate observation estimate as in Section~\ref{sec:causal}.

\subsection{Consistency and stability}
The formulas in Theorems~\ref{EulerT} and~\ref{observe} have a direct numerical meaning. With $h=1/N$ and first-order generator $B$, $V_{N,j}x$ is the result of implicit steps $(I-hB)u_j=u_{j-1}$ with $u_0=Cx$. For the cosine, apply implicit Euler to $u'=v$, $v'=-Au$ with zero initial velocity. Eliminating $v$ gives exactly the displacement recurrence there. The averaging of the two signs precedes the norm. For a real scalar frequency $\lambda$ the modulus of a Schr\"odinger step is $(1+h^2\lambda^2)^{-1/2}$. The method damps high frequencies.

For an existing polynomially bounded regularized evolution, the same gamma average gives for $t_j=jh\le T$, $x\in D(B^2)$,
\[
 \|V_{N,j}x-U(t_j)x\|\le C_{T,\nu}M_{s,\nu}\,h\,\|B^2x\|.
\]
For the cosine use $x\in D(A)$ and replace $B^2x$ by $Ax$. Taylor expansion about $t_j$ cancels the linear term. The remainder is bounded by a constant times
$\E[|Y-t_j|^2(1+T+Y)^\nu]$, with $Y$ of shape $j$ and rate $N$. Cauchy--Schwarz, the fourth central moment $(3j^2+6j)/N^4$ and uniform moments give $O_T(h)$. The zero step is exact. See \cite{GT} for rates in the semigroup setting.

Thus convergence on smooth data can coexist with growing operator norms. Theorem~\ref{observe} also recovers the spacetime constant by a time sum, with no rate asserted for its convergence. These facts concern time discretization. A spatial grid, spectral truncation or explicit time step requires a separate stability analysis.

\subsection{Sharp losses from two spectral values}
The following example evaluates the criterion without checking high powers. Take an $\ell^p$-sum, $1\le p<\infty$, of pairs of any fixed nonzero Banach space, with diagonal action by scalar blocks
\[
 A_j=\begin{pmatrix}L_j&c_j\\0&L_j+\delta_j\end{pmatrix},\qquad
 L_j\to\infty,\quad L_j\ge1,\quad 0<\delta_j\le L_j,\quad 0\le c_j\le L_j .
\]
Use the maximal domain. The operator is sectorial of angle zero with bounded $H^\infty$ calculus on every positive sector. Indeed the off-diagonal entry of $f(A_j)$ is $c_j$ times the divided difference of $f$, bounded by $C_\theta c_j\|f\|_\infty/L_j$ by Cauchy's estimate on the spectral segment. The same bound for the scaled exterior resolvent gives sectoriality. Truncation to finitely many blocks gives density.

\begin{proposition}\label{pairs}
For $\rho=1$ or $1/2$, the estimate
$\|(I+A)^{-s}e^{it A^\rho}\|\lesssim(1+|t|)^\nu$ holds exactly when
\[
 \sup_j L_j^{-s}\frac{c_j}{\delta_j}
 \min\{1,(\delta_j L_j^{\rho-1})^{\min(\nu,1)}\}<\infty .
\]
The same criterion holds with cosine in place of the exponential.
\end{proposition}
\begin{proof}
On finite blocks take the divided difference of $f(x)=(1+x)^{-s}e^{itx^\rho}$. The change of the weight contributes at most $C_s c_j L_j^{-1-s}$, uniformly bounded. The two frequencies differ by $\omega\asymp\delta_jL_j^{\rho-1}$. The supremum of $|e^{it\omega}-1|/(1+|t|)^\nu$ is comparable to $\min(1,\omega^{\min(\nu,1)})$, by splitting at $1/\omega$ and testing $t=1$ or $t=1/\omega$ as appropriate.

For cosine the difference has modulus $2|\sin(t\omega/2)\sin(t\Sigma/2)|$ where $\Sigma$ is the sum of frequencies, $\Sigma\ge2$ and $\Sigma\ge\omega$. If $\omega\le1$ and $\nu\ge1$, use $1\le t\le2$ and maximize the second sine there. Otherwise use $1/\omega\le t\le2/\omega$. The second sine has a uniformly positive maximum on either interval because its argument ranges over an interval of length at least $1/2$. This proves both lower bounds. The block estimates extend by density and local uniform boundedness, and necessity follows by testing individual blocks.
\end{proof}
For example $\delta_j=1$, $c_j=L_j^\eta\log L_j$ with $0<\eta<1$ and $L_j$ sufficiently large gives the first-order threshold $s>\eta$ for $\rho=1$, excluding equality for every $\nu$. Removing the logarithm includes equality. For $\rho=1/2$ the threshold without the logarithm is $s\ge\max(0,\eta-\min(\nu,1)/2)$. All these examples have a bounded holomorphic calculus.

\section{Semilinear equations and maximal regularity}\label{sec:nl}
There are two common ways to control $F(u)$. If $F$ is Lipschitz on bounded balls of $E$, a short time interval makes the integral map contractive. For critical nonlinearities the force may lie outside $E$. We then use a spacetime bound for the integral. We give the hypotheses for each approach separately.
\subsection{Mild solutions for groups and cosine families}
We first work in $E$ without a square root or a separate velocity space. Write $M_U(T)=\sup_{0\le t\le T}\|U(t)\|$ and $M_C(T)=\sup_{0\le t\le T}\|C(t)\|$ whenever the corresponding family exists. These numbers are locally finite.

Set $f=F(u)$ in both equations. A continuous function $u$ is a mild solution of \eqref{eq:schr} or \eqref{eq:wave} if it satisfies the corresponding integral equation below.
\begin{align}
 u(t)&=U(t)\alpha-i\int_0^tU(t-s)F(u(s))\dd s,\label{eq:duhU}\\
 u(t)&=C(t)\alpha+S(t)\beta+\int_0^t S(t-s)F(u(s))\dd s.\label{eq:duhC}
\end{align}
The first equation propagates the source by the group. In the second, a force changes the velocity, which accounts for the factor $S(t-s)$.

\Needspace{15\baselineskip}
\begin{theorem}\label{thm:nl}
Let $F:E\to E$ be Lipschitz on bounded balls. Assume that $iA$ generates a strongly continuous group for \eqref{eq:schr}, or that $-A$ generates a strongly continuous cosine family for \eqref{eq:wave}. For $\alpha\in E$ and, in the wave case, $\beta\in E$, there is a unique maximal mild solution on $[0,T_*)$.

At finite $T_*$ the supremum of $\|u(t)\|$ for $t<T_*$ is infinite. Global Lipschitz continuity implies existence for all positive times.

For two solutions on $[0,T]$ in a ball with Lipschitz constant $L$, write $a=\|\alpha_1-\alpha_2\|$ and $b=\|\beta_1-\beta_2\|$. Then
\begin{align*}
 \|u_1(t)-u_2(t)\|&\le M_U(T)a\,e^{L M_U(T)t},\\
 \|u_1(t)-u_2(t)\|&\le M_C(T)\left(a\cosh(\kappa t)
                  + b\,\frac{\sinh(\kappa t)}{\kappa}\right),
 \qquad\kappa^2=L M_C(T)
\end{align*}
respectively, with the quotient interpreted as $t$ when $\kappa=0$.
\end{theorem}
\begin{proof}
\pstep{Step 1. Local existence}
Fix a ball of radius $R$ in $C([0,T];E)$ and let $L$ be the Lipschitz constant of $F$ on the corresponding ball in $E$. The two integral maps in \eqref{eq:duhU} and \eqref{eq:duhC} have Lipschitz constants at most
\[
       M_U(T)LT \qquad\text{and}\qquad \tfrac12 M_C(T)LT^2 .
\]
The additional power of $T$ follows from $\|S(r)\|\le r M_C(T)$. Choose $R$ larger than the supremum of the free term on $[0,1]$. Since $\|F(x)\|\le \|F(0)\|+LR$ on the ball, a sufficiently small $T$ makes each map a contraction of the ball into itself.

\pstep{Step 2. Dependence on the data}
Put $w(t)=\|u_1(t)-u_2(t)\|$. In the group case Gronwall gives the first bound. For the wave we have
\[
 w(t)\le M_C(T)(a+bt)+\kappa^2\int_0^t(t-s)w(s)\dd s .
\]
Convolution with $t$ sends $t^j/j!$ to $t^{j+2}/(j+2)!$. Iteration thus gives the even and odd series for $\cosh$ and $\sinh$, respectively. The remainder tends to zero since $w$ is bounded on $[0,T]$. This also gives uniqueness on every common interval of existence.

\pstep{Step 3. Continuation}
If a solution stays bounded up to a finite endpoint, its force stays bounded. The integral over the known history extends continuously to and beyond that endpoint by dominated convergence, using the families on a slightly larger compact interval. Apply the contraction to the remaining integral on the new interval. This proves continuation without differentiating the wave displacement.

For globally Lipschitz $F$, the inequality $\|F(x)\|\le\|F(0)\|+L\|x\|$ and the same Volterra series bound the solution on every finite interval. Negative times follow by reversal. The coefficients of the comparison bounds are attained in the scalar case $A=0$ with nonnegative real data differences and $F(z)=iLz$ or $F(z)=Lz$, respectively.
\end{proof}

In the mild formulation \eqref{eq:duhC}, the symbol $u'(0)=\beta$ denotes the velocity datum in the integrated equation. For arbitrary $\alpha\in E$, differentiability of $C(t)\alpha$ at zero need not hold. For instance, on $\ell^2$ take $Ae_n=n^2 e_n$ and $\alpha_n=1/n$. Along $t=1/n$ the $n$th coordinate of the difference quotient is $\cos(1)-1$, although every fixed coordinate tends to zero. The wave result below gives an actual continuous velocity under a group assumption.

\topic{Prescribed forcing}
For $K=U$ or $S$ the best $L^1(0,T;E)$ to $C([0,T];E)$ norm of the integral in \eqref{eq:duhU} or \eqref{eq:duhC} is $\sup_{0\le r\le T}\|K(r)\|$. The upper bound is immediate. For the lower bound average a fixed unit vector over a shrinking interval at the origin and use strong continuity at any positive observation time. For an observation norm and $Y$-valued force in the test class, the corresponding pointwise upper bound is
\[
 \|\mathcal V_K f(t)\|_Z
 \le\int_0^t\|K(t-s)\|_{Y\to Z}\|f(s)\|_Y\dd s .
\]
This follows directly by testing. For general data the bound extends by simultaneous approximation when the state integral exists and the weighted source norm is finite. Formula~\eqref{eq:freeforce} is an example where the bound is optimal given only a size envelope. For the spacetime norm use Theorem~\ref{thm:causal}.

\subsection{A contraction with the optimal linear constants}
Let $\mathcal Y$ be the completion of the input test space in its $Y$ norm and $\mathcal Z$ a Banach observation space with the norm $Z$. Suppose $E,\mathcal Z$ are continuously embedded in a common Hausdorff topological vector space so that equality of outputs has an unambiguous meaning. Work on the half-line with polynomially bounded undamped families. Put
\[
 \mathcal X=C_b([0,\infty);E)\cap L^q(0,\infty;\mathcal Z),
 \qquad \|u\|_{\mathcal X}=\max(\|u\|_{C_b E},\|u\|_{L^q\mathcal Z})
\]
for $1\le q<\infty$. Use $K=U$ or $S$. Assume for every compact test source the state integral belongs to $\mathcal X$, and that the observation norm in the tests agrees with the indicated Banach norm. For $1\le r<\infty$ set
\[
 D=\max\{\mathfrak R_{r,\infty}(K;E),\,\mathfrak R_{r,q}(K;\mathcal Z)\}<\infty ,
\]
where the first test uses $E^*$ for the output. Both tests use the same $Y$ input. Then $\mathcal V_K:L^r_t\mathcal Y\to\mathcal X$ has norm exactly $D$ by Theorem~\ref{thm:causal}, density and the maximum norm. The space $\mathcal X$ is complete since uniform state convergence and almost everywhere observation convergence along a subsequence give the same limit. Continuity makes the essential supremum in the state dimension a true supremum.

\begin{corollary}\label{cor:small}
Let $u_0$ denote the free solution, either $U(\cdot)\alpha$ or $C(\cdot)\alpha+S(\cdot)\beta$, with $\|u_0\|_{\mathcal X}=\eta<\infty$. Suppose $F(0)=0$ and the substitution map takes $\mathcal X$ into $L^r_t\mathcal Y$ with
\[
 \|F(u)-F(v)\|_{L^r\mathcal Y}
 \le L\max(\|u\|_{\mathcal X},\|v\|_{\mathcal X})^{b-1}\|u-v\|_{\mathcal X},
 \qquad b>1.
\]
If $DL(2\eta)^{b-1}\le1/2$, there is a unique solution of the corresponding integral equation in the closed ball $\|u\|_{\mathcal X}\le2\eta$. The source integral is understood by continuous extension.
\end{corollary}
\begin{proof}
The nonlinear integral has norm at most $DL(2\eta)^b\le\eta$ on this ball and Lipschitz constant at most $1/2$. Apply the contraction principle. If $\eta=0$, the zero solution is immediate.
\end{proof}
For example, a pointwise bound in the form
$\|F(z)-F(w)\|_{\mathcal Y}\le c(\|z\|_{\mathcal Z}^{b-1}+\|w\|_{\mathcal Z}^{b-1})\|z-w\|_{\mathcal Z}$
gives the hypothesis with $r=q/b\ge1$ and $L=2c$ by H\"older. The free orbit constants are supplied by \eqref{eq:timeavg} and \eqref{eq:weighted}. For simultaneous wave data the norm of the sum is bounded by the sum of the separate estimates. The nonlinear smallness condition is sufficient. The equalities of best constants refer to the linear maps.

\subsection{When does a wave have a continuous velocity?}

For a general displacement $\alpha\in E$, the mild solution in \eqref{eq:duhC} need only be continuous. To differentiate it in $E$, we now assume $\alpha\in D(B)$ and $A=B^2$ for a group generator $iB$. For comparison we give the first-order estimate in the same notation \cite{ArendtLaplace,HaaseCos}.

\begin{theorem}\label{thm:mild}
Suppose $iA$ generates a $C_0$-group $U(t)$ on $E$. For $\alpha\in E$, $F\in L^1(0,T;E)$, the equation $iu'+Au=F$ has a unique mild solution
\[
 u(t)=U(t)\alpha-i\int_0^tU(t-s)F(s)\dd s
\]
in $C([0,T];E)$, and
\begin{equation}\label{eq:schrenergy}
 \sup_{0\le t\le T}\norm{u(t)}_E
 \le C_T(\norm\alpha_E+\norm F_{L^1(0,T;E)}).
\end{equation}
Suppose instead that $iB$ generates a $C_0$-group $V(t)$ and $A=B^2$. For $\alpha\in D(B)$, $\beta\in E$, $F\in L^1(0,T;E)$, the wave equation has a unique mild solution in $C([0,T];D(B))\cap C^1([0,T];E)$, and
\begin{equation}\label{eq:waveenergy}
 \sup_{0\le t\le T}\big(\norm u_E+\norm{Bu}_E+\norm{u'}_E\big)
 \le C_T\big(\norm\alpha_{D(B)}+\norm\beta_E+\norm F_{L^1}\big).
\end{equation}
Here $D(B)$ has the graph norm. In either setting a locally Lipschitz $f:E\to E$ gives local semilinear mild well-posedness, with continuation as long as the relevant solution norm remains bounded if $f$ is Lipschitz on bounded balls. A globally Lipschitz $f$ gives global mild solutions. The linear estimates also imply finite-time $L^q(0,T;E)$ bounds for every $1\le q\le\infty$.
\end{theorem}
\begin{proof}
\pstep{The Schr\"odinger equation} The stated integral is a Bochner integral. Since $\sup_{|t|\le T}\norm{U(t)}<\infty$, its norm is bounded by the right-hand side of \eqref{eq:schrenergy}. Strong continuity and dominated convergence, together with absolute continuity of the $L^1$ integral, show that $u$ is continuous. The formula is the definition of a mild solution. It agrees with the classical solution for sufficiently regular data by differentiation and extends by density. Hence mild uniqueness is immediate.

\pstep{The wave equation} Put
\[
 C(t)=\frac{V(t)+V(-t)}2,\qquad S(t)=\int_0^t C(s)\dd s.
\]
The integral here is a strong operator integral. On $D(B)$ the group derivative implies
\[
 BS(t)x=\frac{V(t)-V(-t)}{2i}x.
\]
This identity extends to every $x\in E$ by approximation in $E$ and closedness of $B$. Thus $S(t):E\to D(B)$ is bounded on compact time intervals and $S'(t)=C(t)$ strongly. On $D(B)$ we also have $C'(t)x=iB(V(t)-V(-t))x/2=-BS(t)Bx$. The mild solution is
\begin{equation}\label{eq:mildwave}
 u(t)=C(t)\alpha+S(t)\beta+\int_0^t S(t-s)F(s)\dd s.
\end{equation}
The formula for $BS(t)$ bounds the graph-norm integral, while $C'(t)$ on $D(B)$ and $S'(t)=C(t)$ give the derivative in $E$. These are continuous by strong continuity and dominated convergence. This proves \eqref{eq:waveenergy}. Differentiating on regular data verifies the equation and initial conditions, and passage to the graph-norm completion gives the mild formulation.

\pstep{Nonlinear problems} On a sufficiently short interval consider the closed ball about the free solution in $C_tE$ (or in $C_tD(B)\cap C_t^1E$ for the wave). Local Lipschitz continuity provides a Lipschitz constant and bound in a neighborhood of the initial value. By shortening the interval the free trajectory lies there. The Duhamel difference bound is $C_T T$ times the Lipschitz constant times the solution-norm difference. Thus the map is contractive and maps the ball into itself. The Banach fixed-point theorem gives local existence and continuous dependence.

Lipschitz constants and bounds uniform on bounded balls give the stated continuation criterion by restarting with a uniform local time. For globally Lipschitz $f$, the integral inequalities imply an at-most-exponential bound on each compact time interval by Gronwall's inequality. There can be no finite-time breakdown. The same argument with a linear growth bound gives a norm bound when local solutions exist, although continuation also needs a suitable uniform Lipschitz hypothesis or equivalent continuation argument. Finally $\norm u_{L^q(0,T;E)}\le T^{1/q}\sup_t\norm u(t)_E$ for finite $q$, and the case $q=\infty$ is immediate.
\end{proof}

A bounded group imposes a restriction on possible observation spaces.

\begin{remark}\label{rem:nodispersion}
If $U$ is uniformly bounded on the whole real line, then $\norm x\le\sup_t\norm{U(-t)}\norm{U(t)x}$. Hence no nonzero free orbit has finite $L^q(\R;E)$ norm for finite $q$. The classical Strichartz estimate is instead an observation estimate $\norm{U(\cdot)x}_{L_t^q(F)}\lesssim\norm x_E$ in a different space $F$, often a different spatial integrability exponent. The distinction between group generation and dispersion is already visible for $A=I$, when there is no spreading at all.
\end{remark}

\subsection{Why maximal regularity fails for unbounded generators}
For earlier obstructions to maximal regularity see \cite{ChyanShawPiskarev,JSW}. Return to \eqref{eq:schr} and \eqref{eq:wave} with prescribed source $F$ and zero initial data. In Theorem~\ref{thm:F} all norms are in $L^q(0,T;E)$ for fixed $T>0$ and $1\le q\le\infty$.

\begin{maintheorem}\label{thm:F}
If $iA$ generates a strongly continuous group, then
\[
              \|u'\|_q+\|Au\|_q\lesssim\|F\|_q,\qquad iu'+Au=F,
\]
holds for every $F$ if and only if $A$ is bounded. If $-A$ generates a strongly continuous cosine family, the same equivalence holds for
\[
              \|u''\|_q+\|Au\|_q\lesssim\|F\|_q,\qquad u''+Au=F .
\]
\end{maintheorem}
\inwords Even on finite time intervals, an unbounded generator rules out these estimates with both the source and the highest derivatives in the same space.

The obstruction is resonance. For the wave, forcing along a cosine orbit $F(t)=C(t)x$ produces $u(t)=\tfrac t2\int_0^t C(r)x\dd r$. Theorems~\ref{thm:maxregS} and~\ref{thm:maxregW} give the proofs.

\begin{theorem}\label{thm:maxregS}
Suppose $iA$ generates a $C_0$-group on $E$. Fix $T>0$ and $1\le q\le\infty$. The zero-initial-data estimate
\begin{equation}\label{eq:maxregS}
 \norm{u'}_{L^q(0,T;E)}+\norm{Au}_{L^q(0,T;E)}
 \le C_T\norm F_{L^q(0,T;E)}
\end{equation}
for $iu'+Au=F$ holds for every forcing if and only if $A$ is bounded. Necessity already follows from testing classical solutions with $x\in D(A)$ as below.
\end{theorem}
\begin{proof}
Let $U(t)=e^{itA}$ and choose $F(t)=U(t)x$ for $x\in D(A)$. The group commutes with its generator on its domain, and Duhamel yields
\[
 u(t)=-itU(t)x,\qquad Au(t)=-itU(t)Ax.
\]
Let $M_T=\sup_{|t|\le T}\norm{U(t)}$. Then $\norm F_{L^q}\le M_T T^{1/q}\norm x$ (with $T^{1/\infty}=1$), while
\[
 \norm{Au}_{L^q}\ge M_T^{-1}\norm{t}_{L^q(0,T)}\norm{Ax}.
\]
Since $\norm{t}_{L^q(0,T)}>0$, \eqref{eq:maxregS} implies $\norm{Ax}\le C\norm x$ for all $x\in D(A)$. A closed densely defined operator bounded on its domain extends to a bounded operator on all of $E$ by taking a norm-convergent sequence in the dense domain and closedness of the graph. Conversely, for bounded $A$, the group formula and Young's time-convolution inequality give $\norm u_{L^q}\le C_T\norm F_{L^q}$, hence $\norm{Au}_{L^q}\le C_T\norm F_{L^q}$ and $u'=iAu-iF$ gives the derivative estimate. The argument applies also to the endpoint $q=\infty$ in the a.e. strong-derivative sense.
\end{proof}

For $1<q<\infty$ the conclusion also follows from the analyticity implied by maximal regularity \cite{ArendtLaplace}. An analytic semigroup that extends to a strongly continuous group has a bounded generator, since its positive-time range lies in the generator domain and equals the whole space. At the endpoint, compare Jacob, Schwenninger and Wintermayr \cite{JSW}, who characterize bounded generators by the relevant $L^\infty$ maximal-regularity property. The resonant forcing treats all exponents at once under the group hypothesis.

\Needspace{14\baselineskip}
For the wave equation the cosine identity itself supplies the test. Write $C(t)$ for the cosine generated by $-A$ and $S(t)=\int_0^t C(r)\dd r$ for its sine family.

\begin{theorem}\label{thm:maxregW}
Let $-A$ generate a strongly continuous cosine family on $E$. For $T>0$ and $1\le q\le\infty$, the zero-data estimate
\begin{equation}\label{eq:maxregW}
 \|u''\|_{L^q(0,T;E)}+\|Au\|_{L^q(0,T;E)}
   \le K_T\|F\|_{L^q(0,T;E)},\qquad u''+Au=F ,
\end{equation}
holds for every $F$ if and only if $A$ is bounded. For necessity it suffices to have
\[
 \int_{T/4}^{3T/4}\|Au_x(t)\|\dd t\le K\|x\|,\qquad
 F_x(t)=C(t)x,\quad x\in D(A),
\]
where $u_x$ solves the zero-data problem with forcing $F_x$.
\end{theorem}
\begin{proof}
Put $M=\sup_{|t|\le T}\|C(t)\|$. H\"older's inequality shows that \eqref{eq:maxregW} implies the displayed test. Since $S'=C$ and $S''x=-ASx$ for $x\in D(A)$, direct differentiation gives
\[
      u_x(t)=\tfrac12 t S(t)x,\qquad
      Au_x(t)=-\tfrac12 t C'(t)x .
\]
Thus $\int_{T/4}^{3T/4}\|C'(r)x\|\dd r\lesssim_T K\|x\|$.
Differentiating the cosine identity in its second variable gives
\[
 C'(h)x=2C(t)C'(t+h)x-C'(2t+h)x .
\]
Average the norms on the right over $T/4\le t\le5T/16$. If $0<h<T/8$, both time arguments are in $[T/4,3T/4]$. The preceding integral bound gives $\|C'(h)x\|\lesssim_{T,M}K\|x\|$. Integrating from zero and using density gives $\|C(h)-I\|=O(h)$.

Finally $L_h=2h^{-2}\int_0^h(h-r)C(r)\dd r$ tends to $I$ in operator norm. On $D(A)$ twice integrating the equation gives $AL_h=2h^{-2}(I-C(h))$. Closedness extends this identity to $E$. For small $h$ the operator $L_h$ is invertible, so $D(A)=E$ and $A$ is bounded. Conversely, for bounded $A$, the formula $u=S*F$ on the half-line gives the estimate on each finite time interval by Young's inequality and $u''=F-Au$.
\end{proof}

Chyan, Shaw and Piskarev \cite{ChyanShawPiskarev} characterize boundedness of the generator by continuous maximal regularity and by local bounded semivariation. The argument above works for every $L^q$ exponent, including $1$ and $\infty$, and uses only the integral of the response to a single orbit per datum on an interior time interval. No square-root group is needed.

\begin{remark}\label{rem:resonancescope}
Theorems \ref{thm:maxregS} and \ref{thm:maxregW} concern the unregularized parabolic-style maximal-regularity estimate for arbitrary forcing in the same Banach space. They do not contradict Strichartz estimates, smoothing estimates between different spatial spaces, or estimates with additional time regularity on the forcing. They fail even for an unbounded positive self-adjoint operator on a Hilbert space at time exponent two. The obstruction comes from the resonant forcing itself.
\end{remark}

\section{Critical powers and scattering for coupled equations}\label{sec:critical}
A pointwise decay estimate is one route to a spacetime bound. In this section we test the spacetime bound directly. This permits coupling between components even when an $L^1$ to $L^\infty$ estimate fails. We first give a version of Theorem~\ref{thm:critical} for any power $b>1$.

\subsection{The free norm and its resolvent formula}
Let $\Omega$ be $\sigma$-finite and $E=L^2(\Omega;H)$ for a complex Hilbert space $H$. All time norms are over $(0,\infty)$. Write $L^r$ for $L^r(\Omega;H)$ within this section. Assume $F:H\to H$, $F(0)=0$, and
\begin{equation}\label{eq:powerLip}
 \|F(v)-F(w)\|_H
 \le L\big(\|v\|_H^{b-1}+\|w\|_H^{b-1}\big)\|v-w\|_H .
\end{equation}
For integer $b$ this includes bounded real multilinear maps evaluated on the diagonal, by expanding the difference one factor at a time. Complex conjugates are allowed. For example $F_j(v)=\sum_k a_{jk}|v_k|^2v_j$ on $\ell^2$ satisfies \eqref{eq:powerLip} with $b=3$ for any uniformly bounded array $(a_{jk})$, since $\sum_k||v_k|^2-|w_k|^2|\le(\|v\|_2+\|w\|_2)\|v-w\|_2$. No independence of the coordinates is required.

\topic{Schr\"odinger equation}
Assume $A=A^*$ and $D(A)\cap L^{b+1}$ is a core for $A$ in its graph norm. Put $Q=b+1$, $z=\alpha\in E$, $e(z)=\|\alpha\|_2$ and
\[
 (\mathcal L z)(t)=U(t)\alpha,\qquad \mathcal Z=L^Q_tL^Q,\qquad
 \mathcal Y=L^{Q'}_tL^{Q'}.
\]
The core hypothesis is used in the converse. For that direction a solution in $C([0,\infty);E)\cap\mathcal Z$ may simply satisfy the equation weakly against the indicated core and scalar time tests, including the initial value.

\topic{Wave equation}
Assume $A=A^*\ge0$ is injective. Write $B=\sqrt A$, $z=(\alpha,\beta)\in D(B)\times E$, $e(z)=\|(B\alpha,\beta)\|_{E\oplus E}$, and
\[
 (\mathcal L z)(t)=C(t)\alpha+S(t)\beta,\qquad
 \mathcal Z=L^b_tL^{2b},\qquad \mathcal Y=L^1_t E .
\]
A solution satisfies \eqref{eq:forcedW} with $f=F(w)$ and belongs to $\mathcal Z$. It is continuous in $D(B)$ and has continuous velocity on every bounded time interval by Theorem~\ref{thm:mild}. Scattering is in the completion of the data for the norm $e$. This convention needs no spectral gap at zero.

In both cases write $\mathcal Z=L^q_tL^r$ and put
\[
 \mathcal L_{m,N}z=
 \begin{cases}
 V_m(H_+,N)\alpha &\text{for Schr\"odinger},\\
 V_m(H_C,N)\alpha+V_m(H_S,N)\beta &\text{for the wave}.
 \end{cases}
\]
The sharp free constant, possibly infinite, is
\begin{equation}\label{eq:criticalgrid}
 \boxed{\displaystyle
 K=\sup_{e(z)\le1}\|\mathcal L z\|_{\mathcal Z}
   =\lim_{N\to\infty}\sup_{e(z)\le1}
    \left(\frac1N\sum_{m=1}^{N^2}\|\mathcal L_{m,N}z\|_r^q\right)^{1/q}.}
\end{equation}
Indeed \eqref{eq:timeavg} applies to the first row. For the second, each sample averages the \emph{sum} of the two free terms with the same gamma density. Its $E$ norm grows at most linearly for fixed data. Thus the Jensen and Fatou argument for \eqref{eq:timeavg} applies without any change of data between samples. The $L^r$ norm is lower semicontinuous in $E$ by subsequence convergence and Fatou.

\subsection{Why one free estimate suffices}
\begin{theorem}\label{thm:powercrit}
With the data, powers and solution conventions above, the equivalence, scattering and limit in Theorem~\ref{thm:critical} hold for every $b>1$. If $K<\infty$, the retarded map from $\mathcal Y$ to $\mathcal Z$ has norm $R$ satisfying
\begin{equation}\label{eq:Kcausal}
 \tfrac12 K^2\le R\le c_Q K^2 \quad\text{for Schr\"odinger},\qquad
 R\le K\quad\text{for the wave}.
\end{equation}
In the first case $R<\infty$ alone implies $K<\infty$. The mild Schr\"odinger source integral is the continuous extension from compact time step sources in $E\cap L^{Q'}$.
\end{theorem}

\begin{proof}
\pstep{Step 1. The Schr\"odinger source}
For a compact step source $g$ with values in $E\cap L^{Q'}$, set $Jg=\int_0^\infty U(-s)g(s)\dd s$. Duality gives $\|Jg\|_2\le K\|g\|_{\mathcal Y}$ if $K$ is finite. Hence
\[
 \left\|\int_0^\infty U(t-s)g(s)\dd s\right\|_{\mathcal Z}
 =\|U(t)Jg\|_{\mathcal Z}\le K^2\|g\|_{\mathcal Y}.
\]
The Christ--Kiselev lemma \cite{CK} restricts the integral to $s<t$ since $Q'<Q$. To recall the argument, normalize $\|g\|_{\mathcal Y}=1$ and bisect time repeatedly into intervals of equal $\|g(s)\|_{Q'}^{Q'}\dd s$ mass. For each parent interval apply the full integral to its left half and observe on its right half. This partitions the region $s<t$ up to pairs of equal cumulative mass, which contribute zero by integration in $s$. At level $j\ge0$ the $2^j$ outputs have disjoint time supports and each has norm at most $K^2 2^{-(j+1)/Q'}$. Thus one may take
\[
 c_Q=\sum_{j\ge0}2^{j/Q-(j+1)/Q'}<\infty .
\]
The trajectory $U(t)J(\one_{(0,t)}g)$ is continuous in $E$ with supremum at most $K\|g\|_{\mathcal Y}$. Both bounds extend by density. Testing approximations against the core passes the equation and initial value to the limit.

Conversely, on step sources unitarity gives
\[
 \|Jg\|_2^2=2\operatorname{Re}\int_0^\infty
       \langle \mathcal V_{U_+}g(t),g(t)\rangle_E\dd t
          \le2R\|g\|_{\mathcal Y}^2 .
\]
Duality on finite intervals followed by exhaustion gives $K\le\sqrt{2R}$ even without prior knowledge of $K$. Here $R$ is precisely the constant tested in Theorem~\ref{thm:response} with $a=p=Q'$ and output exponent $Q$.

\pstep{Step 2. The wave source}
An impulse $g(s)$ initiates the free wave with data $(0,g(s))$ at time $s$. Its forward spacetime norm is at most $K\|g(s)\|_2$. Minkowski gives $R\le K$. One can first test the $E$ integral against simple spacetime functions and use duality, which avoids any regularity assumption in $L^{2b}$. The energy of the response has square root at most $\|g\|_{L^1_t E}$ by the unitary rotation of the pair $(Bw,w')$. The same argument with approximate impulses shows that $R$ equals the free constant restricted to velocity data. Indeed, applying the response to $h^{-1}\one_{(0,h)}g_0$ gives $S(t)g_0$ in the limit for each $t>0$ in $E$, so Fatou gives the reverse inequality for that restricted norm.

\pstep{Step 3. Existence and scattering}
In either row H\"older's inequality gives
\[
 \|F(v)-F(w)\|_{\mathcal Y}\le
 L\big(\|v\|_{\mathcal Z}^{b-1}+\|w\|_{\mathcal Z}^{b-1}\big)\|v-w\|_{\mathcal Z}.
\]
In the Schr\"odinger case this uses $bQ'=Q$, in the wave case $2b/b=2$. Suppose $K<\infty$ and choose $e=e(z)$ so that $2RL(2Ke)^{b-1}\le1/2$. The integral equation is then a contraction on the closed ball of radius $2Ke$ in $\mathcal Z$. The preceding state estimates give the required time continuity. Two mild solutions of finite $\mathcal Z$ norm agree by partitioning time into finitely many intervals where both norms are small and applying the same difference estimate successively. This uniqueness assertion concerns mild solutions.

For Schr\"odinger, $U(-t)u(t)$ converges in $E$ to $\alpha-iJ(F(u))$, since the $\mathcal Y$ norm of the tail tends to zero. For the wave let $\mathcal U(t)$ be the unitary energy evolution. The scattering datum is
\[
 z+\int_0^\infty \mathcal U(-s)(0,F(w(s)))\dd s .
\]
The energy norm of the tail is bounded by the $L^1_t E$ norm of the corresponding source tail. In both cases
\[
 \|v_z-\mathcal L z\|_{\mathcal Z}\le RL(2K e(z))^b.
\]
After division by $e(z)$ this error tends uniformly to zero. Homogeneity of $\mathcal L z$ gives the sharp limiting constant in Theorem~\ref{thm:critical}.

\pstep{Step 4. Necessity for waves}
Assume only the small-data bound with constant $C$. Fix data $z$ and apply it to $\varepsilon z$. The rescaled solution $w_{\varepsilon z}/\varepsilon$ has source norm at most $L\varepsilon^{b-1} C^b e(z)^b$ in $L^1_t E$. Since $\|S(t)\|_{2\to2}\le t$, it converges to $\mathcal L z$ in $C([0,T];E)$ for every finite $T$. Lower semicontinuity and Fatou give $\|\mathcal L z\|_{\mathcal Z}\le C e(z)$. This argument does not use a spacetime bound for $S$.

\pstep{Step 5. Necessity for Schr\"odinger}
The rescaled solutions $u_{\varepsilon\alpha}/\varepsilon$ are bounded by $C\|\alpha\|_2$ in $\mathcal Z$ and their sources tend to zero in $\mathcal Y$. The state bound in Theorem~\ref{thm:critical} gives boundedness in $L^2(0,T;E)$ for every finite $T$. As $\varepsilon\downarrow0$ take a weakly convergent subsequence in $\mathcal Z$ and, by diagonal extraction, in each $L^2(0,n;E)$. The limits agree on bounded simple tests of finite support. Write $v$ for the common limit. For $\phi\in D(A)\cap L^Q$ the weak equation passes to the limit, including the initial term, since the nonlinear source tends to zero. With the inner product linear in its first variable, for $\zeta\in C_c^1([0,\infty))$ we obtain
\[
 \int_0^\infty\!\left[-i\zeta'(t)\langle v(t),\phi\rangle+
        \zeta(t)\langle v(t),A\phi\rangle\right]\dd t
     =i\zeta(0)\langle\alpha,\phi\rangle.
\]
Graph density extends the identity to every $\phi\in D(A)$. Apply the spectral projection $\one_{[-n,n]}(A)$ to this weak equation. On its range the generator is bounded, so integration gives the unique projected free solution with the projected initial value. Let $n\to\infty$ to obtain $v=U(\cdot)\alpha$. Weak lower semicontinuity now gives $\|U(\cdot)\alpha\|_{\mathcal Z}\le C\|\alpha\|_2$. This proves necessity and completes the proof of both theorems.
\end{proof}

\topic{The role of self-adjointness}
The identity for $\|Jg\|_2^2$ uses the adjoint relation $U(t)^*=U(-t)$. The wave argument uses a unitary group on the energy pair. On a general Banach space one can still test the two retarded bounds separately as in Corollary~\ref{cor:small}. The single free test above relies on the Hilbert structure.

\topic{From the dispersive resolvent to a nonlinear power}
For the Schr\"odinger row there is a short sufficient test. Set $p=Q'$. If
\begin{equation}\label{eq:bridge}
                 D_{Q'}(U_+,2/Q)<\infty ,
\end{equation}
then Theorem~\ref{thm:data} gives
\[
 \|\mathcal V_{U_+}g(t)\|_Q\le D_{Q'}(U_+,2/Q)
             \int_0^t(t-s)^{-2/Q}\|g(s)\|_{Q'}\dd s .
\]
The one-dimensional Hardy--Littlewood--Sobolev inequality \cite{SteinSI} applies after extension by zero, since $0<2/Q<1$ and $1/Q=1/Q'-(1-2/Q)$. Hence $K^2\le2R\lesssim_Q D_{Q'}(U_+,2/Q)$. Under Theorem~\ref{thm:H}, interpolation supplies \eqref{eq:bridge} when $\sigma(1-2/Q)=2/Q$, that is,
\[
                 Q=2+2/\sigma,\qquad b=1+2/\sigma .
\]
For $\sigma=d/2$ this is the mass-critical power $1+4/d$. In particular the cubic in dimension two uses the $L^{4/3}\to L^4$ test with weight $1/2$. The argument uses no phase representation.

\subsection{When does curvature give the critical bound?}\label{sec:curvature}
For a general self-adjoint $A$ there may be no oscillatory phase. When one is available, curvature can verify \eqref{eq:criticalgrid}. In the Schr\"odinger example the output variables are $(t,x)$ and the input variable is $\xi$. The relevant phase is rectangular. A square mixed Hessian in $x,\xi$ alone does not encode the needed curvature in spacetime.

\begin{corollary}[A curved dispersion relation]\label{cor:curved}
Let $a$ be real, smooth away from zero on $\R^2$, homogeneous of degree two, with $\det a''(\xi)\ne0$ for $\xi\ne0$. Let $B$ be self-adjoint on $H$. Then $A=a(D_x)+B$ on $L^2(\R^2;H)$ satisfies the cubic conclusion of Theorem~\ref{thm:critical}. For instance one may take
\[
 a(\xi)=|\xi|^2+\varepsilon\,\xi_1^4/|\xi|^2
\]
for sufficiently small real $\varepsilon$.
\end{corollary}
\begin{proof}
Start with a scalar input whose Fourier transform is supported where $1/2\le|\xi|\le2$. On scaling $(t,x)=R(s,y)$, $R\ge1$, the phase becomes $R\phi(s,y,\xi)$ with
\[
 \phi(s,y,\xi)=y\cdot\xi+s a(\xi).
\]
The mixed derivative in $(s,y)$ and $\xi$ has rank two. The surface $\nabla_{s,y}\phi=(a(\xi),\xi)$ has nonzero Gaussian curvature because $\det a''\ne0$. Apply Stein's $L^2$ Carleson--Sj\"olin estimate \cite{SteinOsc} with fixed smooth cutoffs equal to one on the unit output ball and on the input annulus. The bound is $CR^{-3/4}$ from $L^2_\xi$ to $L^4_{s,y}$. Undoing the change of variables costs exactly $R^{3/4}$. Let $R\to\infty$ to obtain the global bound on this annulus.

By homogeneity and the scaling $(t,x)\mapsto(N^2t,Nx)$ the bound is uniform on dyadic annuli $|\xi|\simeq N$. For a smooth Littlewood--Paley partition $P_N$ put $u_N=e^{ita(D)}P_N f$. The spatial square function estimate \cite{SteinHA} and the triangle inequality in $L^2_{t,x}$ give
\[
 \left\|\sum_N u_N\right\|_{L^4_{t,x}}
 \lesssim \left(\sum_N\|u_N\|_{L^4_{t,x}}^2\right)^{1/2}
 \lesssim\|f\|_2 .
\]
Apply first to finite sums and then use density. Minkowski in orthonormal coordinates gives the Hilbert-valued estimate. Multiplication by $e^{itB}$ preserves the pointwise norm. Smooth compact Fourier data away from zero with coefficients of bounded $B$ spectrum form a graph core by joint truncation and approximation. The example follows by compactness of the unit circle and continuity of the Hessian.
\end{proof}

\topic{A critical bound with no fixed-time dispersion}
Take $E=L^2(\R^2)$ and a real unbounded $h\in L^1\cap L^4$ with $\|h\|_2=1$, for example a normalized $|x|^{-1/4}\one_{\{|x|<1\}}$. Define the reflection $Vf=f-2\langle f,h\rangle h$ and $A=V\Delta V$. The map $V$ is unitary on $L^2$ and bounded on $L^4$ since $h\in L^{4/3}\cap L^4$. The identity
\[
 U(t)=V e^{it\Delta}V
\]
gives $K<\infty$ for the cubic by the preceding free estimate. The space $V\Sch(\R^2)$ is a graph core contained in $L^4$. Thus the pointwise cubic $F(u)=|u|^2u$ has the small-data conclusion, without conjugating the nonlinearity.

Fix $t\ne0$. For $f\in C_c^\infty$, $Vf\in L^1$, so $g=e^{it\Delta}Vf$ is bounded. Some such $f$ has $\langle g,h\rangle\ne0$ by density and unitarity. Then $Vg$ is unbounded. Hence $\|U(t)\|_{1\to\infty}=\infty$ at every nonzero time. In this example the spacetime test succeeds where the endpoint hypothesis of Theorem~\ref{thm:H} fails.

\topic{A separate test for the quintic wave}
For the cone one principal curvature vanishes. A useful alternative is a bound on each frequency band. Let $B=\sqrt A$ as above, $P_N=\one_{[N,2N)}(B)$ for dyadic $N$, and $\psi$ a real smooth function supported in $(1/2,4)$ equal to one on $[1,2]$. Assume the following estimates with constants independent of $N$,
\begin{align}
 \left\|\sum_N h_N\right\|_{10}
  &\le C\left(\sum_N\|h_N\|_{10}^2\right)^{1/2}
      &&(P_N h_N=h_N,\ \text{finite sums}),\label{eq:bandsum}\\
 \|e^{itB}\psi(B/N)^2\|_{1\to\infty}
  &\le C N^3(1+N|t|)^{-1} &&(t\in\R).\label{eq:waveband}
\end{align}
The second condition is equivalent up to a factor two to the two bounds $CN^3$ and $CN^2/|t|$. Each can be checked by \eqref{eq:weighted} with the cutoff applied to the input, at weights $0$ and $1$ for both signs. The first condition is a separate spatial assumption.

\begin{proposition}\label{prop:waveband}
Under \eqref{eq:bandsum} and \eqref{eq:waveband}, $K$ in \eqref{eq:criticalgrid} is finite for the quintic wave. In particular the conclusion holds for $A=-\Delta$ on $L^2(\R^3;H)$.
\end{proposition}
\begin{proof}
For $T_N f=e^{itB}\psi(B/N)f$, the kernel of $T_NT_N^*$ is the operator in \eqref{eq:waveband} at $t-s$. Interpolating with its $L^2$ bound gives the $L^{10/9}\to L^{10}$ majorant
\[
 C N^{12/5}(1+N|t-s|)^{-4/5}.
\]
Its $L^{5/2}$ norm in the time difference is $O(N^2)$. Young's inequality followed by the Hilbert space $TT^*$ argument gives $\|T_Nf\|_{L^5_tL^{10}}\lesssim N\|f\|_2$, also for the other sign. Indeed, pair $T_NT_N^*g$ with $g$ to bound $\|T_N^*g\|_2^2$ and dualize. Splitting the cosine and sine into half-waves now costs at most
\[
 C\big(N\|P_N\alpha\|_2+\|P_N\beta\|_2\big)
\]
on each band since $\|B^{-1}P_N\|\le N^{-1}$. Apply \eqref{eq:bandsum} and Minkowski, then use spectral orthogonality. Truncation converges in the spacetime norm and locally in the state norm. This proves the claim.

For the Euclidean Laplacian, \eqref{eq:bandsum} follows by smooth enlarged annular cutoffs and Littlewood--Paley theory, first in scalar coordinates and then by the Hilbert square function inequality. For \eqref{eq:waveband} scale to $N=1$. When $|x|\ge |t|/2$ and $|t|\ge1$, angular integration gives $4\pi\sin(r|x|)/(r|x|)$ at radius $r$, yielding $O(|t|^{-1})$. When $|x|<|t|/2$, the radial phase derivative $t+x\cdot\omega$ has modulus at least $|t|/2$, so integrate by parts once. Bounded times follow by absolute values.
\end{proof}

\topic{Scope of the critical result}
The scale-invariant exponents above are the familiar Euclidean ones \cite{KeelTao,TaoNDE}. For waves on bounded domains, spectral projector estimates and boundary analysis enter the work of Burq, Lebeau and Planchon \cite{BLP}. A local-in-time bound on such a domain cannot simply be summed over all times. Indeed any nonzero eigenvector in the observed space gives a nonintegrable free orbit for the group, or a nonintegrable cosine orbit for the wave. Theorem~\ref{thm:critical} gives global scattering for small data when the global test is finite. Control of large coupled solutions needs additional information on their nonlinear evolution.

\subsection{Spectral clusters and the wave resolvent}\label{sec:cluster}
There is a local version of the question when eigenvalues prevent global time integrability. A unit interval in frequency selects waves whose relative phases change little in one unit of time. The sine propagator already supplies a resolvent that selects the same interval up to decaying tails.

\begin{theorem}\label{thm:cluster}
Let $A\ge0$ be self-adjoint on scalar $L^2(\Omega)$, $B=\sqrt A$, and $P_j=\one_{[j,j+1)}(B)$ for integers $j\ge0$. Fix $2\le q\le\infty$, $\sigma\ge0$ and an integer $m>\sigma+1/2$. The following estimates are equivalent, uniformly in the nonnegative integers $j,k$.
\begin{align}
 \|P_j\|_{2\to q}&\lesssim (1+j)^\sigma,\label{eq:spectralcluster}\\
 \big\|[(1+k)(A-(k+i)^2)^{-1}]^m\big\|_{2\to q}
    &\lesssim (1+k)^\sigma,\label{eq:localres}\\
 \|e^{itB} f\|_{L^q_xL^2_t(-1,1)}
    &\lesssim\|(1+B)^\sigma f\|_2.\label{eq:localsquare}
\end{align}
The resolvent in \eqref{eq:localres} is the Laplace transform of the velocity propagator at $1-ik$. The comparison constants here may depend on the exponents and on $m$.
\end{theorem}
\begin{proof}
At the spectral value $\mu$ of $B$ the multiplier in \eqref{eq:localres} is
\[
 R_k(\mu)=\left(\frac{1+k}{(\mu-k-i)(\mu+k+i)}\right)^m .
\]
For $\mu\in[j,j+1)$ it is bounded in modulus by $C_m(1+|j-k|)^{-m}$. On $[k,k+1)$ its modulus is also bounded below by a positive constant independent of $k$. Thus \eqref{eq:localres} gives \eqref{eq:spectralcluster} by inverting on that band in $L^2$. Conversely, apply \eqref{eq:spectralcluster} to each $R_k(B)P_j f$. Since $1+j\le(1+k)(1+|j-k|)$, the sum of the bounds is at most
\[
 C(1+k)^\sigma\left(\sum_{j\ge0}(1+|j-k|)^{-2(m-\sigma)}\right)^{1/2}\|f\|_2 .
\]

Choose $\chi\in C_c^\infty(-\pi,\pi)$ equal to one on $[-1,1]$. For $b\ge0$ we prove the stronger estimate
\begin{equation}\label{eq:clusterb}
 \|\chi(t)e^{itB}f\|_{L^q_x H^b_t(\mathbb T)}
 \lesssim_b\|(1+B)^{\sigma+b}f\|_2 .
\end{equation}
Initially take finitely many spectral bands. The $n$th time Fourier coefficient from band $j$ is $\widehat\chi(n-B)P_jf$, with the Fourier integral normalized by $1/(2\pi)$. By \eqref{eq:spectralcluster} its $L^q$ norm is at most
\[
 C_M(1+j)^\sigma(1+|n-j|)^{-M}\|P_j f\|_2 .
\]
Multiply by $(1+|n|)^b$ and use $1+|n|\le(1+j)(1+|n-j|)$. Minkowski bounds $L_x^q\ell_n^2$ by $\ell_n^2 L_x^q$. Discrete Young with $M>b+1$ and orthogonality give \eqref{eq:clusterb}. Pass to general data by spectral truncation. Setting $b=0$ gives \eqref{eq:localsquare}.

Finally average $e^{-ikt}e^{itB}$ from $-1$ to $1$ with measure $\dd t/2$. On band $k$ the multiplier $\sin(\mu-k)/(\mu-k)$ is bounded below by $\sin 1$. Apply \eqref{eq:localsquare} to the inverse multiplier on that band acting on $P_k f$ and use Cauchy--Schwarz in time. This gives \eqref{eq:spectralcluster}.
\end{proof}

\topic{The sharp Euclidean powers}
For $A=-\Delta$ on $\R^d$, $d\ge2$, the least exponent in \eqref{eq:spectralcluster} is
\begin{equation}\label{eq:sogge}
 \sigma_d(q)=\max\left\{\frac{d-1}{2}\left(\frac12-\frac1q\right),
                  \ d\left(\frac12-\frac1q\right)-\frac12\right\}.
\end{equation}
Indeed, let $q_*=2(d+1)/(d-1)$. At each radius $r$ apply the adjoint Stein--Tomas theorem \cite{SteinHA} on the unit sphere to $\widehat f(r\,\cdot)$ and rescale $x$ by $r$. For $j\ge1$ this yields
\[
 \|P_j f\|_{q_*}
 \lesssim \int_j^{j+1}r^{d-1-d/q_*}\|\widehat f(r\,\cdot)\|_{L^2(\mathbb S^{d-1})}\dd r
 \lesssim j^{(d-1)/2-d/q_*}\|f\|_2 .
\]
Interpolate with the orthogonal projection bound and the $L^2$ to $L^\infty$ bound $Cj^{(d-1)/2}$ from the shell volume. The unit ball costs a constant.

For the second power in \eqref{eq:sogge}, take the normalized Fourier indicator of the whole shell. Its inverse transform has size at least $c j^{(d-1)/2}$ on $|x|\le c/j$. For the first power take the normalized indicator of
\[
 j+1/4<\xi_1<j+1/2,\qquad |\xi'|\le c\sqrt j .
\]
For small $c$ this lies in the shell. After modulation the phase varies by less than one on $|x_1|\le c$, $|x'|\le c/\sqrt j$. The transform there has size at least $c_d j^{(d-1)/4}$. The two lower bounds give the asserted maximum. For fixed $m>\sigma_d(q)+1/2$ the same exponent is optimal in \eqref{eq:localres} by inversion on each shell.

\topic{Why the same two powers occur on the sphere}
On a smooth closed $d$-manifold Sogge's theorem \cite{Sogge} supplies \eqref{eq:spectralcluster} for $-\Delta_g$ with exponent \eqref{eq:sogge}. Theorem~\ref{thm:cluster} now gives \eqref{eq:localres} and \eqref{eq:localsquare}. Neither power can be decreased for the whole class. Here is a verification on the unit sphere $\mathbb S^d$.

The harmonic polynomial $(x_1+i x_2)^\ell$ restricts to an eigenfunction of $B$ at frequency $\sqrt{\ell(\ell+d-1)}$. Its absolute value is $(1-|x'|^2)^{\ell/2}$, where $x'=(x_3,\ldots,x_{d+1})$. For $2\le q<\infty$ its $q$th power has integral comparable to $\ell^{-(d-1)/2}$ by integration in $x'$ over the unit ball. Its supremum is one. Normalizing in $L^2$ gives the first power in \eqref{eq:sogge}.

For the second, choose an orthonormal basis $(Y_\nu)$ of the degree $\ell$ harmonics. Its size $D_\ell=\binom{\ell+d}{d}-\binom{\ell+d-2}{d}$ is comparable to $\ell^{d-1}$ by the harmonic decomposition of homogeneous polynomials. Rotation invariance and integration give
\[
 \sum_\nu |Y_\nu|^2=\frac{D_\ell}{|\mathbb S^d|},\qquad
 \sum_\nu|\nabla Y_\nu|^2=\ell(\ell+d-1)\frac{D_\ell}{|\mathbb S^d|}.
\]
At a pole $o$, normalize the function $\sum_\nu\overline{Y_\nu(o)}Y_\nu$ in $L^2$. Its value at $o$ is comparable to $\ell^{(d-1)/2}$ and its gradient is bounded by $C\ell^{(d+1)/2}$ by Cauchy--Schwarz. It retains half its value on a ball of radius $c/\ell$, giving the second power. Each example belongs to one unit spectral band. This proves sharpness also for the resolvent and local time estimates.

\begin{corollary}\label{cor:closed}
Let $A=-\Delta_g$ on a smooth closed three-dimensional Riemannian manifold. For $I=[-1,1]$, initial data $(f,h)$ at zero and $w''+Aw=G$,
\[
 \|w\|_{L^5(I;L^{10})}+\sup_{t\in I}(\|w(t)\|_{H^1}+\|w'(t)\|_2)
 \lesssim \|f\|_{H^1}+\|h\|_2+\|G\|_{L^1(I;L^2)} .
\]
In particular $w''+Aw=\pm|w|^4w$ is locally well posed in this class for data in $H^1\times L^2$.
\end{corollary}
\begin{proof}
In dimension three $\sigma_3(5)=2/5$, so even $m=1$ suffices in \eqref{eq:localres} for $q=5$. By \eqref{eq:clusterb} and $H^{3/10}(\mathbb T)\hookrightarrow L^5(\mathbb T)$,
\[
 \|e^{\pm itB}f\|_{L^5(I\times\Omega)}\lesssim\|f\|_{H^{7/10}} .
\]
Apply this to $(1+A)^{3/20}f$ and use spatial Sobolev embedding $\|v\|_{10}\lesssim\|(1+A)^{3/20}v\|_5$. The total number of derivatives is $7/10+3/10=1$. This gives the displacement estimate. On $B\ge1$ apply the same inequality to $B^{-1}h$. On $B<1$ use finite dimensionality and $|\sin(t\mu)/\mu|\le |t|$, including $\mu=0$. The spectral theorem gives the state bound. Minkowski applied to the translated velocity estimate on either half of $I$ gives the source term.

The free $L^5L^{10}$ norm tends to zero as the interval shrinks. The quintic maps a ball of radius $\eta$ in this norm into $L^1L^2$ with Lipschitz constant at most $5\eta^4$. Contraction gives the local assertion, with uniqueness on larger common intervals by subdivision.
\end{proof}
The same spatial operator has a constant eigenfunction. Thus the preceding argument cannot give the global free wave test on the whole space.

\subsection{Critical potentials and large background solutions}\label{sec:potential}
The linear bounds give a perturbation result even when the background solution is large. We state it for the two rows of Theorem~\ref{thm:critical}. A potential $P(t,x)$ acts on $H$ and can mix the components. Assume it acts measurably and its operator norm belongs to the indicated space,
\[
 \mathcal P=
 \begin{cases}
 L^2_t L^2_x &\text{for the cubic Schr\"odinger equation},\\
 L^{5/4}_t L^{5/2}_x &\text{for the quintic wave}.
 \end{cases}
\]
Write $\|P\|_{\mathcal P}$ for this norm. H\"older gives $\|Pv\|_{\mathcal Y}\le\|P\|_{\mathcal P}\|v\|_{\mathcal Z}$ on every time interval.

\begin{theorem}\label{thm:stability}
Assume $K<\infty$. Let $\widetilde v$ be a forward mild solution with data $\widetilde z$ and source $F(\widetilde v)+P\widetilde v+g$. Suppose
\[
 \|\widetilde v\|_{\mathcal Z}+\|P\|_{\mathcal P}\le M,\qquad
                 e(z-\widetilde z)+\|g\|_{\mathcal Y}\le\varepsilon .
\]
For $\varepsilon$ sufficiently small in terms of $M,K$ and the constant in \eqref{eq:powerLip}, the solution $v$ with data $z$ and source $F(v)+Pv$ exists globally forward, scatters to a free solution, and satisfies
\[
 \|v-\widetilde v\|_{\mathcal Z}+
 \sup_{t\ge0} e\big(z(t)-\widetilde z(t)\big)
          \le C_{M,K,F}\varepsilon .
\]
It is unique among mild solutions of finite spacetime norm. For the linear equation $F=0$ no smallness of the data, the error or the potential is needed.
\end{theorem}
\begin{proof}
On any interval $I$ with initial time $a$, use the maximum of the spacetime norm and the supremum state norm for the difference $y=v-\widetilde v$. By Steps 1 and 2 of Theorem~\ref{thm:powercrit} the free and retarded bounds in this norm are at most $D=\max(1,K,R)$. Time translation and restriction do not enlarge them. For the wave, convergence in the energy norm also gives convergence of displacements in $E$ on compact time intervals for fixed initial data, by integrating the velocity.

Choose $\eta>0$ with $D(\eta+2L(2\eta)^{b-1})\le1/2$, where $b=3$ or $5$. Split the half-line into finitely many intervals on which $\|\widetilde v\|_{\mathcal Z(I)}$ and $\|P\|_{\mathcal P(I)}$ are each at most $\eta$. The number of intervals is bounded in terms of $M,\eta$ by subdividing the integrals defining the time norms. On a ball of radius $\eta$ for $y$, the source difference
\[
 F(\widetilde v+y)-F(\widetilde v)+Py-g
\]
gives a retarded map of Lipschitz constant at most $1/2$. If the entering state difference has norm $d_a$, the map at zero has norm at most $D(d_a+\|g\|_{\mathcal Y(I)})$. It is therefore contractive on the ball of radius $2D(d_a+\|g\|_{\mathcal Y(I)})$ whenever that radius is at most $\eta$. One can apply the contraction in $\mathcal Z(I)$ alone and recover the same state bound from the equation.

The radius bounds the next entering difference. Iteration over $J$ intervals costs at most $(1+2D)^J\varepsilon$ for each radius, so a fixed small $\varepsilon$ suffices. Sum the interval bounds to obtain the estimate. Uniqueness follows by another subdivision. The total source is in $\mathcal Y$, hence the tail argument of Theorem~\ref{thm:powercrit} gives scattering. If $F=0$, subdivide only according to $P$ and contract on the entire space on each interval.
\end{proof}

\topic{Two-way coupling near large data}
In $\R^2$ take $A=\Delta+B$ with $B$ self-adjoint on $H$, and $F(v)=\|v\|_H^2v$. For a unit vector $h$ and any scalar defocusing cubic solution $\phi$ with $L^2$ data, the function
\[
                 \widetilde v(t,x)=\phi(t,x)e^{itB}h
\]
is a solution. This follows directly from the product propagator in the integral equation. Its $L^4_{t,x}(H)$ norm is finite by Dodson's theorem \cite{Dodson}. For the wave on $\R^3$ take $A=-\Delta$ and $F(v)=-\|v\|_H^4v$. A scalar real defocusing quintic wave $\phi$ with $H^1\times L^2$ data gives $\widetilde v=\phi h$ with finite $L^5_tL^{10}_x(H)$ norm by the scalar theory \cite{BahouriGerard}.

In both cases take $P=g=0$. Theorem~\ref{thm:stability} allows small perturbations in arbitrary coefficient directions around these arbitrarily large data. The perturbed nonlinearity involves the full Hilbert norm, so a transverse component changes the equation for the original component as well. The allowed perturbation depends on the spacetime norm of the background. For the unperturbed Euclidean equations we can dispense with closeness to a scalar solution. Theorems~\ref{nls} and \ref{nlw} supply the missing spacetime bounds. The stability theorem then applies near each of these solutions, including perturbations of the source.

\section{Large data and the limits of the linear estimates}\label{statements}
Theorem~\ref{thm:critical} identifies a linear test by looking at solutions close to zero. For large solutions there are two distinct issues. A negative potential obstructs scattering even for the Laplacian. A change of spatial operator can obstruct scattering even for a positive potential.

\topic{Local theory used in both proofs}
The scalar homogeneous Strichartz estimates \cite{KeelTao} extend to Hilbert coefficients by Minkowski in orthonormal coordinates since the output exponents are at least two. For Schr\"odinger we use the free $L^2\to L^4_{t,x}$ bound and the retarded $L^{4/3}_{t,x}\to L^4_{t,x}\cap L^\infty_t L^2_x$ bound. For waves we use the free energy estimate into $L^5_tL^{10}_x$ and $L^4_tL^{12}_x$. A force in $L^1_tL^2_x$ gives the same bounds by Minkowski. In all cases the state is continuous.

For integrals involving an additional fixed factor, including a spatial translate, we use the Christ--Kiselev argument of Section~\ref{sec:critical} with the factor included in the output operator. We use this truncation only when $p<q$. Lemma~\ref{forcedC} treats the case $p=q=2$ by a separate identity.

For the two nonlinearities the respective source bounds are $C\|u\|_4^3$ and $C\|w\|_{L^5 L^{10}}^5$. The corresponding difference estimates follow by replacing one factor by a difference. A contraction on an interval of small free norm gives existence, uniqueness in the local critical class and continuation across every finite endpoint of finite critical norm. Splitting into finitely many intervals of small norm gives stability on intervals of bounded critical norm. Finiteness on a half-line gives scattering by the Cauchy criterion for the source integral in the free frame. These arguments also apply to closed subspaces and projected gradients with the same multilinear bounds.

\begin{proof}[Necessity in Theorems~\ref{nls} and \ref{nlw}]
The conserved energies are
\[
 E_S=\tfrac12\int (|\nabla u|^2+W(u))\dx,\qquad
 E_W=\int\left(\tfrac12|w_t|^2+\tfrac12|\nabla w|^2+V(w)\right)\dx.
\]
For smooth data these follow by multiplication by the time derivative. The identities pass to energy data on compact existence intervals by approximation. In the Schr\"odinger case a solution with finite $L^4$ norm on such an interval preserves $H^1$ regularity there. Apply the same Strichartz estimate to spatial difference quotients on successive intervals of small $L^4$ norm, absorbing $C\|u\|_4^2$ times the difference quotient norm.

If the potential is negative at $z_0$, take initial position $A\phi(x)z_0$ with $\phi$ a nonzero real smooth compactly supported function and velocity zero for the wave. Large $A$ gives negative energy. A global Schr\"odinger solution of finite $L^4_{t,x}$ norm has times tending to infinity at which $\|u(t)\|_4\to0$. This contradicts negative energy. For the wave, scattering implies $\|w(t)\|_6\to0$ by the homogeneous Sobolev inequality and decay of free waves in $L^6$. The latter follows by smooth compactly supported finite-component approximation, the free $O(t^{-1})$ supremum estimate for these data and support in a shell of volume $O(t^2)$. Again negative energy is impossible.
\end{proof}

\subsection{A finite-rank counterexample}\label{sectionnegative}
The nonlinearity in this section is exactly the positive radial one. The operator acts in the same way on every component. Take $k=2$ in dimension two and $k=4$ in dimension three. Proposition~\ref{prop:conjugate} will identify precisely when a unitary conjugation also intertwines the force.

\begin{proof}[Proof of Theorem~\ref{counter}]
Choose a real nonzero radial bump $a(r)$ supported away from the origin. Normalize it so that the functions $\psi_j(x)=a(|x|)x_j/|x|$, $1\le j\le d$, are orthonormal in scalar $L^2$. Put $\Psi=(\psi_1,\ldots,\psi_d)$ and $q=|\Psi|^k=|a|^k$. By symmetry
\[
 m=\int q|\psi_j|^2\dx,\qquad s^2=\int (q-m)^2|\psi_j|^2\dx>0
\]
are independent of $j$. Orthogonality of the angular functions shows that $\{\psi_j,(m-q)\psi_j/s\}_{j=1}^d$ is an orthonormal family.

Put $D_0=-\Delta$ and $g_j(x)=\lambda^{d/2}\psi_j(\lambda x)$. With $\mu=\ip{D_0 g_j}{g_j}$ the residual norm $\|(D_0-\mu)g_j\|_2$ is independent of $j$ and equals $\lambda^2$ times its positive value at $\lambda=1$. Positivity follows because $-\Delta$ has no $L^2$ eigenvectors. Choose $\lambda$ to make this norm $s$. Since $D_0$ preserves the angular factors, $\{g_j,(D_0-\mu)g_j/s\}_{j=1}^d$ is also orthonormal.

Map the second frame to the first in the indicated order, extend orthogonally on their finite-dimensional span and use the identity on its orthogonal complement. This defines $J$. Thus
\[
 D\psi_j=\mu\psi_j+(m-q)\psi_j,\qquad
 \boxed{\,D\Psi+|\Psi|^k\Psi=(\mu+m)\Psi.\,}
\]
Two distinct components overlap on open sets and their ratio varies with the angle. Thus no fixed rotation of the coefficients reduces the profile to one nonzero component.

Every vector in the frame span is smooth and compactly supported. Consequently $J-I$ and $J^*-I$ have finite sums of smooth product kernels. Expanding $JD_0J^*-D_0$ and integrating by parts gives the assertion about $D$. The same kernels give the $L^p$ bounds. For the homogeneous energy space use $|\ip{f}{h}|\le\|f\|_6\|h\|_{6/5}$ and Sobolev. The spectral calculus conjugates each free solution operator by $J$, proving the linear bounds. In particular $D$ is injective with purely absolutely continuous spectrum. Since $J$ preserves the Schwartz class, $J\mathcal S$ is a graph core for $D$ contained in $L^4$. Thus the example also meets the core condition in Theorem~\ref{thm:critical}.

Write $\omega=\mu+m>0$. Take
\[
 u(t)=e^{-i\omega t}\Psi,\qquad
 w(t)=e^{i\sqrt\omega t}\Psi
\]
in the respective dimensions. The wave can equivalently be written in real coordinates $(\cos(\sqrt\omega t)\Psi,\sin(\sqrt\omega t)\Psi)$. These solve the equations and have infinite critical spacetime norms. They cannot scatter even in the state norm. Every free Schr\"odinger orbit and every free wave energy orbit tend weakly to zero by Fourier transformation, polar coordinates and the Riemann--Lebesgue lemma, first for smooth frequency data away from zero and then by density. Conjugation preserves this property. The constructed solutions return periodically to the same nonzero state.
\end{proof}

\topic{Size of the perturbation}
Conjugate $D$ by the unitary dilation $S_\nu f(x)=\nu^{d/2}f(\nu x)$ and put $D_\nu=\nu^2S_\nu D S_\nu^*$. Then $\|D_\nu-D_0\|_{2\to2}=\nu^2\|D-D_0\|_{2\to2}$. The rescaled profile $\nu^{2/k}\Psi(\nu x)$ solves the same eigenvalue equation with frequency parameter $\nu^2\omega$. The critical data norm is unchanged. Thus even arbitrarily small operator norm of this perturbation does not suffice. The example is nonlocal. It says nothing adverse about any particular class of local scalar potentials.

\section{The cubic equation and modified energy}\label{nlsstart}
We prove sufficiency in Theorem~\ref{nls}. Our argument uses Wang's high-frequency strategy \cite[\S\S3--7]{Wang}. We include the estimates since a componentwise proof can change the conclusion when the coefficient dimension grows. Three points will matter. We estimate a whole cubic map, keep the full tensor in the positive virial term, and take finite differences before contracting a pair of tensors.

Start with smooth finite-dimensional solutions, $W\ge0$, $\|f\|_2\le M$ and $\|T\|\le C_0$. The estimates may depend on $M,C_0$ and fixed cutoffs, never on the dimension, the smooth norms or the length of the time interval. Such solutions exist globally. Indeed the energy bounds the gradient, so the two-dimensional Gagliardo--Nirenberg inequality gives a uniform spatial $L^4$ bound. The local continuation criterion and persistence of higher regularity then apply. One can differentiate the cubic repeatedly on intervals of small $L^4_{t,x}$ norm, absorbing the highest derivative as in Section~\ref{statements}. Smooth decaying approximations justify the integrations below.

\subsection{Three quantities}
Use a real radial smooth multiplier $P_R$ with symbol $\chi(\xi/R)$, $0\le\chi\le1$, equal to one on the unit ball and zero outside the ball of radius two. Write $Q_R=I-P_R$. Fix
\[
 \eps=1/100,\quad a=1/100,\quad L=N^{1-\eps},\quad
 v=P_Nu,\quad \ell=P_Lu=P_Lv,\quad z=Q_Lu,
\]
where $N$ is sufficiently large. On a compact interval $I$ starting at zero put
\begin{align*}
 \mathcal E_N&= E_S(v)+\tfrac12N^2\|Q_Nu\|_2^2,\qquad
 Y_I(h)=\sup_{d\in\R^2}\big\||\ell(t,x+d)|\,|h(t,x)|\big\|_{L^2_{t,x}(I)},\\
 Z&=\|z\|_{L^4_{t,x}(I)},\qquad Y=Y_I(Q_{aN}u).
\end{align*}
We omit $I$ from subscripts when unambiguous. The argument also works on intervals ending at zero, with reversed integration. All spacetime norms in Section~\ref{nlsstart} use $I$ unless a subinterval is specified. At a fixed time the norm is spatial. Assume $\mathcal E_N(0)\le1/4$ and provisionally
\begin{equation}\label{boot}
 \sup_I\mathcal E_N\le1,\qquad Z\le N^{-2/3},\qquad Y\le N^{-1-\eps/4}.
\end{equation}
We will obtain
\begin{equation}\label{improve}
 \sup_I\mathcal E_N\le\tfrac12,\qquad
 Z\lesssim N^{-3/4+2\eps},\qquad Y\lesssim N^{-1-\eps/2}.
\end{equation}
All three bounds in \eqref{boot} then persist on every finite interval by continuity. For the supremum over translates, on a compact time interval the change in its square is bounded by the integral over the added times of $\|\ell(t)\|_\infty^2\|Q_{aN}u(t)\|_2^2$.

\subsection{The commutator}
Put $R=P_NF(u)-F(v)$, so $iv_t+\Delta v=F(v)+R$. Write $D_4=Y^2+YZ^2+Z^4$. For a scalar bounded function $q=q(t,x)$ of spatial Fourier support in $|\xi|\le L$ and supremum at most one, we claim
\begin{align}
 \int_I|\mathcal E_N'(t)|\dt&\lesssim N^2 D_4\lesssim N^{-\eps/2},\label{comm}\\
 \int_I\left|\int q\,\ip{\p^\alpha R}{\p^\beta v}\dx\right|\dt
 &\lesssim N^{|\alpha|+|\beta|}D_4,\qquad |\alpha|+|\beta|\le1.
 \label{test}
\end{align}

\begin{proof}
Differentiation and the real chain rule bound the energy variation by the time integrals of the absolute spatial pairings of $R$ with $-\Delta v$ and $F(v)$, and of $N^2Q_N F(u)$ with $Q_Nu$. Each integrand has four or six factors. In an $R$ term at least one of its three inputs must be high, since the multiplier of $R$ vanishes when all three frequencies are at most $N/3$. In the last pairing $Q_Nu$ already gives a high frequency.

Here is a smooth way to retain two high factors. Expand each input as $P_{aN}u+Q_{aN}u$ (also inside $v$). Terms with all three inputs of $R$ low vanish. If just one of the four or six factors is high, frequency balance in the spatial integral forces that factor to have frequency at most $10aN+L<N/3$. Thus these terms also vanish, including those with $q$. For the $Q_Nu$ pairing use $Q_Nu=Q_NQ_{aN}u$ and the same balance. In a sextic term keep two high factors and two more factors. The two discarded factors can be chosen among the three inputs to $F(v)$, since at least one high factor lies inside $R$. Each discarded input has spatial supremum $\lesssim NM$ by Bernstein.

Split each remaining low input as $\ell+P_{aN}z$. Every remaining non-$\ell$ input is bounded in $L^4_{t,x}$ by $CZ$, since $Q_{aN}u=Q_{aN}z$. A high input paired with a translate of $\ell$ costs at most $CY$ in $L^2_{t,x}$. These assertions survive each outer smooth projection, since expanding its kernel merely translates a group of factors and costs its $L^1$ norm. Derivatives on $v$ or $R$ cost $CN$ each by inserting a smooth cutoff at $8N$ on the differentiated output. The kernel of $Q_N$ is a finite measure of uniformly bounded variation.

With two, one or zero remaining $\ell$ factors, H\"older gives $Y^2$, $YZ^2$ or $Z^4$, respectively. The bounded multilinear estimate is applied directly at the translated arguments. No coordinate sum occurs. This proves both inequalities and the first bound of \eqref{improve} for large $N$.
\end{proof}

\subsection{A bilinear estimate for Hilbert coefficients}\label{vir}
For $a,b\in\HH$, identify $a\otimes\bar b$ with the operator $x\mapsto\ip{x}{b}a$. Write $S_2$ for the Hilbert--Schmidt norm and $S_1$ for the trace norm. Both equal $|a||b|$ on a single such product. In this section a product under a spatial derivative includes differentiation of both factors.

\topic{The positive identity}
Choose an even nonnegative Schwartz function $\varphi$ of integral one with Fourier support in the unit ball and positive integral near zero, for instance the normalized square modulus of a suitable band-limited Schwartz function. Set
\[
 A=(L^{-2}+|\,\cdot\,|^2)^{1/2}*L^2\varphi(L\,\cdot\,),\qquad
 b_L(x)=L(1+L|x|)^{-3}.
\]
Then $|\nabla A|\le1$, $\supp\widehat{\nabla A}\subset\{|\xi|\le L\}$ and $D^2 A\gtrsim b_L I$. The last inequality follows by differentiating the square root twice in a unit direction and restricting its convolution to the ball of radius $L^{-1}$.

For two fields $U(t,x),V_1(t,y)$ write $\rho_U=|U|^2$, $p_{U,j}=\im\ip{\p_j U}{U}$ and define $\rho_{V_1},p_{V_1}$ in the same way. Put
\begin{align*}
 \mathcal M(t)&=\iint \nabla A(x-y)\cdot
       (p_U(x)\rho_{V_1}(y)-\rho_U(x)p_{V_1}(y))\dx\dd y,\\
 B_j(x,y)&=\p_j U(x)\otimes\overline{V_1(y)}
             +U(x)\otimes\overline{\p_j V_1(y)},\\
 \mathcal I(U,V_1)&=\int_I\iint b_L(x-y)\sum_j\|B_j(x,y)\|_{S_2}^2\dx\dd y\dt .
\end{align*}
We use $U=v$ and take $V_1$ to be $v$, a free solution or a forced linear solution. Independent spatial translations of the two fields are permitted throughout.

If $iU_t+\Delta U=F(U)+R_U$, direct differentiation gives
\begin{align*}
 \p_t\rho_U&=-2\operatorname{div}p_U+d_U,\qquad d_U=2\im\ip{R_U}{U},\\
 \p_t p_{U,j}&=\tfrac12\p_j\Delta\rho_U
    -2\sum_k\p_k\re\ip{\p_j U}{\p_k U}
    -\p_j W(U)+e_{U,j},\\
 e_{U,j}&=\re\big(\ip{\p_j U}{R_U}-\ip{\p_j R_U}{U}\big).
\end{align*}
For $V_1$ use either the same polynomial or zero with the appropriate remainder. The pressure term follows from $2\re\ip{\p_jU}{F(U)}-\p_j\ip{F(U)}{U}=-\p_jW(U)$. On differentiating $\mathcal M$, the terms without remainders are
\begin{align*}
 &2\sum_{j,k}\iint A_{jk}(x-y)\re\ip{B_j}{B_k}_{S_2}\dx\dd y\\
 &\hspace{8mm}+\iint\Delta A(x-y)\big(W(U)\rho_{V_1}+\rho_U W_1(V_1)\big)\dx\dd y.
\end{align*}
Here $W_1$ is $W$ or zero. To check the mixed terms, the two derivatives of $\Delta\rho$ give the contraction of $A_{jk}$ with $\p_j\rho_U\p_k\rho_{V_1}$ after integration by parts. The two mass equations subtract $4p_{U,j}p_{V_1,k}$. Their sum is exactly the cross term in the expanded tensor square. The other terms are the two gradient squares. Thus the time integral of the displayed expression controls $\mathcal I$.

The $U$ error is the integral of $\nabla A\cdot(e_U\rho_{V_1}-d_U p_{V_1})$ over $x,y$. The $V_1$ error interchanges the two fields. With $U=v$, integrate the other variable first, obtaining band-limited scalar tests for \eqref{test}. Hence the time integral of the absolute $U$ error is at most
\begin{equation}\label{virerror}
 C D_4 \sup_I\big(N\|\rho_{V_1}\|_1+\|p_{V_1}\|_1\big).
\end{equation}
Also $|\mathcal M|\lesssim\|\rho_{V_1}\|_1+\|p_{V_1}\|_1$ since $\|v\|_{H^1}\lesssim_M1$. Applying these facts to two copies of $v$, or to $v$ and $h=e^{it\Delta}g$ with frequencies at most $2K$, $K\ge1$, gives
\begin{equation}\label{virbounds}
 \mathcal I(v,v)\lesssim1,\qquad \mathcal I(v,h)\lesssim K\|g\|_2^2 .
\end{equation}
For the latter use $\|p_h\|_1\le 2K\|g\|_2^2$ and $N^2D_4\lesssim1$. The same estimates hold on subintervals and for all translates.

\subsection{Diagonal and separated products}
If $D(x,y)$ has $x$ frequencies at most $2N$, convolution in $x$ and Cauchy--Schwarz give
\[
 |D(y,y)|^2\lesssim (N^2/L)\int b_L(x-y)|D(x,y)|^2\dx .
\]
Indeed a reproducing kernel is bounded by $C N^2(1+N|x-y|)^{-4}$. Apply this to $B_j$. With independent translates understood and norms in $L^2_{t,x}(S_2)$, \eqref{virbounds} yields
\begin{equation}\label{gradprod}
 \|\nabla(v\otimes\bar v)\|_2\lesssim N/\sqrt L,\qquad
 \|\nabla(v\otimes\bar h)\|_2\lesssim N^{3/2}\|g\|_2/\sqrt L
\end{equation}
for free $h$ of frequencies at most $2N$ in the second bound.

If $h$ is supported in $K/2\le|\xi|\le2K$ with $K\ge cN$ for fixed $c>0$, the frequencies of $\ell\otimes\bar h$ have modulus at least $K/4$ for large $N$. Now $\nabla(\ell\otimes\bar h)(y)$ is the convolution in $x$ of $B(v,h)(x,y)$ against the kernel of $P_L$ evaluated at $x=y$. This kernel is bounded by $C L b_L(x-y)$. By Plancherel, with translates in the right side,
\begin{equation}\label{highY}
 Y_I(h)^2\lesssim (L/K^2)\sup_d\mathcal I(v(\cdot,\cdot+d),h).
\end{equation}
For free $h$ this gives $Y_I(h)\lesssim\sqrt{L/K}\|g\|_2$. It also gives a useful crude bound, for every fixed $0<c<a$,
\begin{equation}\label{basecrude}
 Y_I(Q_{cN}u)\lesssim Y+L^{-1/2}.
\end{equation}
Indeed $(P_{aN}-P_{cN})u=(P_{aN}-P_{cN})v$. In the first estimate of \eqref{gradprod} convolve the two factors separately by $P_L$ and $P_{aN}-P_{cN}$. Their product has a frequency gap $\gtrsim_c N$, so division by $N$ proves \eqref{basecrude}.

\subsection{Forced high frequencies}
Write $\mathcal D_m f(t)=\int_{t_0}^t e^{i(t-s)\Delta}m(D)f(s)\dd s$, with $t_0$ either endpoint of a subinterval $J\subset I$. We use a spatial Fourier multiplier $m(D)$ of norm at most one on $L^2$. With frequency support in $|\xi|\le2N$,
\begin{equation}\label{dualgrad}
 \|\mathcal D_m f\|_{L^4(J)}\lesssim\|f\|_{L^{4/3}(J)},\quad
 \|\nabla(v\otimes\overline{\mathcal D_m f})\|_{L^2(J;S_2)}
       \lesssim N^{3/2}L^{-1/2}\|f\|_{L^{4/3}(J)} .
\end{equation}
Spacetime norms here and below include all spatial variables. For the full time integral use dual free Strichartz followed by free Strichartz or \eqref{gradprod}, respectively. Then restrict time as in Section~\ref{statements}, since $4/3<2,4$. The first bound needs no frequency support. Similarly for an annulus at $K\ge cN$,
\begin{align}
 Y_J(\mathcal D_m f)&\lesssim (L/K)^{1/2}\|f\|_{L^{4/3}(J)},\label{forcedA}\\
 \|\mathcal D_m f\|_{L^4(J)}&\lesssim (L/K)^{1/2}\|g\|_{L^2(J)}
          \quad\text{if } |f|\le|\ell|g.\label{forcedB}
\end{align}
For \eqref{forcedB} the full integral uses duality against the separated free product in \eqref{highY} to bound its free datum. Time restriction now uses $2<4$. Here is the dual estimate explicitly. For $\|b\|_2=1$,
\[
 \left|\int_J\int\ip{f(s,x)}{e^{is\Delta}m(D)^*b(x)}\dx\dd s\right|
 \le\|g\|_2 Y_J(e^{is\Delta}m(D)^*b)
 \lesssim \sqrt{L/K}\|g\|_2.
\]
For time restriction, write $f=|\ell|g\,a(t,x)$ with $|a|\le1$ and hold $a$ fixed. The full operator on $g$ is then linear. This argument allows any multilinear contraction satisfying the pointwise bound.

The remaining estimate has time exponent two on both sides. The Christ--Kiselev argument no longer applies. Here we use the forced identity of \cite[\S5]{Wang} on the whole Hilbert space.

\begin{lemma}\label{forcedC}
Let $m$ be supported at $K/2\le|\xi|\le2K$, $K\ge cN$, with kernel of bounded $L^1$ norm. For $|f|\le|\ell|g$ one has
\[
                 Y_J(\mathcal D_m f)\lesssim (L/K)\|g\|_{L^2(J)} .
\]
\end{lemma}
\begin{proof}
Write $h=\mathcal D_m f$, $R_h=i m(D)f$, $B=Y_J(h)$ and $G=\|g\|_2$. Expanding the kernel and using the supremum over translates in $B$ gives
\[
 \sup_d\int_J\int |h(t,x+d)|\,|R_h(t,x)|\dx\dt\lesssim BG .
\]
When either factor is differentiated the bound becomes $CKBG$ by inserting a differentiated reproducing kernel of $L^1$ norm $O(K)$. The mass equation gives $\sup_J\|h(t)\|_2^2\lesssim BG$ since $h(t_0)=0$. Consequently the boundary actions and \eqref{virerror} for $(v,h)$ cost $O(KBG)$. The remaining error contains $d_h,e_h$ paired with convolutions of $\rho_v,p_v$ against the bounded $\nabla A$. Their coefficients are bounded by $\|v\|_{H^1}^2$, hence this error also costs $O(KBG)$. All estimates are uniform in the translation of $v$. Equation \eqref{highY} gives $B^2\lesssim (L/K)BG$, as required. On finite intervals the computations can first be made for smooth forces, or justified by $L^1_tL^2_x$ approximation after projection since $\ell$ is bounded.
\end{proof}

\subsection{Improving the very high frequencies}
We give the iteration since it avoids an assumption about the interaction of distinct components. For a fixed $c>0$, decompose $Q_{cN}$ by a smooth dyadic partition into annuli $K\gtrsim cN$. Each kernel has bounded $L^1$ norm. The sum of $(L/K)^\alpha$ is $O_c(N^{-\eps\alpha})$ for every fixed $\alpha>0$. The initial tail obeys
\[
 \|Q_{cN}u(t)\|_2\lesssim_c N^{-1}
\]
by \eqref{boot}, separating $v$ from $Q_Nu$.

Put $Y_c=Y_I(Q_{cN}u)$. For $c'=c/4$ the Duhamel formula and the preceding estimates give
\begin{equation}\label{Yiteration}
 Y_c\lesssim_c N^{-1-\eps/2}
       +N^{-\eps/2} Z^3+N^{-\eps}(Z^2+Y_{c'}).
\end{equation}
Indeed the free datum uses \eqref{highY}. In $F(\ell+z)$ the term with three $\ell$ factors is killed by the high cutoff. Three $z$ factors use \eqref{forcedA}. One $\ell$ and two $z$ factors use Lemma~\ref{forcedC} with $g=C_0|z|^2$. In terms with two $\ell$ factors replace $z$ by $Q_{c'N}u$, because the discarded part has output frequency at most $2c'N+4L<cN$. Lemma~\ref{forcedC} now uses $g=C_0|\ell|\,|Q_{c'N}u|$. These arguments apply to every placement of the conjugate slot.

Choose an integer $j>2/\eps$. Iterate \eqref{Yiteration} from $c=a$ down to $a4^{-j}$. All thresholds are fixed before $N$ is chosen. The last term is $O(N^{-j\eps}(Y+L^{-1/2}))$ by \eqref{basecrude}, with a possibly large fixed coefficient. The other terms sum to $O(N^{-1-\eps/2})$. This proves the improvement for $Y$. For $Q_Nu$ itself, use free Strichartz, \eqref{dualgrad} and \eqref{forcedB} on the same expansion. With two $\ell$ factors the third may now be replaced by $Q_{aN}u$. This gives
\begin{equation}\label{QN}
       \|Q_Nu\|_{L^4(I)}\lesssim N^{-1}+Z^3+N^{-\eps/2}(Z^2+Y)
       \lesssim N^{-1}.
\end{equation}

\subsection{The intermediate frequencies}\label{nlsend}
It remains to improve $Z$. The issue is that the form defining $W$ may have many coefficients. An estimate for each individual product, followed by summation in the components, would not prove Theorem~\ref{nls}.

\topic{A trace norm estimate}
For any pairing of a linear and a conjugate slot on each side of a bounded four-linear form, its value on two rank-one matrices is bounded by $C_0$ times the product of their trace norms. Singular value decompositions therefore give a bilinear form bounded on $S_1\times S_1$ with the same bound, including when the slots are regrouped. There need be no comparable bound on $S_2\times S_2$.

\begin{lemma}\label{ranktwo}
If $D(x)=f(x)\otimes\overline{g(x)}$ then
\[
 \|Q_\delta D\|_{L^2_{t,x}(S_1)}
    \lesssim\delta^{-1}\|\nabla D\|_{L^2_{t,x}(S_2)} .
\]
The same holds after independent translations of $f,g$.
\end{lemma}
\begin{proof}
For each spatial derivative, $\p_jD$ is the sum of two rank-one operators. Hence $\|\p_j D\|_{S_1}\le\sqrt2\|\p_j D\|_{S_2}$ pointwise. If $k_\delta$ is the kernel of $P_\delta$, then
\[
 Q_\delta D(x)=\int k_\delta(y)\int_0^1 y\cdot\nabla D(x-\theta y)\dd\theta\dd y .
\]
Apply Minkowski and $\int |y||k_\delta(y)|\dd y\lesssim\delta^{-1}$. The rank estimate is used before convolution. The filtered matrix itself may have high rank.
\end{proof}

\subsection{Separating two frequency differences}
Write $v_{\ge r}=\one_{\{|\xi|\ge r\}}(D)v$. This is an $L^2$ projection. On a finite interval the $L^4$ norm of this band-limited output is finite by Bernstein. No $L^4$ bound for a sharp disc projection is used. For $L/2\le\rho<r\le L$ and a finite partition of $I$ into intervals $J$, we prove
\begin{align}
 \|v_{\ge r}\|_{L^4(J)}
 &\lesssim L^{-1}+\|v_{\ge\rho}\|_{L^4(J)}^3+e_J,\label{med}\\
 \left(\sum_J e_J^2\right)^{1/2}
 &\lesssim N^{5/2}/[L(r-\rho)^2].\label{error}
\end{align}

\pstep{The free datum and the source correction}
Start the equation for $v$ at the left endpoint of $J$ and project to $|\xi|\ge r$. The free term costs $C/L$ by the gradient bound. The source is $P_NF(u)$. We first replace it by $P_NF(v)$. Expand $u=\ell+z$, $v=\ell+P_Nz$ and $z-P_Nz=Q_Nu$. For terms with zero or one $\ell$ the differences are bounded in $L^{4/3}_{t,x}(I)$ by
\[
                 C\big(N^{-1}Z^2+YZ\big)
\]
using \eqref{QN} and $\||\ell|\,|Q_Nu|\|_2\lesssim Y$, the latter by $Q_N=Q_NQ_{aN}$ and expansion of the kernel. The square sum over $J$ of the resulting $L^4$ Duhamel norms, after taking the square root, has the same bound by \eqref{dualgrad} and $\ell^{4/3}\subset\ell^2$. The terms with two $\ell$ factors contain $Q_Nu$ and their projected output has frequencies in $[N/2,2N]$. Apply \eqref{forcedB} on each $J$ with majorant $C|\ell|^2|Q_Nu|$, giving square sum norm $\lesssim N^{-\eps/2}Y$. These errors all fit \eqref{error}.

\pstep{The projected cubic}
Pair the remaining retarded term on $J$ against a unit $L^{4/3}_{t,x}$ test. Moving the time integral and projection to the test gives an advanced wave $h$ with frequencies $r\le|\xi|\le2N$. By \eqref{dualgrad},
\[
 \|h\|_{L^4(J)}\lesssim1,\qquad
 \|\nabla(v(\cdot-d)\otimes\bar h)\|_{L^2(J;S_2)}
                  \lesssim N^{3/2}/\sqrt L
\]
uniformly in the spatial shift $d$. The resulting integral has slots $v,\bar v,v,\bar h$ with a bounded four-linear contraction. Use frequencies measured before conjugation, so $\xi_1-\xi_2+\xi_3-\xi_4=0$. Put $\delta=(r-\rho)/8$.

Split first in $\xi_1-\xi_4$ by $Q_\delta+P_\delta$. In the high term insert $Q_{\delta/2}$ on the complementary pair, whose frequency is opposite. The two filtered matrices are contracted by the regrouped form above. By Lemma~\ref{ranktwo} and Cauchy--Schwarz the cost is at most
\[
 C\delta^{-2}N^{3/2}L^{-1/2}\,A_J(0),\qquad
 A_J(d)=\|\nabla(v(\cdot-d)\otimes\bar v)\|_{L^2(J;S_2)}.
\]
In the low term expand $P_\delta$ as convolution in $y$. The first and fourth slots are shifted by $y$ and the others are unchanged. Regroup the third and fourth slots and split in $\xi_3-\xi_4$. The two matrix products before the high cutoffs are now $v(x)\otimes\overline{h(x-y)}$ and $v(x-y)\otimes\overline{v(x)}$. Thus the high term has the preceding bound with $A_J(0)$ replaced by $\int |k_\delta(y)| A_J(y)\dd y$. The uniform translated bound on the other pair was essential here. For each $d$, \eqref{gradprod} gives
\[
 \left(\sum_J A_J(d)^2\right)^{1/2}\lesssim N/\sqrt L .
\]
Minkowski after the square sum proves \eqref{error} for the two high terms. Taking a separate supremum over shifts inside each $A_J$ would not justify this step.

In the remaining term both differences have length at most $2\delta$. Then $|\xi_2-\xi_4|\le4\delta$, so every input frequency has modulus greater than $\rho$. Replace all three copies of $v$ by $v_{\ge\rho}$. Expanding both low multipliers in their kernels yields four translated factors. H\"older bounds this term by $C\|v_{\ge\rho}\|_{L^4(J)}^3$. This proves \eqref{med}--\eqref{error}.

\subsection{Closing the estimates}
Set $A(r)=\|v_{\ge r}\|_{L^4(I)}^4$. Partition $I$ into successive intervals on which $\|v_{\ge r}\|_4$ is a fixed large multiple of $L^{-1}$, except possibly the last. This is possible since $v$ is band limited and $I$ is finite. Each full interval has either $\|v_{\ge\rho}\|_4^3\gtrsim L^{-1}$ or $e_J\gtrsim L^{-1}$. Counting the former by the fourth power of the norm and the latter by the square sum gives
\[
 A(r)\lesssim L^{-4}+L^{-8/3} A(\rho)
                    +\frac{N^5}{L^4(r-\rho)^4}.
\]
Choose $\rho=(r+L/2)/2$. Multiply by $(r-L/2)^4$ and take the supremum over $L/2<r\le L$. This supremum is finite on $I$ by Bernstein. The middle term is absorbed for large $N$ since its coefficient is at most $16C L^{-8/3}$. At $r=L$ this gives $A(L)\lesssim L^{-4}+N^5/L^8$. Thus
\[
 Z\le \|Q_L v_{\ge L}\|_4+\|Q_Nu\|_4
       \lesssim L^{-1}+N^{5/4}L^{-2}+N^{-1}
       \lesssim N^{-3/4+2\eps}.
\]
This completes \eqref{improve}. In particular, for the scaled smooth data satisfying the initial energy hypothesis, \eqref{QN} and the two-dimensional Gagliardo--Nirenberg inequality applied to $|v|$ give
\begin{equation}\label{local4}
 \|u\|_{L^4(I)}\lesssim_M |I|^{1/4}+N^{-1}.
\end{equation}
The right side may also depend on the fixed polynomial bound. It is independent of the dimension.

\subsection{From arbitrary data to scattering}
Fix $f\in L^2(\R^2;\HH)$ and $M>\|f\|_2$. Choose $N$ first using the preceding proof. For $f_\lambda(x)=\lambda^{-1}f(x/\lambda)$, dominated convergence in frequency gives
\[
 \|\nabla P_N f_\lambda\|_2^2+N^2\|Q_N f_\lambda\|_2^2\longrightarrow0
                   \quad(\lambda\to\infty).
\]
In fact the first symbol on the original Fourier variables is bounded by $4N^2$ and tends to zero. The potential term tends to zero by $\int |P_N f_\lambda|^4\lesssim M^2\|\nabla P_N f_\lambda\|_2^2$. Fix one sufficiently large $\lambda$. The initial energy hypothesis then holds for close smooth approximations of the scaled data. It also holds for their finite-dimensional restrictions with the same constants.

To treat an arbitrary coefficient space, reduce to a separable invariant space by starting with the essential range of $f$ and adjoining the images of triples under $T$, taking closed linear spans and iterating countably many times. Choose increasing finite-rank orthogonal projections $\Pi_n$ converging strongly to the identity there. On each range use $W$ restricted to that range, whose gradient is $\Pi_n F$. Take smooth data in the range approaching $f_\lambda$. The preceding bounds apply to the projected solutions $u_n$ on every fixed finite interval in either direction.

Here is why convergence of the coefficient projections suffices. Compare $u_n$ on a compact subinterval of the maximal solution $u$ for $f_\lambda$ to that exact solution, using the projected equation with error $(I-\Pi_n)F(u)$. This error tends to zero in $L^{4/3}$ by dominated convergence. Subdivision into intervals of small $\|u\|_4$ gives convergence in $C_tL^2_x\cap L^4_{t,x}$ since the Lipschitz estimates are uniform in $n$. No uniform approximation of $F(u_n)$ is required. Bound \eqref{local4} therefore holds on every compact interval starting at zero inside the lifespan. It excludes either finite endpoint by the continuation criterion. Undo the scaling $u(t,x)\mapsto\lambda^{-1}u(t/\lambda^2,x/\lambda)$ to obtain global existence for all $L^2$ data.

Finally, $F(cz)=|c|^2cF(z)$ implies that the pseudoconformal transform
\[
 \widetilde u(s,y)=|s|^{-1}e^{i|y|^2/(4s)}u(-1/s,y/s)
\]
solves the same equation away from $s=0$. Differentiate for smooth data and use stability on compact intervals away from zero for general data. Its data at $s=-1$ and $s=1$ separately generate global solutions. By uniqueness these continue the respective transformed branches to zero. The spacetime Jacobian gives
\[
 \int_{|t|\ge1}\int |u|^4\dx\dt
     =\int_{0<|s|\le1}\int |\widetilde u|^4\dd y\dd s<\infty .
\]
The two branches need not agree at zero. This proves Theorem~\ref{nls}.

\topic{A limitation of the estimate}
The dilation $\lambda$ was chosen from the frequency tail of the individual datum. Neither the passage to Hilbert coefficients nor this continuation argument produces a numerical bound depending only on the mass.

\subsection{The scalar equation and Sobolev data}
\begin{corollary}\label{cor:persistence}
Under the hypotheses of Theorem~\ref{nls}, let $W\ge0$. For every $s\ge0$ the equation is globally well posed in $H^s(\R^2;\HH)$ and its solutions scatter in $H^s$. In particular the scalar choice $\HH=\C$, $W(z)=|z|^4/2$ gives all four conclusions in Section~\ref{sec:classics}.
\end{corollary}
\begin{proof}
For an interval $J$ write $X(J)=C_b(J;L^2_x)\cap L^4(J\times\R^2)$ with the sum norm, and write $Y(J)=L^{4/3}(J\times\R^2)$. Measure regularity of order $s=k+\theta$, $k$ a nonnegative integer and $0\le\theta<1$, by
\[
 \|v\|_{X_s}=\sum_{|\alpha|\le k}\|\partial^\alpha v\|_X
   +\sum_{|\alpha|=k}\left(\int_{\R^2}
   \|\delta_h\partial^\alpha v\|_X^2\,\frac{\dd h}{|h|^{2+2\theta}}\right)^{1/2},
 \qquad \delta_h v(x)=v(x+h)-v(x).
\]
Omit the last sum for $\theta=0$. Define $Y_s$ in the same way. The $L^2_x$ version for a datum is equivalent to $H^s$ by Plancherel, since the integral of $|e^{ih\cdot\xi}-1|^2$ against the displayed weight is $c_\theta|\xi|^{2\theta}$ when $0<\theta<1$. Spatial derivatives and translations commute with the free evolution. Strichartz applied before integrating in $h$ therefore gives, for $a\in J$,
\[
 \|u\|_{X_s(J)}\le C_s\big(\|u(a)\|_{H^s}+\|F(u)\|_{Y_s(J)}\big).
\]
Time continuity in $H^s$ follows by dominated convergence in the difference integral.

By Theorem~\ref{nls} split each half-line into finitely many intervals where $\|u\|_4\le\eta$. For $s>0$ put $r=k-1$ when $\theta=0$ and $r=k$ otherwise. The product rule gives
\begin{equation}\label{eq:persist}
 \|F(u)\|_{Y_s}\le C_s\big(\eta^2\|u\|_{X_s}+\|u\|_{X_r}^3\big).
\end{equation}
Indeed, the term with all the derivatives and the difference on one factor costs $\eta^2\|u\|_{X_s}$ by H\"older. At integer order all other factors have order at most $k-1$. At fractional order, a difference falling on a derivative of order at most $k-1$ costs $C\min(1,|h|)\|u\|_{X_k}$ by translation and the fundamental theorem of calculus. This is square integrable against the weight. The two other factors cost at most $\|u\|_{X_k}^2$. This proves \eqref{eq:persist} in every case.

First induct on the integers, then treat the last fractional order. Choose $\eta$ small enough to absorb the highest term for all these orders and proceed along the intervals from zero. For rigor apply the estimates first to smooth approximations. Local $L^2$ stability keeps the same partition valid with $2\eta$ for all sufficiently close data. At each positive order subtract the two cubics. The term with all regularity on the difference again absorbs. Terms with all regularity on another factor cost at most
\[
 C_s(\|u\|_{X_s}+\|v\|_{X_s})(\|u\|_4+\|v\|_4)\|u-v\|_4 .
\]
The remaining terms cost at most $C_s(\|u\|_{X_r}+\|v\|_{X_r})^2\|u-v\|_{X_r}$. Thus the approximations are Cauchy and the same induction gives continuous dependence.

Finally $F(u)$ has finite $Y_s$ norm on each half-line. Its tail tends to zero by absolute continuity and dominated convergence in $h$. Dual Strichartz, again commuting derivatives and differences, bounds the $H^s$ norm of $\int_a^b e^{-it\Delta}F(u(t))\dd t$ by $C_s\|F(u)\|_{Y_s([a,b])}$. The Cauchy criterion proves scattering.
\end{proof}

\section{The quintic wave equation}\label{wave}
We prove the positive direction of Theorem~\ref{nlw}. Only real inner products occur in this section. We write them as dots. The proof uses the scaling multiplier and energy flux of the classical critical wave argument \cite{BS,Tao}. We give details to cover a possibly degenerate potential and arbitrary Hilbert coefficients.

\subsection{A bound for the force}
Positivity gives the useful inequality
\begin{equation}\label{gradV}
       |G(z)|\lesssim |z|^2 V(z)^{1/2}
                         \lesssim |z|^4 V(z)^{1/6}.
\end{equation}
For $|z|=1$, choose $h=G(z)/|G(z)|$ if the gradient is nonzero. On the unit ball around $z$ the multilinear norm supplies a common bound $C\ge1$ for the gradient and Hessian. Taylor expansion of $V(z-s h)\ge0$ with $s=|G(z)|/C$ gives $|G(z)|^2\le2CV(z)$. Use homogeneity, and then $V(z)\lesssim|z|^6$. For a time-dependent region $B(t)$ and interval $J$ we obtain
\begin{equation}\label{forcecone}
 \|\one_{B(t)}G(w)\|_{L^1_t L^2_x(J)}
 \lesssim \left(\sup_{t\in J}\int_{B(t)}V(w(t))\dx\right)^{1/6}
             \|\one_{B(t)}w\|_{L^4_tL^{12}_x(J)}^4 .
\end{equation}
Thus it is enough to prove decay of the potential integral. This also works when $V$ vanishes on a nontrivial subspace.

\subsection{Potential energy in a cone}
Translate time and space, and reverse time if needed. Work inside $|x|<t$, $t>0$. Denote by $E$ the total energy, write $r=|x|$, and put
\[
 e=\tfrac12(|w_t|^2+|\nabla w|^2)+V(w),\quad p_j=w_t\cdot\p_jw,
 \qquad E_c(t)=\int_{r<t}e(t,x)\dx.
\]
The two local identities are
\[
 \p_t e=\operatorname{div}p,\qquad
 \p_t p_j=\sum_k\p_k T_{jk},\qquad
 T_{jk}=\p_jw\cdot\p_kw+
       \delta_{jk}\big(\tfrac12|w_t|^2-\tfrac12|\nabla w|^2-V(w)\big).
\]
Consequently $0\le E_c(t)\le E$ is increasing and, for $0<a<b$ in the interval of existence,
\begin{equation}\label{flux}
 {\cal F}(a,b):=E_c(b)-E_c(a)
 =\int_a^b\int_{r=t}
  \left(\tfrac12|w_t+w_r|^2+\tfrac12|\nabla_{\tan}w|^2+V(w)\right)\dd S\dt .
\end{equation}
Here $\nabla_{\tan}$ is the spatial tangential gradient on the sphere. Define
\[
 D(t)=\int_{r<t}(t e+x\cdot p+w\cdot w_t)\dx.
\]
Differentiating, using $w\cdot G(w)=6V(w)$, gives
\begin{equation}\label{scaleidentity}
 D'(t)=-2\int_{r<t}V(w)\dx+
       \int_{r=t}\big(t|w_t+w_r|^2+w\cdot(w_t+w_r)\big)\dd S .
\end{equation}
Indeed the volume expression is $e-\operatorname{tr}T+|w_t|^2-|\nabla w|^2-6V=-2V$. On the boundary $e+2p_r+T_{rr}=|w_t+w_r|^2$.

By Sobolev and H\"older, $|D(t)|\lesssim tE$. Completing the square in $w_t$ gives
\begin{equation}\label{Dlower}
 D(t)\ge t\int_{r<t} V(w)\dx-\tfrac12\int_{r=t}|w(t)|^2\dd S.
\end{equation}
In fact $\int_{r<t}|x\cdot\nabla w+w|^2=\int_{r<t}(|x\cdot\nabla w|^2-2|w|^2)+t\int_{r=t}|w|^2$. Use $|x\cdot\nabla w|\le t|\nabla w|$ inside the ball.

\topic{The boundary term}
Set $h(t,\omega)=w(t,t\omega)$ and $B(t)=t\|h(t,\cdot)\|_{L^2(\mathbb S^2)}^2$. Radial integration out to infinity and Cauchy--Schwarz with weight $r^2$ give $B(t)\le\|\nabla w(t)\|_2^2\le2E$. Along the cone $\p_t h=(w_t+w_r)(t,t\omega)$, so
\[
 \|h(a)-h(b)\|_{L^2(\mathbb S^2)}^2
 \le 2(a^{-1}-b^{-1}){\cal F}(a,b).
\]
If the solution exists down to the punctured vertex, let $a\downarrow0$ for fixed $b$, then $b\downarrow0$. This proves $B(a)\to0$, since $E_c$ has a limit. If the solution exists out to infinity, $\|h(b)\|_2\to0$ there by the radial trace bound. Letting $b\to\infty$ gives $B(a)\le2{\cal F}(a,\infty)\to0$ as $a\to\infty$.

By Cauchy--Schwarz the integral of the last term in \eqref{scaleidentity} over $[a,b]$ is bounded in modulus by $Cb\sqrt{E{\cal F}(a,b)}$, using $\int_{r=t}|w|^2\dd S=tB(t)$. Combining \eqref{flux}--\eqref{Dlower} gives
\begin{equation}\label{coneineq}
 \int_{r<b}V(w(b))\dx
 \lesssim (a/b)E+{\cal F}(a,b)+\sqrt{E{\cal F}(a,b)}+B(b).
\end{equation}
At the vertex choose $a/b\to0$ as $b\downarrow0$. At infinity first let $b\to\infty$ with $a$ fixed, then $a\to\infty$. In both cases the potential integral tends to zero.

\topic{Justification at energy regularity}
On any compact time segment inside the lifespan, approximate the data in energy by smooth finite-component data and project the potential onto the same finite-dimensional subspace by restriction. The exact solution is approximated in the state and critical norms by local stability, using $(I-\Pi_n)G(w)\to0$ in $L^1_t L^2_x$. For the smooth projected equations, higher regularity on that segment follows by differentiating and subdividing at small $L^5_tL^{10}_x$ norm. Identities \eqref{flux} and \eqref{scaleidentity} give the inequalities above there. For the limit it suffices to pass the inequalities for $E_c$, the trace difference and \eqref{coneineq} at fixed $a,b$. The volume terms converge by energy convergence and Sobolev. The radial trace inequality applied to the difference gives convergence of the endpoint traces. No compactness of the coefficient unit ball is used.

\subsection{Excluding a finite terminal time}
Suppose the forward lifespan ends at $T<\infty$. Fix $x_0$. Apply the vertex conclusion with reversed time to the shrinking balls $B_t=\{|x-x_0|<T-t\}$. Choose $a<T$ sufficiently close to $T$ that the potential integral on $B_t$ is at most $\delta^6$ for $a\le t<T$. For $a<b<T$ write
\[
 X(b)=\|\one_{B_t} w\|_{L^4_tL^{12}_x([a,b])}.
\]
Solve the linear wave from the data at $a$ with the actual force $-G(w)$ restricted to $B_t$. Finite propagation gives equality with $w$ inside the cone since each backward light cone stays inside it up to time $a$. Strichartz and \eqref{forcecone} imply
\[
 X(b)\le C E^{1/2}+C\delta X(b)^4 .
\]
For small enough $\delta$ depending on $E$ and the polynomial, continuity from $X(a)=0$ bounds $X(b)$ uniformly as $b\uparrow T$. Thus the truncated force lies in $L^1_tL^2_x$ up to $T$ and the linear wave with this force has limiting data in $\dot H^1\times L^2$. It follows by absolute continuity of the integrals of the limiting data that
\[
 \int_{B_t} (|\nabla w(t)|^2+|w_t(t)|^2+|w(t)|^6)\dx\longrightarrow0 .
\]
The last term follows from Sobolev for the limiting displacement. It was not assumed small in \eqref{forcecone}.

Choose $t_0<T$ with this integral small. By absolute continuity enlarge the ball slightly to radius $R>T-t_0$ while keeping the integral small. Its data have a small global energy-norm extension. Indeed the extension of an $H^1$ function on a ball can be chosen with gradient norm bounded by
\[
 C\big(\|\nabla f\|_{L^2(B_R)}+R^{-1}\|f\|_{L^2(B_R)}\big)
 \le C'\big(\|\nabla f\|_{L^2(B_R)}+\|f\|_{L^6(B_R)}\big).
\]
For example reflect the annulus $R/2<r<R$ radially across $r=R$ into $R<r<3R/2$ and multiply outside by a cutoff vanishing before $3R/2$. Extend the velocity by zero. The global small solution for these data agrees with $w$ where $|x-x_0|<R-(t-t_0)$ up to $T$. This domain-of-dependence assertion follows from the linear support property and the difference estimate on intervals of small critical norm for the two solutions, applied to the difference force inside the shrinking cone. Therefore $w$ has finite critical norm on a fixed spatial neighborhood of $x_0$ up to $T$.

To control infinity, truncate the original data to the exterior of a large ball by a smooth cutoff, equal to one outside twice the radius. The derivative of the cutoff costs at most a constant times the $L^6$ tail, so these data are small in energy norm. By finite propagation the exterior $|x|>2R_0+t$ is controlled by a global small solution. Finitely many of the neighborhoods just constructed cover the compact ball of radius $2R_0+T$. Their individual start times have maximum less than $T$. This gives finite $L^5_tL^{10}_x$ norm up to $T$, contradicting the continuation criterion. Time reversal treats the other endpoint.

\subsection{Scattering}
Fix a large $R_0$. The conclusion at infinity for the cone of radius $t+2R_0$ gives vanishing potential energy on its interior. On the exterior the preceding small-data comparison makes $\int V(w(t))$ uniformly small by $V(z)\lesssim|z|^6$ and Sobolev. Let $R_0$ grow. We obtain
\[
                   \int_{\R^3}V(w(t))\dx\longrightarrow0 .
\]
Apply \eqref{forcecone} on all space from a late time to any finite endpoint. The same continuity argument now gives a finite global forward $L^4_tL^{12}_x$ norm and $G(w)\in L^1_tL^2_x$. Strichartz gives $L^5_tL^{10}_x$ and the energy tail gives scattering. Repeat in negative time. This proves Theorem~\ref{nlw}.

\section{Consequences for the coupled models}\label{applications}
\subsection{An arbitrary internal Hamiltonian}
Let $B$ be self-adjoint on $\HH$ and $U_B(t)=e^{itB}$. For
\[
 i u_t+\Delta u+Bu=F(u)
\]
assume $W(U_B(t)z)=W(z)$ for all $t,z$. This holds for $W(z)=|z|^4/2$ and every such $B$. The chain rule gives $F(U_B(t)z)=U_B(t)F(z)$. The substitution $u(t)=U_B(t)v(t)$ converts the mild equation exactly into that of Theorem~\ref{nls}. This follows by inserting the product group into the integral, without differentiating $U_B(t)$ on rough data. The $L^4_{t,x}$ norm is unchanged. If $v_\pm$ are the scattering data of $v$, then
\[
       \|u(t)-e^{itB}e^{it\Delta}v_\pm\|_2\longrightarrow0 .
\]
In particular the arbitrary-data conclusion holds for the interacting cubic with $B$ from Section~\ref{sec:potential}. The internal operator need not be bounded. This argument does not permit an arbitrary $x$-dependent or nonlocal perturbation of the spatial operator.

\subsection{An infinite interaction matrix}
On $\ell^2$ let $(a_{jk})$ be a uniformly bounded real symmetric array. Set
\[
 W(z)=\tfrac12\sum_{j,k}a_{jk}|z_j|^2|z_k|^2,\qquad
 F_j(z)=z_j\sum_k a_{jk}|z_k|^2 .
\]
Cauchy--Schwarz in the two separate sums proves the required multilinear bound with $\sup|a_{jk}|$. Theorem~\ref{nls} gives scattering for every $L^2_x(\ell^2)$ datum exactly when
\[
             \sum_{j,k}a_{jk}r_jr_k\ge0
       \quad\text{for all finitely supported }r_j\ge0 .
\]
Indeed one direction uses $r_j=|z_j|^2$ and truncation. The other takes $z_j=\sqrt{r_j}$. For example, $a_{jj}=1$, $a_{jk}=2$ for $j\ne k$ gives the reduced one-dimensional resonance interaction studied by Yang and Zhao \cite{YZ}. The proof above imposes no weight on the component index. For $a_{jk}=1$ all components see the same total density.

\subsection{A sharp threshold for interactions on a graph}
Let $\mathcal G$ be a simple undirected graph on a nonempty finite or countable vertex set $I$. Its clique number $m$ is the supremum of the sizes of finite sets of pairwise adjacent vertices. For $\tau\ge0$ put $a_{jk}=1-\tau\one_{\{j\sim k\}}$ and
\[
 Q_\tau(z)=\sum_{j,k\in I}a_{jk}|z_j|^2|z_k|^2,\qquad
 W_\tau(z)=\tfrac12 Q_\tau(z),\qquad
 V_\tau(z)=\tfrac16 |z|_{\ell^2}^2Q_\tau(z).
\]
The sum counts both orientations of each edge. Use complex coefficients for the cubic and real coefficients for the wave.

\begin{corollary}\label{cor:graph}
For the planar cubic system \eqref{eq:classicalmatrix} and for the three-dimensional wave equation $w_{tt}-\Delta w=-\nabla V_\tau(w)$ the respective all-data conclusions of Theorems~\ref{nls} and~\ref{nlw} each hold exactly when
\[
 \tau\le\tau_*=\begin{cases}
 +\infty & m=1,\\
 m/(m-1) & 2\le m<\infty,\\
 1 & m=\infty .
 \end{cases}
\]
If $2\le m<\infty$ and $\tau=\tau_*$, both systems contain nonzero invariant coefficient lines on which the evolution is free. For $m=\infty$ and $\tau=1$ the potentials are strictly positive away from zero, with infimum zero on the unit sphere.
\end{corollary}

\begin{proof}
The boundedness of the array gives a bounded quartic form as above. Multiplying by the squared norm and symmetrizing gives a bounded real six-linear form for the wave. Both sign tests therefore reduce to $Q_\tau\ge0$.

Normalize $r_j=|z_j|^2$ by taking $\|z\|_2=1$. The Motzkin--Straus identity \cite{MotzkinStraus}, with ordered pairs, gives
\[
 \sup_{\substack{r\ge0\\\sum r_j=1}}\sum_{j\sim k}r_jr_k=1-1/m,
 \qquad 1/\infty=0 .
\]
For completeness, on a finite support transfer the mass of two nonadjacent vertices to whichever has the larger total mass among its neighbours. There is no term joining the two vertices, so the sum cannot decrease. Iteration leaves a clique of size $s$, where the sum is $1-\sum_j r_j^2\le1-1/s$. Equal weights attain the last bound on any such clique. Truncation and normalization extend the supremum to countably many vertices by continuity on $\ell^1$. Since $Q_\tau=1-\tau\sum_{j\sim k}r_jr_k$ on the unit sphere, the threshold follows.

At a finite nontrivial threshold take $z$ of equal modulus on a largest clique and zero off it. Both nonnegative potentials vanish on the line spanned by $z$, so their derivatives vanish there as well. If $m=\infty$ and $\tau=1$, the diagonal alone gives $Q_1(z)\ge\sum_j|z_j|^4>0$ for $z\ne0$, whereas unit vectors of equal modulus on cliques of size $s$ give $Q_1=1/s$.
\end{proof}

\topic{Two components}
For the matrix in \eqref{eq:classicalmatrix} take $a_{11}=\mu_1$, $a_{22}=\mu_2$, $a_{12}=a_{21}=\beta$. The exact condition is
\[
 \mu_1,\mu_2\ge0,\qquad \beta\ge-\sqrt{\mu_1\mu_2} .
\]
Indeed testing the axes gives the diagonal conditions. For $r_1,r_2\ge0$ the form is
\[
 (\sqrt{\mu_1}r_1-\sqrt{\mu_2}r_2)^2+2(\beta+\sqrt{\mu_1\mu_2})r_1r_2 .
\]
If both diagonal entries are positive, cancel the square to see necessity. If one vanishes, let its variable grow with the other fixed. This includes the strict hypothesis of Ma, Song and Zhao \cite{MSZ} and the boundary case in Wang \cite[Corollary 1.6]{Wang}. Corollary~\ref{cor:persistence} gives the planar $s>4/7$ conclusion in \cite{MSZ}. The three-dimensional cubic equation has different scaling.

\topic{Persistence of the index weight}
For the choice of Yang and Zhao, indexed by $j\in\mathbb Z$, the force is $F_j(u)=(2|u|_{\ell^2}^2-|u_j|^2)u_j$. The weighted result also follows. Write $h^1=\{z:\sum_j(1+j^2)|z_j|^2<\infty\}$ and let $D_R$ multiply component $j$ by $\min\{R,(1+j^2)^{1/2}\}$. Since
\[
 |D_R F(u)|_{\ell^2}\le2|u|_{\ell^2}^2|D_Ru|_{\ell^2},
\]
on any interval $J$ starting at $a$ the estimate for $X(J)$ in Corollary~\ref{cor:persistence} gives
\[
 \|D_Ru\|_{X(J)}
 \le C\|D_Ru(a)\|_2+2C\|u\|_{L^4(J\times\R^2;\ell^2)}^2\|D_Ru\|_{X(J)} .
\]
Subdivide each half-line into finitely many intervals to absorb the last term. For data in $L^2_x(h^1)$ the bound is uniform in $R$. Monotone convergence gives $u\in L^4_{t,x}(h^1)$ and $F(u)\in L^{4/3}_{t,x}(h^1)$. Duhamel's formula then gives continuity and scattering in $L^2_x(h^1)$. The same argument on tails of the index set controls the weighted tails by those of the data. Finite index truncation and unweighted stability give continuous dependence in the weighted norm.

\subsection{Which changes of operator preserve the nonlinear equation?}
Theorem~\ref{counter} used an $L^2$ isometry to change the spatial operator. For a pure power we can say exactly when the same change of variables also preserves the force. The required norm is the one in the potential energy.

\begin{proposition}\label{prop:conjugate}
Let $(d,p)=(2,4)$ or $(3,6)$. Let $J$ be unitary on $L^2(\R^d;\HH)$, orthogonal in the real case. Assume $J,J^{-1}$ also act boundedly on $L^p$. Set $N_p(f)=|f|^{p-2}f$. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\|Jf\|_p=\|f\|_p$ for every $f\in L^p$.
\item $N_p(Jf)=JN_p(f)$ in $L^{p'}$ for every $f\in L^p$.
\item $J$ preserves all $L^r$ norms, $1\le r\le\infty$, on $L^2\cap L^r$.
\end{enumerate}
If these conditions hold, put $D=J(-\Delta)J^{-1}$. The conclusions for arbitrary data in \eqref{modelS} and \eqref{modelW} hold with $A=-D$ and $A=D$, respectively. For the wave, the homogeneous displacement space is the completion in $\|D^{1/2}f\|_2$. The critical spacetime norms agree exactly with those of the original solutions.
\end{proposition}
\begin{proof}
On $L^{p'}$ use the dual extension $(J^{-1})^*$, consistent with $J$ on $L^2$. Differentiate (i) to the $p$th power along real lines $f+th$ and use the real duality pairing. This gives (ii), and pairing (ii) against $Jf$ gives (i).

Suppose (i) and (ii) hold. If $f$ is a unit vector times the indicator of a set of finite measure, then $N_p(f)=f$. Thus $|Jf|$ is either zero or one almost everywhere, with support of the original measure by unitarity. Disjoint inputs of this type have disjoint images. Indeed for vectors $a,b$,
\[
 |a+b|^p+|a-b|^p\ge2(|a|^2+|b|^2)^{p/2}
 \ge2(|a|^p+|b|^p)
\]
with strict last inequality when both are nonzero. Integrate and apply (i) to the sum and difference. Hence $J$ preserves every norm of a simple function of finite support measure. Approximate in $L^2$ and $L^r$ for finite $r$, and pass through the limit $r\to\infty$ for bounded $L^2$ inputs. This proves (iii), which gives (i) by density.

Conjugation transports the free groups and both wave propagators, including the homogeneous energy completion. For the cubic, (ii) gives precisely the required identity in the dual Strichartz space. For the quintic it holds also in $L^2$ for inputs in $L^{10}$ by approximation, using (iii). Thus $J$ transports the Duhamel formulas, critical norms and scattering limits in both directions.
\end{proof}

\topic{A variable coefficient example}
Let $\phi$ be a smooth real function. The shear $Jf(x)=f(x+\phi(x_1)e_2)$ preserves volume. Direct differentiation gives
\[
 D=-(\partial_1-\phi'(x_1)\partial_2)^2-\sum_{j=2}^d\partial_j^2
\]
on test functions, with self-adjoint realization by conjugation. This gives a variable coefficient operator with the same scattering conclusion for all critical data. Pointwise unitary rotations of the coefficients also satisfy the proposition. The equivalence concerns exact transport of the force. Failure of (i) alone does not decide scattering for a given operator.

\topic{The role of local conservation laws}
For \eqref{modelS} and \eqref{modelW}, no closeness to a prescribed scalar orbit is required. The local mass and momentum identities for Schr\"odinger and the flux identity for waves provide additional information about the equation. Theorem~\ref{counter} shows why large-data scattering does not follow from the free critical estimates alone, even with a positive radial potential and unitary linear evolution on the natural energy space. A resolvent test for small-data scattering and a large-data result using these additional identities have different hypotheses.

\section{Critical systems with decoupled coordinates}\label{sec:applications}
In both examples below the component equations are independent. The scalar large-data theorem applies to each coordinate, but its bound may depend badly on the size of the data. The useful observation is that only finitely many coordinates are large. We can sum the uniform small-data bound on all remaining coordinates. We use the scalar theory of \cite{KeelTao,Dodson,BahouriGerard} and the order of summation in Section~\ref{sec:mixed}.
\subsection{Why a quadratic Banach energy is restrictive}

The following elementary observation clarifies the scope of quadratic energy methods.

\begin{proposition}\label{prop:energy}
A complex Banach space $E$ admits a positive Hermitian sesquilinear form $b$ with
\[
 c\norm{x}_E^2\le b(x,x)\le C\norm{x}_E^2,
 \qquad x\in E,
\]
for some $0<c\le C<\infty$, if and only if $E$ is isomorphic to a Hilbert space.
\end{proposition}
\begin{proof}
The lower bound makes $b$ positive definite. Its Cauchy--Schwarz inequality follows by expanding $b(x+zy,x+zy)\ge0$ and choosing the complex scalar $z$ to minimize the quadratic expression. Thus $b$ is an inner product. Its induced norm is equivalent to the original one and is complete because the latter is complete. Conversely, pull back the inner product from any Hilbert space isomorphic to $E$.
\end{proof}

The proposition concerns a coercive quadratic form on the entire state space. It does not preclude nonlinear Banach energies, Hilbert pivot spaces, covariance energies, or positive identities restricted to an energy domain. In particular, Morawetz inequalities need not imply that the whole solution space is Hilbertian. We give explicit arbitrary-data examples below.

\subsection{Critical Schr\"odinger systems with large data}

Let $1<a<\infty$ and define
\[
 E_a=\ell^a(\N;L^2(\R^2)),\qquad A=\operatorname{diag}(-\Delta,-\Delta,\ldots)
\]
with maximal componentwise graph domain. This $A$ is sectorial of angle zero because the Hilbert spectral theorem bounds the scalar physical resolvent outside every positive sector uniformly, and the coordinatewise operator on the $\ell^a$-sum has the same bound. The equation below uses $-A$ as the operator in \eqref{eq:schr}. Its Schr\"odinger group is isometric, since each scalar group is unitary on $L^2$ and the outer norm is $\ell^a$. Strong continuity follows by finite-coordinate approximation.

Consider the defocusing cubic system
\begin{equation}\label{eq:decoupledS}
 i\partial_tu_j+\Delta u_j=|u_j|^2u_j,\qquad u_j(0)=f_j,\qquad j\ge1.
\end{equation}
The equations are independent. The cubic term need not belong to $E_a$ for data in $E_a$, so we measure it in the dual critical Strichartz space.

\begin{theorem}\label{thm:decoupledS}
Every $f\in E_a$ generates a unique global coordinatewise critical mild solution of \eqref{eq:decoupledS} with
\[
 u\in C(\R;E_a)\cap\ell^a(\N;L^4(\R^{1+2})).
\]
There exist $f^\pm\in E_a$ such that $\norm{u(t)-e^{it\Delta}f^\pm}_{E_a}\to0$ as $t\to\pm\infty$. For $a>2$ the result includes data with infinite sum of scalar masses.
\end{theorem}
\begin{proof}
\pstep{Step 1. The scalar inputs} By Dodson's scalar defocusing mass-critical scattering theorem in dimension two \cite{Dodson}, every scalar $L^2$ datum has a global solution with finite $L^4_{t,x}$ norm and $L^2$ scattering states. Scalar small-data theory additionally supplies constants $\varepsilon_0,C>0$ such that when $\norm{f_j}_2\le\varepsilon_0$ the solution obeys $\norm{u_j}_{L^4}\le C\norm{f_j}_2$. This follows from scalar Strichartz and contraction of Duhamel in $L^4$ using $\norm{|u|^2u}_{4/3}=\norm u_4^3$. The scalar $L^2$ mass is conserved for each coordinate. These scalar results are the external inputs. The argument here is their exact Banach-sum consequence.

\pstep{Step 2. Large coordinates and a small tail} Since $\sum_j\norm{f_j}_2^a<\infty$, only finitely many coordinates exceed $\varepsilon_0$. For those coordinates apply the scalar large-data theorem individually. For every other coordinate use the small-data bound. Then
\[
 \sum_j\norm{u_j}_{L^4}^a
 \le \sum_{\norm{f_j}_2>\varepsilon_0}\norm{u_j}_{L^4}^a
 +C^a\sum_{\norm{f_j}_2\le\varepsilon_0}\norm{f_j}_2^a<\infty.
\]
Mass conservation also gives $\sup_t\sum_{j>K}\norm{u_j(t)}_2^a=\sum_{j>K}\norm{f_j}_2^a\to0$. The finite coordinate truncations are continuous $E_a$-valued functions, so their uniform convergence proves $u\in C(\R;E_a)$. The scalar mild equations hold in each coordinate, and their forcing belongs to $\ell^a(L^{4/3}_{t,x})$ because $\sum_j\norm{u_j}_{L^4}^{3a}<\infty$. This also justifies the $E_a$-valued Duhamel formula via the scalar dual estimates and summation.

Uniqueness is in the stated coordinatewise mild class and follows from scalar critical uniqueness. Continuous dependence on initial data in the natural local solution topology follows by scalar stability on finitely many large coordinates and uniform small-data Lipschitz estimates on the remaining tail (initial perturbations small in $E_a$ are uniformly small coordinatewise). Thus the statement is a Banach-valued well-posedness result in the indicated class.

\pstep{Step 3. Scattering and infinite total mass} The scalar scattering states satisfy $\norm{f_j^\pm}_2=\norm{f_j}_2$ by mass conservation and unitarity, hence $f^\pm=(f_j^\pm)\in E_a$. For each coordinate the scattering error tends to zero, and its $L^2$ norm is at most $2\norm{f_j}_2$ for every $t$. Dominated convergence for the sum of the $a$-th powers proves scattering in $E_a$. Finally, if $a>2$, choose $f_j=j^{-\alpha}h$ for a fixed nonzero scalar $h\in L^2$ and $1/a<\alpha\le1/2$. The $E_a$ norm is finite while $\sum_j\norm{f_j}_2^2=\infty$. This proves the infinite-total-mass assertion.
\end{proof}
The deep input is Dodson's scalar mass-critical theorem \cite{Dodson}. The Banach-sum conclusion follows by splitting a summable family into finitely many large coordinates and a uniformly small tail, and the infinite-mass example is an elementary consequence of the sequence norm. The summation uses independence. Sections~\ref{nlsstart} and \ref{applications} treat interactions in a Hilbert space.

\subsection{Energy-critical waves and a summable Morawetz estimate}

In dimension three use the homogeneous phase space
\[
 \mathcal E_a=\ell^a\big(\N;\dot H^1(\R^3)\times L^2(\R^3)\big).
\]
We use the homogeneous energy space, with norm on each phase pair equal to the square root of the sum of its two squared Hilbert norms. Theorem~\ref{thm:mild} uses the inhomogeneous graph space $D(A^{1/2})\times E_a$. The free wave acts isometrically on $\mathcal E_a$ by scalar energy conservation. Consider real-valued coordinates, with equation
\begin{equation}\label{eq:decoupledW}
 (u_j)_{tt}-\Delta u_j+u_j^5=0.
\end{equation}
The conserved scalar energy is
\[
 E_j=\frac12\int (|(u_j)_t|^2+|\nabla u_j|^2)\dd x+\frac16\int |u_j|^6\dd x.
\]

The same splitting into large and small coordinates gives global solutions, scattering and a summed Morawetz estimate.
\begin{theorem}\label{thm:decoupledW}
For every initial phase vector in $\mathcal E_a$, the coordinatewise defocusing critical wave system \eqref{eq:decoupledW} has a global critical solution, continuous in $\mathcal E_a$, with $u\in\ell^a(L_t^5L_x^{10})$ and scattering in the phase space. In addition,
\begin{equation}\label{eq:morawetzsum}
 \sum_{j:E_j>0} E_j^{a/2-1}
 \int_{\R}\int_{\R^3}\frac{|u_j(t,x)|^6}{|x|}\dd x\dd t
 \le C\sum_jE_j^{a/2}<\infty.
\end{equation}
Zero-energy components vanish and contribute zero. If $a>2$, finite $\mathcal E_a$ norm does not require finite $\sum_jE_j$.
\end{theorem}
\begin{proof}
\pstep{Step 1. Global solutions and scattering} The classical defocusing three-dimensional energy-critical wave theory gives global scattering for each scalar phase datum and a finite $L^5_tL^{10}_x$ norm (see \cite{BahouriGerard} and its scalar antecedents). For sufficiently small initial energy norm the critical spacetime norm is at most a constant times that norm, by the wave Strichartz contraction using $\norm{u^5}_{L^1L^2}=\norm u_{L^5L^{10}}^5$.

The initial scalar energy satisfies $E_j\lesssim m_j^2+m_j^6$ where $m_j=\norm{(u_j(0),(u_j)_t(0))}_{\dot H^1\times L^2}$, by the scalar Sobolev inequality, and $E_j\ge m_j^2/2$. Thus $\sum_j E_j^{a/2}<\infty$ whenever $(m_j)\in\ell^a$ since there are only finitely many large coordinates, and small coordinates cost $O(m_j^a)$. Energy conservation controls the homogeneous phase norm by $(2E_j)^{1/2}$ at every time.

As in the proof of Theorem \ref{thm:decoupledS}, finitely many large coordinates scatter by the scalar large-data theorem, and the rest satisfy the uniform small-data estimate. Summing gives the asserted spacetime norm. Uniform tail energy control proves continuity in the phase space.

The scalar scattering states have phase norm bounded by $(2E_j)^{1/2}$, since free wave energy is conserved and the phase convergence holds. Dominated convergence proves scattering in the $\ell^a$ sum. Scalar critical uniqueness and small-data stability give the corresponding uniqueness and continuous dependence in this class. In particular, the forcing sequences belong to $\ell^a(L_t^1L_x^2)$ by the fifth-power estimate, which justifies the phase-valued sine Duhamel formulation.

\pstep{Step 2. The scalar Morawetz estimate} We give the scalar Morawetz computation that underlies \eqref{eq:morawetzsum}. Work first with a smooth finite-energy real wave $u$ and use the smooth radial weight $b_\epsilon(x)=(|x|^2+\epsilon^2)^{1/2}$. Define
\[
 M_\epsilon(t)=\int u_t\big(\nabla b_\epsilon\cdot\nabla u+\tfrac12\Delta b_\epsilon\,u\big)\dd x.
\]
Since $|\nabla b_\epsilon|\le1$ and $|\Delta b_\epsilon|\le C/|x|$, the Hardy inequality in dimension three bounds $|M_\epsilon(t)|\lesssim\norm{u_t}_2\norm{\nabla u}_2\lesssim E$ uniformly in $\epsilon$. The Hardy inequality itself follows for smooth compactly supported $v$ by integrating $\operatorname{div}(x/|x|^2)=1/|x|^2$ against $|v|^2$ and applying Cauchy--Schwarz, giving $\norm{v/|x|}_2\le2\norm{\nabla v}_2$. Density extends it.

Differentiate $M_\epsilon$. The terms involving $u_t\nabla u_t$ and $(\Delta b_\epsilon)u_t^2/2$ cancel by integration by parts. Substituting $u_{tt}=\Delta u-u^5$ into the remaining terms and integrating by parts gives
\begin{equation}\label{eq:Morawetzidentity}
 -M_\epsilon'(t)=
 \int b_{\epsilon,jk}\partial_j u\partial_k u\dd x
 -\tfrac14\int\Delta^2b_\epsilon\,u^2\dd x
 +\tfrac13\int\Delta b_\epsilon\,u^6\dd x.
\end{equation}
Here summation is over spatial coordinate indices. To see the last coefficient explicitly, $-u^5\nabla b_\epsilon\cdot\nabla u=-(1/6)\nabla b_\epsilon\cdot\nabla(u^6)$ contributes $(1/6)\Delta b_\epsilon u^6$ to $M_\epsilon'$, and $-(1/2)\Delta b_\epsilon u^6$ gives the net $-1/3$. The Laplacian terms give the Hessian term and the $\Delta^2b_\epsilon/4$ term after the two first-derivative terms in $\Delta b_\epsilon$ cancel. For this weight the Hessian is positive, and in dimension three a direct differentiation gives
\[
 \Delta b_\epsilon=\frac{2|x|^2+3\epsilon^2}{(|x|^2+\epsilon^2)^{3/2}},\qquad
 \Delta^2 b_\epsilon=-\frac{15\epsilon^4}{(|x|^2+\epsilon^2)^{7/2}}.
\]
Thus every term on the right of \eqref{eq:Morawetzidentity} is nonnegative. Integrate on a finite time interval. The endpoint action bounds give $\int\!\int(\Delta b_\epsilon)|u|^6\lesssim E$. Let $\epsilon\downarrow0$ and apply Fatou, since $\Delta b_\epsilon\to2/|x|$ away from zero.

Smooth approximation of the energy solution on compact intervals, with energy convergence and local spacetime convergence, passes the inequality to the critical solution. For smooth data the integrations may first be done with large-radius cutoffs. The finite energy and Hardy bounds control the cutoff errors as the radius tends to infinity, or one may start with compactly supported smooth data and use finite propagation. Exhausting the time axis gives
\[
 \int_{\R^{1+3}}\frac{|u(t,x)|^6}{|x|}\dd x\dd t\lesssim E.
\]
\pstep{Step 3. Summation} For each coordinate with $E_j>0$ multiply by $E_j^{a/2-1}$ and sum the nonnegative quantities. The resulting right-hand side is $C\sum_j E_j^{a/2}$, already proved finite. This gives \eqref{eq:morawetzsum}. If $a>2$, choose scalar phase vectors of size $j^{-\alpha}$ with $1/a<\alpha\le1/2$ along a fixed nonzero phase direction. Their energy is comparable to $j^{-2\alpha}$ for small data, so the ordinary total energy diverges while the $\mathcal E_a$ norm is finite.
\end{proof}
The scalar scattering theorem \cite{BahouriGerard} and the Morawetz identity \cite{TaoNDE} apply coordinate by coordinate. The weighted summation above allows the total energy to be infinite.

\begin{remark}\label{rem:decoupled}
The decoupled examples show that a non-Hilbert energy space can support global existence and scattering for large data, as well as a positive Morawetz estimate. Each coordinate has its own conservation law. For coupled Hilbert systems, Sections~\ref{nlsstart} and \ref{wave} instead use the total density or energy. Extending those arguments to general Banach sums with transfer between coordinates is a separate question.
\end{remark}

\section*{Use of artificial intelligence}
We used Gemini Carbon to help us develop and check some mathematical arguments, run numerical tests and verify cited statements against the original sources. All results are developed and verified by the authors. 

\Needspace{12\baselineskip}
\phantomsection

\Needspace{8\baselineskip}
\bigskip
\begingroup\small\setlength{\parskip}{6pt}\raggedright
\noindent\textsc{Veli Shakhmurov}, Department of Industrial Engineering, Antalya Bilim University, Antalya~07190,~Turkey.\\
\textit{Email address:} \href{mailto:veli.sahmurov@antalya.edu.tr}{\texttt{veli.sahmurov@antalya.edu.tr}}

\noindent\textsc{Rishad Shahmurov} (corresponding author), Cellular Products Research and Development, 595 East Crossville Road, Roswell, GA 30075, USA.\\
\textit{Email address:} \href{mailto:rshahmurov@crimson.ua.edu}{\texttt{rshahmurov@crimson.ua.edu}}
\endgroup

\addcontentsline{toc}{section}{References}
\markboth{References}{}
\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{2.8pt plus .5pt}
\setlength{\parskip}{0pt}
\bibitem{ArendtLaplace} W. Arendt, C. J. K. Batty, M. Hieber and F. Neubrander, \emph{Vector-Valued Laplace Transforms and Cauchy Problems}, second ed., Birkh\"auser, 2011. \href{https://doi.org/10.1007/978-3-0348-0087-7}{doi:10.1007/978-3-0348-0087-7}.
\bibitem{Arendt87} W. Arendt, \emph{Vector-valued Laplace transforms and Cauchy problems}, Israel J. Math. \textbf{59} (1987), 327--352.
\bibitem{BahouriGerard} H. Bahouri and P. G\'erard, \emph{High frequency approximation of solutions to critical nonlinear wave equations}, Amer. J. Math. \textbf{121} (1999), 131--175. \href{https://doi.org/10.1353/ajm.1999.0001}{doi:10.1353/ajm.1999.0001}.
\bibitem{BS} H. Bahouri and J. Shatah,
\href{https://doi.org/10.1016/S0294-1449(99)80005-5}{\emph{Decay estimates for the critical semilinear wave equation}},
Ann. Inst. H. Poincar\'e Anal. Non Lin\'eaire \textbf{15} (1998), 783--789.
\bibitem{Beckner} W. Beckner, \href{https://doi.org/10.2307/1970980}{\emph{Inequalities in Fourier analysis}}, Ann. of Math. (2) \textbf{102} (1975), 159--182.
\bibitem{Bourgain} J. Bourgain, \href{https://doi.org/10.1155/S1073792898000191}{\emph{Refinements of Strichartz' inequality and applications to 2D-NLS with critical nonlinearity}}, Int. Math. Res. Not. \textbf{1998} (1998), no. 5, 253--283.
\bibitem{BLP} N. Burq, G. Lebeau and F. Planchon, \href{https://doi.org/10.1090/S0894-0347-08-00596-1}{\emph{Global existence for energy critical waves in 3-D domains}}, J. Amer. Math. Soc. \textbf{21} (2008), 831--846.
\bibitem{Chojnacki} W. Chojnacki, \emph{A generalization of the Widder--Arendt theorem}, Proc. Edinb. Math. Soc. (2) \textbf{45} (2002), 161--179.
\bibitem{CK} M. Christ and A. Kiselev, \href{https://doi.org/10.1006/jfan.2000.3687}{\emph{Maximal functions associated to filtrations}}, J. Funct. Anal. \textbf{179} (2001), 409--425.
\bibitem{ChyanShawPiskarev} D.-K. Chyan, S.-Y. Shaw and S. Piskarev, \emph{On maximal regularity and semivariation of cosine operator functions}, J. London Math. Soc. (2) \textbf{59} (1999), 1023--1032. \href{https://doi.org/10.1112/S0024610799007073}{doi:10.1112/S0024610799007073}.
\bibitem{CioranescuKeyantuo} I. Cioranescu and V. Keyantuo, \emph{On operator cosine functions in UMD spaces}, Semigroup Forum \textbf{63} (2001), 429--440. \href{https://doi.org/10.1007/s002330010086}{doi:10.1007/s002330010086}.
\bibitem{CKSTT1} J. Colliander, M. Keel, G. Staffilani, H. Takaoka and T. Tao, \href{https://doi.org/10.4310/MRL.2002.v9.n5.a9}{\emph{Almost conservation laws and global rough solutions to a nonlinear Schr\"odinger equation}}, Math. Res. Lett. \textbf{9} (2002), 659--682.
\bibitem{CKSTT2} J. Colliander, M. Keel, G. Staffilani, H. Takaoka and T. Tao, \href{https://doi.org/10.3934/dcds.2008.21.665}{\emph{Resonant decompositions and the I-method for the cubic nonlinear Schr\"odinger equation on $\R^2$}}, Discrete Contin. Dyn. Syst. \textbf{21} (2008), 665--686.
\bibitem{DPGi} G. Da Prato and E. Giusti, \href{https://www.bdim.eu/item?id=BUMI_1967_3_22_3_357_0}{\emph{Una caratterizzazione dei generatori di funzioni coseno astratte}}, Boll. Un. Mat. Ital. (3) \textbf{22} (1967), 357--362.
\bibitem{DPG} G. Da Prato and P. Grisvard, \emph{Sommes d'op\'erateurs lin\'eaires et \'equations diff\'erentielles op\'erationnelles}, J. Math. Pures Appl. (9) \textbf{54} (1975), 305--387.
\bibitem{Dodson} B. Dodson, \emph{Global well-posedness and scattering for the defocusing, $L^2$-critical, nonlinear Schr\"odinger equation when $d=2$}, Duke Math. J. \textbf{165} (2016), 3435--3516. \href{https://doi.org/10.1215/00127094-3673888}{doi:10.1215/00127094-3673888}.
\bibitem{Dong} Y. Dong, \emph{$L^p$-projections and the Ulam--Kaplansky problem for Banach spaces}, \href{https://arxiv.org/abs/2611.39799}{arXiv:2611.39799} (2026), \S4.
\bibitem{DV} G. Dore and A. Venni, \href{https://doi.org/10.1007/BF01163654}{\emph{On the closedness of the sum of two closed operators}}, Math. Z. \textbf{196} (1987), 189--201.
\bibitem{EngelNagel} K.-J. Engel and R. Nagel, \emph{One-Parameter Semigroups for Linear Evolution Equations}, Graduate Texts in Mathematics 194, Springer, 2000.
\bibitem{FattII} H. O. Fattorini, \href{https://doi.org/10.1016/0022-0396(69)90117-X}{\emph{Ordinary differential equations in linear topological spaces, II}}, J. Differential Equations \textbf{6} (1969), 50--70.
\bibitem{Fatt} H. O. Fattorini, \emph{The Cauchy Problem}, Addison-Wesley, 1983, and \emph{Second Order Linear Differential Equations in Banach Spaces}, North-Holland, 1985.
\bibitem{GT} A. Gomilko and Y. Tomilov, \emph{On convergence rates in approximation theory for operator semigroups}, J. Funct. Anal. \textbf{266} (2014), 3040--3082. \href{https://doi.org/10.1016/j.jfa.2013.11.012}{doi:10.1016/j.jfa.2013.11.012}.
\bibitem{HaaseCos} M. Haase, \emph{The group reduction for bounded cosine functions on UMD spaces}, Math. Z. \textbf{262} (2009), 281--299. \href{https://doi.org/10.1007/s00209-008-0373-y}{doi:10.1007/s00209-008-0373-y}.
\bibitem{HHN} M. Hieber, A. Holderrieth and F. Neubrander, \href{https://www.numdam.org/item/ASNSP_1992_4_19_3_363_0/}{\emph{Regularized semigroups and systems of linear partial differential equations}}, Ann. Sc. Norm. Super. Pisa (4) \textbf{19} (1992), 363--379.
\bibitem{JSW} B. Jacob, F. L. Schwenninger and J. Wintermayr, \emph{A refinement of Baillon's theorem on maximal regularity}, Studia Math. \textbf{263} (2022), 141--158. \href{https://doi.org/10.4064/SM200731-20-3}{doi:10.4064/SM200731-20-3}.
\bibitem{KeelTao} M. Keel and T. Tao, \emph{Endpoint Strichartz estimates}, Amer. J. Math. \textbf{120} (1998), 955--980.
\bibitem{Lizama} C. Lizama, \href{https://doi.org/10.1090/proc/12895}{\emph{The Poisson distribution, abstract fractional difference equations, and stability}}, Proc. Amer. Math. Soc. \textbf{145} (2017), 3809--3827.
\bibitem{LizamaMA} C. Lizama and M. Murillo-Arcila, \href{https://doi.org/10.3934/dcds.2020020}{\emph{Discrete maximal regularity for Volterra equations and nonlocal time-stepping schemes}}, Discrete Contin. Dyn. Syst. \textbf{40} (2020), 509--528.
\bibitem{MotzkinStraus} T. S. Motzkin and E. G. Straus, \href{https://doi.org/10.4153/CJM-1965-053-6}{\emph{Maxima for graphs and a new proof of a theorem of Tur\'an}}, Canad. J. Math. \textbf{17} (1965), 533--540.
\bibitem{MSZ} L. Ma, X. Song and L. Zhao, \href{https://doi.org/10.1017/S0017089509005138}{\emph{On global rough solutions to a non-linear Schr\"odinger system}}, Glasg. Math. J. \textbf{51} (2009), 499--511.
\bibitem{RozendaalGroup} J. Rozendaal, \emph{Functional calculus for $C_0$-groups using type and cotype}, Quart. J. Math. \textbf{70} (2019), 17--47. \href{https://doi.org/10.1093/qmath/hay032}{doi:10.1093/qmath/hay032}.
\bibitem{IComp} V. Shakhmurov and R. Shahmurov, \emph{Banach-valued Fourier restriction and Helmholtz waves}, submitted manuscript, 2026.
\bibitem{PComp} V. Shakhmurov and R. Shahmurov, \emph{Sharp vector-valued estimates for oscillatory integrals and propagators}, companion manuscript, 2026.
\bibitem{Sogge} C. D. Sogge, \href{https://doi.org/10.1016/0022-1236(88)90081-X}{\emph{Concerning the $L^p$ norm of spectral clusters for second-order elliptic operators on compact manifolds}}, J. Funct. Anal. \textbf{77} (1988), 123--138.
\bibitem{Sourour} A. R. Sourour, \href{https://doi.org/10.1016/0022-1236(78)90075-7}{\emph{The isometries of $L^p(\Omega,X)$}}, J. Funct. Anal. \textbf{30} (1978), 276--285.
\bibitem{Sova} M. Sova, \emph{Cosine operator functions}, Rozprawy Mat. \textbf{49} (1966).
\bibitem{SteinSI} E. M. Stein, \emph{Singular Integrals and Differentiability Properties of Functions}, Princeton University Press, 1970, Ch.~V.
\bibitem{SteinOsc} E. M. Stein, \emph{Oscillatory integrals in Fourier analysis}, Beijing Lectures in Harmonic Analysis, Annals of Mathematics Studies \textbf{112}, Princeton University Press, 1986, 307--355.
\bibitem{SteinHA} E. M. Stein, \emph{Harmonic Analysis}, Princeton University Press, 1993.
\bibitem{Tao} T. Tao, \emph{Spacetime bounds for the energy-critical nonlinear wave equation in three spatial dimensions},
Dyn. Partial Differ. Equ. \textbf{3} (2006), 93--110, especially Proposition 4.9.
\bibitem{TaoNDE} T. Tao, \emph{Nonlinear Dispersive Equations: Local and Global Analysis}, CBMS Regional Conference Series in Mathematics, \textbf{106}, American Mathematical Society, 2006.
\bibitem{TravisWebb} C. C. Travis and G. F. Webb, \href{https://doi.org/10.1007/BF01902205}{\emph{Cosine families and abstract nonlinear second order differential equations}}, Acta Math. Acad. Sci. Hungar. \textbf{32} (1978), 75--96.
\bibitem{Wang} J. Wang, \emph{A new proof of global well-posedness for the mass-critical nonlinear Schr\"odinger equation and its extension to Hamiltonian systems},
\href{https://arxiv.org/abs/2611.41180v1}{arXiv:2611.41180v1} (30 November 2026).
\bibitem{Weis} L. Weis, \href{https://doi.org/10.1007/PL00004457}{\emph{Operator-valued Fourier multiplier theorems and maximal $L^p$-regularity}}, Math. Ann. \textbf{319} (2001), 735--758.
\bibitem{WidderBook} D. V. Widder, \emph{The Laplace Transform}, Princeton University Press, 1941, Ch.~VII, \S16.
\bibitem{YZ} K. Yang and L. Zhao,
\href{https://doi.org/10.1137/17M1131830}{\emph{Global well-posedness and scattering for mass-critical, defocusing, infinite dimensional vector-valued resonant nonlinear Schr\"odinger system}},
SIAM J. Math. Anal. \textbf{50} (2018), 1593--1655.
\end{thebibliography}
\end{document}